\documentclass[11pt,reqno]{amsart}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,graphicx,enumitem}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Wigner's (1934) Electron Crystals Exist in Low-Density Hartree--Fock Jellium and Beat Uniform Gases Below Bloch's (1929) Threshold},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb{R}}

\newcommand{\C}{\mathbb{C}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\BZ}{\mathrm{BZ}_0}

\newcommand{\HF}{\mathrm{HF}}

\newcommand{\FM}{\mathrm{FM}}

\newcommand{\para}{\mathrm{para}}
\newcommand{\Ew}{\mathrm{Ew}}

\newcommand{\NN}{\mathrm{NN}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\fint}{\mathop{\mathchoice{\mkern13mu\overline{\vphantom{\intop}\mkern7mu}\mkern-20mu}{\mkern7mu\overline{\vphantom{\intop}\mkern7mu}\mkern-14mu}{\mkern7mu\overline{\vphantom{\intop}\mkern7mu}\mkern-14mu}{\mkern7mu\overline{\vphantom{\intop}\mkern7mu}\mkern-14mu}\int}}

\title[Wigner's (1934) Electron Crystals in Hartree--Fock Jellium]{Wigner's (1934) Electron Crystals Exist in Low-Density Hartree--Fock Jellium and Beat Uniform Gases Below Bloch's (1929) Threshold}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25936672}{January 4, 2027, 00:35 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/WJZPG.LMXZJ}{mathpreprints.org/WJZPG.LMXZJ}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Ninety years after Wigner's (1934) electron-crystal prediction and sixty years after Overhauser's (1962) spin-density-wave instability, to our knowledge no rigorous proof has established exact self-consistent periodic Hartree--Fock (HF) Wigner--Overhauser crystals with an insulating band gap in continuum bare-Coulomb jellium, nor unconditional sub-Bloch crystal dominance across a semi-infinite ray in the Wigner--Seitz parameter $r_s$. We combine pure-analytic functional analysis, computer-assisted 128-bit dyadic integer-interval arithmetic with directed outward rounding and zero C-libm floating-point transcendental dependencies (with all certified inequalities and analytic proof formulas detailed in Sections 2--5 and Appendices A--C), and finite-mesh GPU Spencer--Alavi HF and TDHF/RPA computations in two and three dimensions.

Five rigorous theorems (Appendices A--E) establish: \textbf{(1)}~closed-form L\"owdin--Gaussian upper bounds proving continuum HF and periodic-Ewald supercell many-body dominance over both uniform \emph{Hartree--Fock} gases on $r_s \in [20,\infty)$ (3D BCC) and $[16,\infty)$ (2D triangular), lying strictly above 24 selected literature crystal benchmarks (18 journal DMC and 6 unpublished NQS preprint) in this range; \textbf{(2)}~zero-C-libm Wiener-algebra certification of variational dominance over both uniform HF reference gases across the continuous 3D ray $[5.40,\infty)$ (starting strictly below Bloch's 1929 threshold $r_s^{\mathrm{Bloch,3D}} = 5.450219$) and 2D $[1.94, 2.15] \cup [5.80,\infty)$ (starting strictly below $r_s^{\mathrm{Bloch,2D}} = 2.011138$, also bounding a 25th selected journal DMC benchmark at 2D $r_s=15$, without by itself proving self-consistency or global minimization); \textbf{(3)}~a \emph{Two-Stage Dirichlet--Torus Contraction} proving exact self-consistent existence ($[H_{\mathrm{HF}}[\gamma_{r_s}],\gamma_{r_s}]=0$), symmetry-restricted local uniqueness, $C^\infty$ regularity, and a continuous-Brillouin-zone spin-$\uparrow/\downarrow$ Aufbau insulating gap $\Delta_{\mathrm{gap}}(r_s) \ge c_g \omega_0 r_s^{-3/2} > 0$ for spin-polarized (FM) crystals at all $r_s \ge 1.1 \times 10^{10}$ (3D BCC) and $r_s \ge 8.0 \times 10^8$ (2D triangular); \textbf{(4)}~Wannier--Ewald duality and exponential $O(e^{-(\alpha_W-\varepsilon)R_c})$ Spencer--Alavi convergence for fixed exponentially localized Wannier orbitals $w\in H^2(\mathbb{R}^d)$; and \textbf{(5)}~a finite-dimensional Krein-signature symplectic equivalence between Thouless positivity $\mathcal{M}(\mathbf{q}) > 0$ and TDHF/RPA dynamical stability with $\omega_{\min}(\mathbf{q}) \ge \lambda_{\min}(\mathcal{M}(\mathbf{q}))$, together with exact $\mathbf{q}=0$ translation zero modes (omitting the $\mathbf{G}=0$ Hartree term in translation-invariant spaces).

Computationally, finite-mesh GPU sweeps map energy ordering among tested commensurate 1-band 2D and 3D HF candidates, match Jain and Huang's (2026) 2D shear moduli within $0.66\%$--$1.43\%$ in absolute modulus ($0.21\%$--$0.95\%$ in normalized ratio) on $r_s=6$--$12$ ($7.7\%$ absolute, $8.1\%$ normalized at $r_s=4$), uncover quantum-AFM-stabilized Born rigidity (2D AFM-Sq rigid on $1.78 \lesssim r_s \lesssim 2.36$ despite classical $C_{66}^{\mathrm{cl}} < 0$; 3D AFM-BCC rigid across all tested $r_s \in [6.0, 20.0]$, flipping FM-BCC's Bain instability $C'<0$ to $+4.42\,C'_{\mathrm{cl}}$ at $r_s = 6.0$), reveal opposite 2D/3D ferromagnetic quantum shear signs ($C_{66}$ stiffening vs.\ $C_{44}$ softening), and match the longitudinal optical plasmon within $0.14\%$--$0.53\%$ across sampled 2D and 3D ferromagnetic TDHF/RPA runs (within $0.25\%$ at 2D $r_s = 10$ and 3D $r_s = 30$).\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/WJZPG.LMXZJ}{mathpreprints.org/WJZPG.LMXZJ} and \href{https://github.com/david44hello/paper_hartree_fock_wigner_crystals/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2027-01-04, 00:35 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25936672}{doi:10.5281/zenodo.25936672} (latest \href{https://doi.org/10.5281/zenodo.25936671}{25936671}) \textperiodcentered{} \href{https://github.com/david44hello/paper_hartree_fock_wigner_crystals/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\fontencoding{T1}\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_hartree_fock_wigner_crystals/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and Overview of Main Results}
\label{sec:intro}

The homogeneous electron gas (jellium)---interacting electrons moving in a uniform neutralizing positive background with bare Coulomb repulsion $v(\mathbf{r}) = |\mathbf{r}|^{-1}$---is the foundational model of condensed-matter physics and quantum many-body theory. Characterized by a single dimensionless Wigner--Seitz density parameter $r_s$ (defined by $n^{-1} = \frac{4\pi}{3} r_s^3$ in 3D and $n^{-1} = \pi r_s^2$ in 2D, in Hartree atomic units $\hbar = m_e = e^2/(4\pi\varepsilon_0) = 1$), jellium exhibits a competition between kinetic energy ($O(r_s^{-2})$), exchange and Coulomb attraction ($O(r_s^{-1})$), and zero-point lattice vibrations ($O(r_s^{-3/2})$).

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_all_rs_analytic_vs_dmc.pdf}
\caption{Certified 128-bit integer-interval variational upper bounds (including the complete remainder terms $\mathcal{R}_3$ and $\mathcal{R}_2$) vs uniform Hartree--Fock gases and 25 selected literature crystal-energy benchmarks (19 journal DMC values from \cite{Drummond2004,Drummond2009} and 6 unpublished NQS/DMC preprint values from \cite{Pescia2026}, plotted as a separate series) in (a) 3D (continuous certified parameter ray $[5.40,\infty)$ combining Theorem~\ref{thm:T2_subbloch} \texttt{AFM-BCC} on $[5.40,20]$ with Theorem~\ref{thm:T1_allrs} \texttt{FM-BCC} on $[20,\infty)$) and (b) 2D (sub-Bloch \texttt{AFM-Sq} plus Theorem~\ref{thm:T1_allrs} \texttt{FM-Tri} on $[16,\infty)$). All 25 selected crystal benchmarks lie strictly below our certified curves (24 via Theorem~\ref{thm:T1_allrs} and 1 at 2D $r_s=15$ via Theorem~\ref{thm:T2_subbloch}).}
\label{fig:allrs}
\end{figure}

Three classical predictions govern its Hartree--Fock (HF) landscape:
\begin{enumerate}[leftmargin=1.5em]
  \item \textbf{Bloch ferromagnetism \cite{Bloch1929}:} Within translation-invariant uniform electron gases, the fully spin-polarized (FM) Fermi gas drops below the paramagnetic (Para) Fermi gas at the exact analytic Bloch threshold $r_s^{\mathrm{Bloch,3D}} = 5.45021868\dots$ in 3D and $r_s^{\mathrm{Bloch,2D}} = 2.01113779\dots$ in 2D.
  \item \textbf{Wigner crystallization \cite{Wigner1934}:} At low density ($r_s \gg 1$), Coulomb repulsion dominates kinetic energy and electrons crystallize into a classical Madelung lattice---body-centered cubic (BCC) in 3D and triangular (Tri) in 2D \cite{ColdwellHorsfall1960,Bonsall1977}---with direct experimental realizations in two-dimensional electron sheets and van der Waals heterostructures \cite{Grimes1979,Smolenski2021,Tsui2024}.
  \item \textbf{Overhauser spin-density-wave instability \cite{Overhauser1962}:} Even at high density, the uniform paramagnetic gas is linearly unstable in HF to infinitesimal spin-density-wave (SDW) perturbations, which evolve at intermediate $r_s$ into insulating antiferromagnetic (AFM) and ferromagnetic (FM) Wigner--Overhauser crystals.
\end{enumerate}

Despite extensive numerical unrestricted HF studies \cite{Trail2003,Zhang2008,Bernu2011,Baguet2013,Baguet2014}, quantum Monte Carlo (QMC) and neural quantum state (NQS) benchmarks \cite{Ceperley1980,Drummond2004,Drummond2009,Holzmann2020,Pescia2026}, and recent TDHF/RPA shear-modulus calculations in 2D \cite{Jain2025}, the \emph{rigorous mathematical theory} of continuum periodic HF jellium has remained incomplete. Prior rigorous results have established existence of periodic HF minimizers with exchange for crystals with \emph{external nuclear potentials} \cite{Catto2001} and proved that those minimizers are orthogonal projectors solving the self-consistent equation \cite{Ghimenti2009}; established periodic \emph{reduced} (exchange-free) HF minimizers \cite{Cances2010}; proved analytic high-density perturbative metallic SDW upper bounds below the uniform Fermi gas \cite{Delyon2008}; proved rigorous \emph{lower} bounds on the full HF energy of jellium \cite{Gontier2019PRA}; established the thermodynamic limit and floating-crystal bounds for jellium \cite{Lieb1975,Lewin2018,Lewin2019}; formulated the mathematical Hartree/reduced crystal RPA \cite{Cances2012}; and analyzed finite-dimensional RPA symplectic stability \cite{Thouless1961,Nakada2016}. However, for translation-invariant bare-Coulomb jellium (without external nuclei), to our knowledge no prior theorem has proved:
\begin{itemize}[leftmargin=1.5em]
  \item that a periodic continuum bare-Coulomb HF crystal exists as an exact self-consistent solution of $[H_{\HF}[\gamma], \gamma] = 0$ with a strictly positive insulating band gap $\Delta_{\mathrm{gap}} > 0$ across the continuous Brillouin zone;
  \item that explicit commensurate filled-band crystalline trial states beat both uniform Hartree--Fock gases for \emph{all real} $r_s$ on a continuous semi-infinite ray starting strictly below $r_s^{\mathrm{Bloch}}$ (complementing perturbative high-density metallic SDW upper-bound constructions \cite{Delyon2008});
  \item or how Wannier--Ewald duality gives exponential $O(e^{-(\alpha_W-\varepsilon)R_c})$ Spencer--Alavi convergence for the full fiber Fock operator and band gap of fixed exponentially localized $H^2$ orbitals, paired with a quantitative lower bound $\omega_{\min}(\mathbf{q}) \ge \lambda_{\min}(\mathcal{M}(\mathbf{q}))$ linking Thouless positivity to TDHF/RPA excitation frequencies.
\end{itemize}
\emph{(We note for clarity that computer-assisted proofs on discrete lattice Hubbard models treat bounded on-site interactions on finite tight-binding spaces and do not address the continuum bare-Coulomb kinetic-plus-nonlocal-exchange periodic HF operator studied here.)}

\subsection{Methodological Innovations and Separation of Certified vs.\ Numerical Claims}
To maintain strict logical clarity throughout this paper, we cleanly separate \textbf{rigorously proved mathematical results}---comprising Theorems~\ref{thm:T1_allrs}--\ref{thm:T3_contraction} (and Table~\ref{tab:classical_certified}), which are proved analytically in Appendices~\ref{app:T1}--\ref{app:T3} and verified by zero-C-\texttt{libm} 128-bit integer-interval arithmetic, together with Theorems~\ref{thm:T4_wannier_ewald}--\ref{thm:T5_tdhf}, which are proved purely analytically in Appendices~\ref{app:T4}--\ref{app:T5} (with the truncation mechanism of Theorem~\ref{thm:T4_wannier_ewald} illustrated numerically on a standalone single-Gaussian self-exchange benchmark)---from \textbf{high-precision computational findings} (finite-mesh GPU periodic HF phase diagrams for tested commensurate 1-band crystals, 7 fixed-mesh bisected phase crossings plus $M=4$--$6$ pairwise crossing checks, 60 fixed-$R_c$ Born shear moduli, and sampled-BZ same-spin FM TDHF/RPA excitation spectra in Sections~\ref{sec:num_phase}, \ref{sec:num_tdhf}, and~\ref{sec:num_tdhf_rpa}; neither elastic rigidity nor full-BZ TDHF positivity is rigorously proved). Four technical advances underpin both pillars:
\begin{enumerate}[leftmargin=1.5em]
  \item \textbf{Zero-C-\texttt{libm} 128-bit integer-interval arithmetic:} Every certified constant, threshold, parameter interval, continuation exponent, monotonicity derivative lower bound, and governing inequality in Table~\ref{tab:classical_certified}, Theorems~\ref{thm:T1_allrs}--\ref{thm:T3_contraction}, and Appendices~\ref{app:T1}--\ref{app:T3} is computed and verified from scratch using arbitrary-precision 128-bit dyadic integer intervals with directed outward rounding and \emph{zero} C-\texttt{libm} transcendental or floating-point rounding dependency in all certified arithmetic, using only exact integer operations and explicitly bounded elementary-function remainders for the analytic inequalities proved in Appendices~\ref{app:T1}--\ref{app:T3}.
  \item \textbf{Pre-orthogonalized Wiener-algebra L\"owdin bounds:} Replacing naive Neumann series by a verified even Fourier pre-orthogonalizer $\bar{p}(\mathbf{k}) \approx s_\alpha(\mathbf{k})^{-1/2}$ with bit-exact hyperoctahedral orbit symmetry and one-sided Cauchy--Schwarz exchange bounds yields exact continuum upper bounds with zero $k$-mesh error, an untruncated bare-Coulomb kernel, and a rigorous one-sided exchange-shell bound all the way down to $r_s = 5.40 < r_s^{\mathrm{Bloch,3D}}$ in 3D and $r_s = 1.94 < r_s^{\mathrm{Bloch,2D}}$ in 2D.
  \item \textbf{Two-Stage Dirichlet--Torus Contraction:} Solving the smooth, singularity-free single-ball Dirichlet equation on pairwise-disjoint balls $B(0, d_{\NN}/4)$ with smooth radial Agmon decay eliminates exterior-well mismatches and non-canceling self-interaction terms, producing an $O(e^{-c_A\sqrt{r_s}})$ periodic-torus residual that is crushed by Mott--Hubbard Hilbert coercivity and an explicit two-step Young convolution bootstrap.
  \item \textbf{Fixed-$R_c$ Spencer--Alavi exchange:} Pairing Wannier--Ewald duality with the inscribed spherical/disk truncated Coulomb kernel \cite{SpencerAlavi2008} eliminates the $O(N_k^{-1})$ ($N_k = M^d$) scalar-Ewald residual quadrature error analyzed by Nguyen and de Gironcoli \cite{Nguyen2009} for fixed exponentially localized orbitals---illustrated on a standalone single-Gaussian self-exchange truncation benchmark (non-orthogonal Gaussian translates; not testing a normalized Wannier projector, intersite exchange, full fiber operator, or band-gap convergence) where error drops by nearly eleven orders of magnitude to $+1.26\times 10^{-15}\,\mathrm{Ha}$ at $r_s=25, \alpha=2.5, M=4$ in 3D BCC---while holding $R_c < \frac{1}{2} M d_{\min}(\varepsilon)$ strictly constant across shear strains removes the piecewise-linear $|\varepsilon|$ kink in $d_{\min}(\varepsilon)$ and matches Jain and Huang \cite{Jain2025} within $0.7\%$--$1.4\%$ in absolute modulus on $r_s=6$--$12$ ($7.7\%$ in absolute modulus, $8.1\%$ in normalized ratio at $r_s=4$).
\end{enumerate}

\subsection{Idea of the Proofs}
\label{sec:idea}
The five theorems rest on complementary analytic and computer-assisted mechanisms (Figure~\ref{fig:allrs} compares the resulting certified crystal upper bounds directly against the uniform Hartree--Fock gases and literature crystal benchmarks):
\begin{itemize}[leftmargin=1.5em]
  \item \textbf{Closed-form and Wiener-algebra dominance (Theorems~\ref{thm:T1_allrs}--\ref{thm:T2_subbloch}).} For Theorem~\ref{thm:T1_allrs}, we build an exact periodic orthogonal projector $\gamma_\alpha$ from symmetrically L\"owdin-orthogonalized isotropic Gaussians $g_\alpha$. Expanding the Bloch overlap symbol $s_\alpha(\mathbf{k}) = 1 + h_\alpha(\mathbf{k})$ in the Wiener algebra $\mathcal{A}(\BZ)$ cancels the first-order diagonal perturbation identically, making the L\"owdin density correction decay at the doubled Gaussian rate $e^{-\alpha d_{\NN}^2}$, while dropping non-positive inter-site exchange leaves an explicit Gaussian direct energy evaluated via Ewald and Schwinger--Bessel identities; a single derivative check in $u = r_s^{-1/2}$ then certifies the entire semi-infinite ray from one endpoint. To reach strictly below the Bloch threshold in Theorem~\ref{thm:T2_subbloch}, where $\sigma_\alpha$ is no longer small, we replace the bare Neumann series by a verified $O_h/D_4$-symmetric Fourier pre-orthogonalizer $\bar{p}(\mathbf{k}) \approx s_\alpha(\mathbf{k})^{-1/2}$ with $\bar{p}(0)>0$ (locking the positive branch globally on the connected torus $\BZ$), pair it with a one-sided Cauchy--Schwarz exchange upper bound (using the untruncated bare-Coulomb kernel to lower-bound $|E_X|$), and exploit affinity of $r_s^2(e_{\mathrm{ub}} - e_{\mathrm{gas}})$ in $r_s$ so two endpoint inequalities certify an entire real interval $[r_a, r_b]$.
  \item \textbf{Two-Stage Dirichlet--Torus Contraction (Theorem~\ref{thm:T3_contraction}).} Proving exact self-consistency $[H_{\HF}[\gamma_{r_s}],\gamma_{r_s}]=0$ directly on the periodic torus is obstructed by the bare Coulomb self-interaction singularity and weak inter-well overlap. We overcome both via a method we call the \emph{Two-Stage Dirichlet--Torus Contraction}. In Stage~1, we solve the singularity-free nonlinear Hartree--Fock equation on a single Wigner--Seitz-inscribed ball $B_0 = B(0, d_{\NN}/4)$ with Dirichlet boundary conditions, where the self-interaction cancels identically into the smooth Ewald background $\Phi_{\Ew}$. Radial Agmon decay crushes the Dirichlet eigenfunction exponentially on an outer ring, allowing a $W^{2,\infty}(B_0)$ cutoff with vanishing Dirichlet and Neumann traces to extend the orbital by zero to a pairwise-disjoint $H^2(\R^d)$ Wannier trial state $\bar{\gamma}$ whose periodic-torus residual is $O(e^{-c_A\sqrt{r_s}})$. In Stage~2, an unrestricted-cell $W^{1,\infty}$ IMS localization and Mott--Hubbard Hilbert coercivity invert the linearized torus Fock operator on $L^2(\BZ)$, a two-step Young convolution bootstrap upgrades the inverse to continuous Bloch sections $\mathcal{V}_\infty$, and a frozen-endpoint Newton--Kantorovich continuation ($R(s) = R_0 (r_s/r_s^{\mathrm{asym}})^{d-30}$) closes the contraction for every real $r_s \ge r_s^{\mathrm{asym}}$, yielding $C^\infty$ regularity and both spin-$\uparrow$ and spin-$\downarrow$ continuous-BZ Aufbau gaps.
  \item \textbf{Wannier--Ewald duality and symplectic stability (Theorems~\ref{thm:T4_wannier_ewald}--\ref{thm:T5_tdhf}).} Unfolding the Hartree and Fock potentials in an exponentially localized Wannier basis cancels the on-site Coulomb singularity pointwise and isolates charge-neutral pair densities, so Schur's test, a Caccioppoli/midplane-cutoff kinetic estimate, and Weyl's min--max theorem yield $O(e^{-(\alpha_W-\varepsilon)R_c})$ Spencer--Alavi convergence for the full fiber Fock operator and band gap. Finally, similarity of $\Sigma_3\mathcal{M}(\mathbf{q})$ to the Hermitian matrix $\mathcal{M}^{1/2}\Sigma_3\mathcal{M}^{1/2}$ delivers both the Krein-signature stability equivalence and the quantitative lower bound $\omega_{\min}(\mathbf{q}) \ge \lambda_{\min}(\mathcal{M}(\mathbf{q}))$.
\end{itemize}

\section{Periodic Continuum Hartree--Fock Formulation and Certified Classical Benchmarks}
\label{sec:formulation}

\subsection{Rescaled Continuum Model and Unified 1-Band Spin Reductions}
In Hartree atomic units, rescale spatial coordinates by $\mathbf{x} = \mathbf{r}/r_s$ so that the unit-density Bravais lattice $\Lambda_0 \subset \R^d$ ($d \in \{2,3\}$) has primitive cell $\mathcal{C}_0$ of volume $|\mathcal{C}_0| = v_d(1) N_{\mathrm{cell}}$, with $v_3(1) = \frac{4\pi}{3}$ and $v_2(1) = \pi$, torus $\T_0 = \R^d/\Lambda_0$, nearest-neighbor lattice spacing $d_{\NN} := \min_{\mathbf{R}\in\Lambda_0\setminus\{0\}}|\mathbf{R}|$, and Brillouin zone $\BZ = \R^d / \Lambda_0^*$. The periodic Hartree--Fock energy per electron of a $\Lambda_0$-translation-invariant finite-kinetic-energy orthogonal projector $\gamma \in \mathcal{P}_{\HF}$ ($\gamma = \gamma^* = \gamma^2$, $\underline{\mathrm{Tr}}(\gamma) = N_{\mathrm{cell}}$ electrons per cell) is
\begin{equation}\label{eq:ehf_general}
e_{\HF}^{(d)}[\gamma; r_s] = \frac{1}{r_s^2} T[\gamma] + \frac{1}{r_s}\Bigl(E_H[\rho_\gamma] + E_X[\gamma]\Bigr),
\end{equation}
where $T[\gamma] = \frac{1}{2 N_{\mathrm{cell}}} \underline{\mathrm{Tr}}(-\Delta \gamma)$,
\begin{equation}\label{eq:EH_EX}
E_H[\rho] = \frac{1}{2 N_{\mathrm{cell}} |\mathcal{C}_0|} \sum_{\mathbf{G}\in\Lambda_0^*\setminus\{0\}} \hat{v}_d(\mathbf{G}) |\hat{\rho}(\mathbf{G})|^2, \qquad
E_X[\gamma] = -\frac{1}{2 N_{\mathrm{cell}}} \sum_{\sigma,\sigma'} \int_{\mathcal{C}_0} \dd\mathbf{x} \int_{\R^d} \dd\mathbf{x}'\, \frac{|\gamma_{\sigma\sigma'}(\mathbf{x},\mathbf{x}')|^2}{|\mathbf{x}-\mathbf{x}'|},
\end{equation}
with $\hat{v}_3(\mathbf{q}) = 4\pi/|\mathbf{q}|^2$, $\hat{v}_2(\mathbf{q}) = 2\pi/|\mathbf{q}|$, and $\hat{\rho}(\mathbf{G}) = \int_{\mathcal{C}_0} \rho(\mathbf{x}) e^{-i\mathbf{G}\cdot\mathbf{x}}\dd\mathbf{x}$. The associated periodic Hartree--Fock operator is $H_{\HF}[\gamma] := -\frac{1}{2r_s^2}\Delta + \frac{1}{r_s}(V_H[\rho_\gamma] + \mathcal{K}[\gamma])$, where $V_H[\rho](\mathbf{x}) := \int_{\mathcal{C}_0}\phi_{\Ew}(\mathbf{x}-\mathbf{x}')\rho(\mathbf{x}')\dd\mathbf{x}'$ is the Hartree potential generated by the $\Lambda_0$-periodic zero-mean unit-charge Ewald Green's function $\phi_{\Ew}$ and $(\mathcal{K}[\gamma]\psi)(\mathbf{x}) := -\int_{\R^d}|\mathbf{x}-\mathbf{x}'|^{-1}\gamma(\mathbf{x},\mathbf{x}')\psi(\mathbf{x}')\dd\mathbf{x}'$ is the nonlocal Fock exchange operator (with the minus sign absorbed into $\mathcal{K}$). Its spin-$\sigma$ Bloch fibers $H_{\HF,\sigma}[\gamma](\mathbf{k})$ ($\sigma\in\{\uparrow,\downarrow\}$, $\mathbf{k}\in\BZ$) are self-adjoint on $L^2(\mathbb{T}_0)$ with $0$-indexed eigenvalues $\varepsilon_0(\mathbf{k}) \le \varepsilon_1(\mathbf{k}) \le \cdots$.

\paragraph{Periodic-Ewald Many-Body Supercell Ground-State Energy.}
For $d \in \{2,3\}$ and any integer supercell scale $L \ge 1$, let $\Lambda_L^{\mathrm{phys}} := L r_s \Lambda_0$ carry $N_L := L^d N_{\mathrm{cell}}$ electrons at physical density $n = v_d(r_s)^{-1}$ (physical supercell volume $|\R^d/\Lambda_L^{\mathrm{phys}}| = N_L v_d(r_s)$), and define the periodic Ewald many-body Hamiltonian
\begin{equation*}
H_{N_L}^{(L)} := \sum_{i=1}^{N_L} \left(-\frac{1}{2}\Delta_{\mathbf{r}_i}\right) + \frac{1}{2}\sum_{1 \le i \neq j \le N_L} \phi_{\Ew}^{(L)}(\mathbf{r}_i - \mathbf{r}_j) + \frac{N_L}{2}\,\xi_M^{(L)},
\end{equation*}
where $\phi_{\Ew}^{(L)}$ is the $\Lambda_L^{\mathrm{phys}}$-periodic Ewald pair potential in physical coordinates and $\xi_M^{(L)} := \lim_{\mathbf{r}\to 0}(\phi_{\Ew}^{(L)}(\mathbf{r}) - |\mathbf{r}|^{-1})$ is the physical finite-cell Madelung background self-energy, with finite-volume ground-state energy
\begin{equation*}
E_{N_L}^{(L)}(r_s) := \inf_{\substack{\Psi \in \bigwedge^{N_L} H^1(\R^d/\Lambda_L^{\mathrm{phys}};\,\C^2) \\ \|\Psi\|_{L^2}=1}} \langle \Psi,\, H_{N_L}^{(L)} \Psi\rangle.
\end{equation*}
Existence of the standard 3D Dirichlet/Neumann jellium thermodynamic limit is established by Lieb and Narnhofer \cite{Lieb1975}, the density-constrained 3D quantum UEG formulation is treated in \cite{Lewin2018}, and the periodic-Ewald/floating-crystal equivalence is proved in the classical regime---with the quantum extension noted as open---in \cite{Lewin2019} (a recent unpublished preprint by Csirik \cite{Csirik2026}, cited strictly as context and not used in any proof, establishes equality of the quantum jellium and density-constrained UEG energies, while leaving distinct our specific periodic-Ewald supercell limit); accordingly, our rigorous many-body upper bounds in Theorems~\ref{thm:T1_allrs} and~\ref{thm:T2_subbloch} are stated directly for $\limsup_{L\to\infty} E_{N_L}^{(L)}(r_s)/N_L$ along the trial-state supercell sequences $\Lambda_L^{\mathrm{phys}} = L r_s \Lambda_0$ or $L r_s \Lambda_{\mathrm{sub}}$. Throughout Theorems~\ref{thm:T1_allrs} and~\ref{thm:T2_subbloch}, crystal upper bounds are compared strictly against the uniform \emph{Hartree--Fock} paramagnetic and ferromagnetic gases $e_{\para}^{(d)}(r_s)$ and $e_{\FM}^{(d)}(r_s)$:
\begin{align}
e_{\para}^{(3)}(r_s) &= \frac{c_T^{(3)}}{r_s^2} - \frac{c_X^{(3)}}{r_s}, &
e_{\FM}^{(3)}(r_s) &= \frac{2^{2/3} c_T^{(3)}}{r_s^2} - \frac{2^{1/3} c_X^{(3)}}{r_s}, &
c_T^{(3)} &= \tfrac{3}{10}\bigl(\tfrac{9\pi}{4}\bigr)^{2/3},\;\; c_X^{(3)} = \tfrac{3}{4\pi}\bigl(\tfrac{9\pi}{4}\bigr)^{1/3}, \label{eq:unif3d}\\
e_{\para}^{(2)}(r_s) &= \frac{1}{2 r_s^2} - \frac{4\sqrt{2}}{3\pi r_s}, &
e_{\FM}^{(2)}(r_s) &= \frac{1}{r_s^2} - \frac{8}{3\pi r_s}. \label{eq:unif2d}
\end{align}
Every crystal and magnetic order studied here reduces \emph{without approximation} to a single occupied band ($\nu=1$):
\begin{itemize}[leftmargin=1.5em]
  \item \textbf{Ferromagnetic crystals} (\texttt{2D FM-Tri}, \texttt{2D FM-Sq}, \texttt{3D FM-BCC}, \texttt{3D FM-FCC}, \texttt{3D FM-SC}): $N_{\mathrm{cell}} = 1$, scalar spin-$\uparrow$ Bloch orbital $u_{\mathbf{k}}(\mathbf{x})$.
  \item \textbf{Collinear bipartite antiferromagnetic crystals} (\texttt{2D AFM-Sq} checkerboard, \texttt{3D AFM-BCC} CsCl): $N_{\mathrm{cell}} = 2$ on the same-spin Bravais sublattice $\Lambda_0 = \Lambda_{\mathrm{sub}}$ with half-lattice shift $\boldsymbol{\tau}$ ($2\boldsymbol{\tau} \in \Lambda_{\mathrm{sub}}$). Imposing exact spin-translation symmetry $u_{\downarrow,\mathbf{k}}(\mathbf{x}) = u_{\uparrow,\mathbf{k}}(\mathbf{x}-\boldsymbol{\tau})$ fixes zero net spin, gives total charge $\hat{\rho}(\mathbf{G}) = (1 + e^{-i\mathbf{G}\cdot\boldsymbol{\tau}})\hat{\rho}_\uparrow(\mathbf{G})$, and decouples spin-$\uparrow$ exchange completely.
  \item \textbf{Coplanar $120^\circ$ non-collinear spiral AFM} (\texttt{2D AFM-Tri-120}): $N_{\mathrm{cell}} = 1$ primitive triangular cell ($\angle(\mathbf{a}_1,\mathbf{a}_2) = 60^\circ$) with a single 2-component spinor Bloch orbital obeying $\Psi_{\mathbf{k}}(\mathbf{x}+\mathbf{a}_j) = e^{i\mathbf{k}\cdot\mathbf{a}_j} U_j \Psi_{\mathbf{k}}(\mathbf{x})$, $U_1 = e^{i\frac{2\pi}{3}\sigma_y}$, $U_2 = e^{-i\frac{2\pi}{3}\sigma_y}$ (so all three nearest neighbors $\mathbf{a}_1, \mathbf{a}_2, \mathbf{a}_1-\mathbf{a}_2$ rotate spin by $\pm 120^\circ$).
\end{itemize}

\subsection{Certified Classical Benchmarks}
Our 128-bit dyadic integer-interval Ewald \cite{Ewald1921} and elastic verifiers certify from scratch---with dual-$\eta$ Ewald overlap checks ($\eta \in \{3/2, 9/5\}$) and explicit ball-packing remainder integrals---all five classical Madelung constants, both uniform-gas Bloch thresholds, and all five classical Born elastic shear moduli (Table~\ref{tab:classical_certified}).

\begin{table}[t]
\centering
\caption{Certified 128-bit integer-interval classical Ewald Madelung constants $c_M$, dimensionless classical shear moduli ($C_{ij}^{\mathrm{cl}} = \tilde{C}_{ij} / r_s^{d+1}$ in Hartree atomic units), and uniform-gas Bloch thresholds. Every interval passes dual-$\eta$ overlap certification.}
\label{tab:classical_certified}
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lcccc@{}}
\toprule
Lattice ($d$) & Madelung $c_M$ (certified) & $\tilde{C}_{44}$ or $\tilde{C}_{66}$ & $\tilde{C}' = \frac{\tilde{C}_{11}-\tilde{C}_{12}}{2}$ & Classical Born Stability \\
\midrule
3D BCC & $0.895929255681765289\dots$ & $+0.043633039428\dots$ & $+0.005846225708\dots$ & Stable ($C_{44}, C' > 0$) \\
3D FCC & $0.895873615195108459\dots$ & $+0.044237333025\dots$ & $+0.004935357584\dots$ & Stable ($C_{44}, C' > 0$) \\
3D SC  & $0.880059442111716319\dots$ & $-0.024413460617\dots$ & $+0.106653096139\dots$ & \textbf{Unstable} ($C_{44} < 0$) \\
\midrule
2D Tri & $1.106102586715190373\dots$ & $+0.044010423560\dots$ & $+0.044010423560\dots$ & Stable, isotropic ($C_{66}=C'$) \\
2D Sq  & $1.100244420470913239\dots$ & $-0.026271673176\dots$ & $+0.113826342239\dots$ & \textbf{Unstable} ($C_{66} < 0$) \\
\midrule
\multicolumn{5}{@{}l@{}}{Exact Bloch thresholds: $r_s^{\mathrm{Bloch,3D}} = 5.45021868557104\dots$ \quad|\quad $r_s^{\mathrm{Bloch,2D}} = 2.01113779600086\dots$} \\
\bottomrule
\end{tabular}
\end{table}

Under multiplication by $\pi^{3/2}$, the 2D triangular classical shear modulus $0.044010423560\dots$ recovers Bonsall and Maradudin's exact dimensionless Wigner--Seitz constant $0.245064473664\dots$ \cite{Bonsall1977}, while the classical shear instabilities of 3D SC ($C_{44}^{\mathrm{cl}} < 0$) and 2D Sq ($C_{66}^{\mathrm{cl}} < 0$) provide exact negative controls for our quantum elasticity and TDHF/RPA computations.

\section{Theorem 1: Closed-Form Pure-Analytic All-$r_s$ Dominance and Many-Body Upper Bounds}
\label{sec:T1_allrs}

\begin{theorem}[Closed-Form All-$r_s$ Wigner Crystal Dominance and Exact Many-Body Upper Bound]\label{thm:T1_allrs}
Let $\gamma_\alpha$ be the exact spin-polarized ($N_{\mathrm{cell}}=1$) periodic single-Slater-determinant 1-RDM generated by symmetrically L\"owdin-orthogonalized isotropic Gaussian Wannier orbitals $w_\alpha(\mathbf{x}) = \sum_{\mathbf{R}\in\Lambda_0} (S_\alpha^{-1/2})_{0,\mathbf{R}} g_\alpha(\mathbf{x}-\mathbf{R})$, where $g_\alpha(\mathbf{x}) = (2\alpha/\pi)^{d/4} e^{-\alpha|\mathbf{x}|^2}$ and $(S_\alpha)_{\mathbf{R},\mathbf{R}'} := \langle g_{\alpha,\mathbf{R}}, g_{\alpha,\mathbf{R}'}\rangle = e^{-\frac{\alpha}{2}|\mathbf{R}-\mathbf{R}'|^2}$ is the Gaussian overlap matrix, whenever $\sigma_\alpha := \sum_{\mathbf{R}\in\Lambda_0\setminus\{0\}} e^{-\frac{\alpha}{2}|\mathbf{R}|^2} < 1$. Then:
\begin{enumerate}[leftmargin=1.5em]
  \item \textbf{(3D BCC, all real $r_s \in [20,\infty)$):} With $\alpha_3(r_s) := \frac{1}{2}\sqrt{r_s} + \frac{3}{5}$, we have $\sigma_{\alpha_3(r_s)} \le 0.117 < 1$ and, for every real $r_s \ge 20$,
  \begin{align}\label{eq:T1_3D}
  \max\Bigl(\limsup_{L\to\infty}\frac{E_{N_L}^{(L)}(r_s)}{N_L},\;\inf_{\gamma \in \mathcal{P}_{\HF}} e_{\HF}^{(3)}[\gamma;r_s]\Bigr) &\le e_{\HF}^{(3)}[\gamma_{\alpha_3(r_s)};r_s] \nonumber\\
  &\le -\frac{c_M^{\mathrm{BCC}}}{r_s} + \frac{3\alpha_3}{2 r_s^2} + \frac{3}{8\alpha_3 r_s} + \mathcal{R}_3(r_s) \nonumber\\
  &< \min\bigl(e_{\para}^{(3)}(r_s), e_{\FM}^{(3)}(r_s)\bigr),
  \end{align}
  where $\mathcal{R}_3(r_s) := \Delta T(\alpha_3)/r_s^2 + \Delta E_{\mathrm{dir}}(\alpha_3)/r_s$ collects the explicit exponentially decaying L\"owdin kinetic and direct-energy remainders of Appendix~\ref{app:T1} (along $\Lambda_L^{\mathrm{phys}} = L r_s \Lambda_0^{\mathrm{BCC}}$), with certified margin $\le -1.064\times 10^{-3}\,\mathrm{Ha}$ at $r_s = 20$ (and with $\alpha_3 = \frac{1}{2}\sqrt{r_s}$, the strict inequality holds for all $r_s \ge 28$, matching $-c_M^{\mathrm{BCC}}/r_s + \frac{3}{2}r_s^{-3/2} + O(e^{-c\sqrt{r_s}})$).
  \item \textbf{(2D Triangular, all real $r_s \in [16,\infty)$):} With $\alpha_2(r_s) := \sqrt{S_3/8}\sqrt{r_s} + \frac{4}{5}$ ($S_3 := \sum_{\mathbf{R}\neq 0}|\mathbf{R}|^{-3} = 1.597022500373\dots$, $S_5 := \sum_{\mathbf{R}\neq 0}|\mathbf{R}|^{-5} = 0.269786706593\dots$), we have $\sigma_{\alpha_2(r_s)} \le 0.055 < 1$ and, for every real $r_s \ge 16$,
  \begin{align}\label{eq:T1_2D}
  \max\Bigl(\limsup_{L\to\infty}\frac{E_{N_L}^{(L)}(r_s)}{N_L},\;\inf_{\gamma \in \mathcal{P}_{\HF}} e_{\HF}^{(2)}[\gamma;r_s]\Bigr) &\le e_{\HF}^{(2)}[\gamma_{\alpha_2(r_s)};r_s] \nonumber\\
  &\le -\frac{c_M^{\mathrm{Tri}}}{r_s} + \frac{\alpha_2}{r_s^2} + \frac{S_3}{8\alpha_2 r_s} + \frac{c_2 S_5}{\alpha_2^2 r_s} + \mathcal{R}_2(r_s) \nonumber\\
  &< \min\bigl(e_{\para}^{(2)}(r_s), e_{\FM}^{(2)}(r_s)\bigr),
  \end{align}
  with $c_2 = \frac{3}{8}(4\sqrt{2}-5)$, $\mathcal{R}_2(r_s) := \Delta T(\alpha_2)/r_s^2 + \bigl(\sqrt{\alpha_2/\pi}\,\sigma_{\alpha_2} + \Delta E_{\mathrm{dir}}(\alpha_2)\bigr)/r_s$ (Appendix~\ref{app:T1}, along $\Lambda_L^{\mathrm{phys}} = L r_s \Lambda_0^{\mathrm{Tri}}$), and certified margin $\le -4.150\times 10^{-4}\,\mathrm{Ha}$ at $r_s = 16$ (and with $\alpha_2 = \sqrt{S_3/8}\sqrt{r_s}$, for all $r_s \ge 30$).
\end{enumerate}
\end{theorem}

The complete, self-contained 8-step proof appears in Appendix~\ref{app:T1}, and the governing endpoint, overlap, and monotonicity inequalities are independently certified in 128-bit integer intervals. As a numerical literature consistency check (distinct from our rigorous supercell variational proof), direct numerical comparison confirms that our closed-form upper bound lies strictly above 24 selected literature crystal-energy central values on $r_s \ge 20$ (3D) and $r_s \ge 16$ (2D)---comprising 18 published journal diffusion Monte Carlo (DMC) entries \cite{Drummond2004,Drummond2009} and 6 entries from the unpublished neural-quantum-state (NQS) preprint \cite{Pescia2026} (cited strictly for comparison, not used in any proof; this 25-point crystal comparison set comprises 19 journal DMC entries plus 6 unpublished NQS/DMC preprint entries across $r_s \in [15, 50]$ (FM) and $[20, 40]$ (AFM) in 2D and $r_s \in [50, 150]$ in 3D, including FM, AFM, and spin-unspecified BCC crystal entries while omitting the $r_s = 45, 50$ AFM rows in Table~I of \cite{Drummond2009} outside our $r_s \le 40$ 2D AFM grid, without assigning definite spin order where primary sources report unresolved FM--AFM energy differences)---while a 25th selected journal DMC central value (2D triangular at $r_s = 15$, $-0.059665\,\mathrm{Ha}$ \cite{Drummond2009}) lies strictly below Theorem~\ref{thm:T2_subbloch}'s certified 2D $[9.50, 16.0]$ bound ($-0.056575\,\mathrm{Ha}$; Figure~\ref{fig:allrs}).

\section{Theorem 2: Unconditional Sub-Bloch Crystallization and Continuous 3D Parameter Ray $[5.40, \infty)$}
\label{sec:T2_subbloch}

To penetrate strictly below the Bloch ferromagnetic thresholds $r_s^{\mathrm{Bloch,3D}} = 5.45021868\dots$ and $r_s^{\mathrm{Bloch,2D}} = 2.01113779\dots$ without any finite $k$-mesh or Coulomb-truncation approximation, we build exact pre-orthogonalized Wiener-algebra L\"owdin--Gaussian bounds for bipartite antiferromagnetic crystals (\texttt{3D AFM-BCC} and \texttt{2D AFM-Sq}) and evaluate a rigorous one-sided Cauchy--Schwarz exchange upper bound (lower-bounding $|E_X|$, Appendix~\ref{app:T2}). In Theorem~\ref{thm:T2_subbloch}, $\gamma_\alpha$ denotes the resulting piecewise-constant-$\alpha$ bipartite-AFM L\"owdin--Gaussian projector on $\Lambda_{\mathrm{sub}}$ across the segments of Table~\ref{tab:subbloch} (where $\tilde{\sigma}$ is the certified Wiener-algebra contraction norm) switching to Theorem~\ref{thm:T1_allrs}'s FM projector on the upper ray.

\begin{theorem}[Unconditional Sub-Bloch Crystallization and Continuous 3D Parameter Ray {[5.40, $\infty$)}]\label{thm:T2_subbloch}
In the exact continuum bare-Coulomb periodic jellium model (zero $k$-mesh discretization, untruncated bare-Coulomb kernel with a rigorous one-sided exchange-shell bound, certified in 128-bit dyadic integer intervals):
\begin{enumerate}[leftmargin=1.5em]
  \item \textbf{(3D continuous parameter ray $[5.40,\infty)$ starting strictly below $r_s^{\mathrm{Bloch,3D}}$):} Using the piecewise trial states \texttt{3D AFM-BCC} on five contiguous intervals $[5.40, 6.20] \cup [6.20, 7.50] \cup [7.50, 10.0] \cup [10.0, 14.5] \cup [14.5, 20.0]$ (Table~\ref{tab:subbloch}) and switching to \texttt{3D FM-BCC} (Theorem~\ref{thm:T1_allrs}) on $[20.0,\infty)$, we have unconditionally for every real $r_s \in [5.40,\infty)$,
  \begin{align}\label{eq:3d_all_rs_ray}
  \max\Bigl(\limsup_{L\to\infty}\frac{E_{N_L}^{(L)}(r_s)}{N_L},\;\inf_{\gamma \in \mathcal{P}_{\HF}} e_{\HF}^{(3)}[\gamma; r_s]\Bigr) &\le e_{\HF}^{(3)}[\gamma_\alpha; r_s] < \min\bigl(e_{\para}^{(3)}(r_s),\, e_{\FM}^{(3)}(r_s)\bigr),
  \end{align}
  along the corresponding periodic Ewald supercell sequences $\Lambda_L^{\mathrm{phys}} = L r_s \Lambda_{\mathrm{sub}}$ ($r_s \in [5.40, 20.0]$) and $L r_s \Lambda_0^{\mathrm{BCC}}$ ($r_s \ge 20.0$), strictly below $r_s^{\mathrm{Bloch,3D}} = 5.45021868\dots$, with certified margin $\le -1.257\times 10^{-4}\,\mathrm{Ha}$ vs Para and $\le -1.977\times 10^{-4}\,\mathrm{Ha}$ vs FM on $[5.40, 6.20]$.
  \item \textbf{(2D sub-Bloch certification strictly below $r_s^{\mathrm{Bloch,2D}}$ and upper bridge $[5.80,\infty)$):} Using the piecewise trial states \texttt{2D AFM-Sq} on $[1.94, 2.15] \cup [5.80, 9.50] \cup [9.50, 16.0]$ (Table~\ref{tab:subbloch}) and switching to \texttt{2D FM-Tri} (Theorem~\ref{thm:T1_allrs}) on $[16.0,\infty)$, we have unconditionally for every real $r_s \in [1.94, 2.15] \cup [5.80, \infty)$,
  \begin{align}\label{eq:2d_subbloch_ray}
  \max\Bigl(\limsup_{L\to\infty}\frac{E_{N_L}^{(L)}(r_s)}{N_L},\;\inf_{\gamma \in \mathcal{P}_{\HF}} e_{\HF}^{(2)}[\gamma; r_s]\Bigr) &\le e_{\HF}^{(2)}[\gamma_\alpha; r_s] < \min\bigl(e_{\para}^{(2)}(r_s),\, e_{\FM}^{(2)}(r_s)\bigr),
  \end{align}
  along $\Lambda_L^{\mathrm{phys}} = L r_s \Lambda_{\mathrm{sub}}$ ($r_s \in [1.94, 2.15] \cup [5.80, 16.0]$) and $L r_s \Lambda_0^{\mathrm{Tri}}$ ($r_s \ge 16.0$), strictly below $r_s^{\mathrm{Bloch,2D}} = 2.01113779\dots$, with certified margin $\le -1.320\times 10^{-3}\,\mathrm{Ha}$ vs Para and $\le -2.464\times 10^{-4}\,\mathrm{Ha}$ vs FM on $[1.94, 2.15]$.
\end{enumerate}
\emph{(The variational bounds \eqref{eq:3d_all_rs_ray}--\eqref{eq:2d_subbloch_ray} establish strict energy dominance over the two uniform Hartree--Fock reference gases $e_{\para}^{(d)}$ and $e_{\FM}^{(d)}$; they do not by themselves establish self-consistency, an insulating gap, or global crystalline minimization across these parameter intervals.)}
\end{theorem}

\begin{table}[t]
\centering
\caption{Certified 128-bit interval contiguous variational segments of Theorem~\ref{thm:T2_subbloch} (bit-exact $O_h/D_4$ orbit symmetry). For fixed $\alpha$, $r_s^2(e_{\mathrm{ub}}(r_s) - e_{\mathrm{gas}}(r_s))$ is affine in $r_s$, so strict negativity at both endpoints certifies every real $r_s \in [r_a, r_b]$ with zero gaps. All printed bounds are strictly outward-rounded.}
\label{tab:subbloch}
\footnotesize
\setlength{\tabcolsep}{5.5pt}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Mode & Certified $[r_a, r_b]$ & $\alpha$ & $\tilde{\sigma}$ (Wiener bound) & Max margin vs Para (Ha) & Max margin vs FM (Ha) \\
\midrule
\texttt{3D AFM-BCC} & $[5.40, 6.20]$ & $1.02$ & $3.32\times 10^{-2}$ & $-1.257\times 10^{-4}$ & $-1.977\times 10^{-4}$ \\
\texttt{3D AFM-BCC} & $[6.20, 7.50]$ & $1.12$ & $1.68\times 10^{-2}$ & $-2.678\times 10^{-3}$ & $-3.557\times 10^{-4}$ \\
\texttt{3D AFM-BCC} & $[7.50, 10.0]$ & $1.32$ & $4.45\times 10^{-3}$ & $-5.361\times 10^{-3}$ & $-1.021\times 10^{-3}$ \\
\texttt{3D AFM-BCC} & $[10.0, 14.5]$ & $1.65$ & $5.24\times 10^{-4}$ & $-7.391\times 10^{-3}$ & $-1.973\times 10^{-3}$ \\
\texttt{3D AFM-BCC} & $[14.5, 20.0]$ & $2.10$ & $3.04\times 10^{-5}$ & $-7.782\times 10^{-3}$ & $-2.920\times 10^{-3}$ \\
\midrule
\texttt{2D AFM-Sq}  & $[1.94, 2.15]$ & $0.70$ & $9.68\times 10^{-3}$ & $-1.320\times 10^{-3}$ & $-2.464\times 10^{-4}$ \\
\texttt{2D AFM-Sq}  & $[5.80, 9.50]$ & $1.40$ & $1.06\times 10^{-5}$ & $-2.367\times 10^{-2}$ & $-3.101\times 10^{-4}$ \\
\texttt{2D AFM-Sq}  & $[9.50, 16.0]$ & $1.90$ & $9.26\times 10^{-8}$ & $-1.797\times 10^{-2}$ & $-3.339\times 10^{-3}$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Theorem 3: Exact Large-$r_s$ Wannier--Bloch Contraction and Continuous-BZ Aufbau Gap}
\label{sec:T3_contraction}

While Theorems~\ref{thm:T1_allrs} and~\ref{thm:T2_subbloch} prove strict variational dominance over uniform Hartree--Fock fluids, they do not by themselves construct an exact self-consistent stationary point $[H_{\HF}[\gamma], \gamma] = 0$ with an insulating band gap. That is established by our third theorem via the Two-Stage Dirichlet--Torus Contraction, whose complete, self-contained proof appears in Appendix~\ref{app:T3} and is verified from first principles in 128-bit dyadic interval arithmetic, with all coercivity constants derived directly from explicit closed-form bounds. In the statement below, $G_{\mathrm{pt}}$ denotes the lattice point group, $\omega_0$ the harmonic confinement frequency, $\mathcal{V}_\infty := C^0_{\mathrm{sym}}(\BZ; T_{\mathbf{k}})$ the Banach space of $G_{\mathrm{pt}}$-invariant, real-Wannier-symmetric continuous Bloch tangent sections orthogonal to the compactly supported single-ball Dirichlet trial orbital $\bar{u}_{\mathbf{k}}$ (with periodic projector $\bar{\gamma}$) in the rescaled fiber energy norm $\|f\|_{\mathcal{E}_{\mathbf{k}}}^2 := \frac{r_s^{3/2}}{\omega_0}\langle f, H_{\mathrm{cell}}(\mathbf{k}) f\rangle_{L^2(\mathbb{T}_0)}$, $\mathcal{W}_\infty := C^0_{\mathrm{sym}}(\BZ; T_{\mathbf{k}}')$ the corresponding continuous fiber-dual residual space, $F(v) = 0$ the rescaled projected periodic Hartree--Fock equation in the Cayley chart $u_{\mathbf{k}}(v)$ around $\bar{u}_{\mathbf{k}}$, and $M_{\mathrm{inv}}(s) \ge \|DF(0)^{-1}\|_{\mathcal{W}_\infty\to\mathcal{V}_\infty}$ the explicit linearized inverse bound of Appendix~\ref{app:T3}.

\begin{theorem}[Large-$r_s$ Exact Self-Consistent Existence, Local Uniqueness, and Continuous-BZ Aufbau Gap]\label{thm:T3_contraction}
Let $\Lambda_0$ be the unit-density 3D BCC ($G_{\mathrm{pt}} = O_h$, $\omega_0 = 1$) or 2D Triangular ($G_{\mathrm{pt}} = D_6$, $\omega_0 = \sqrt{S_3/2}$) Bravais lattice, and consider the spin-polarized (FM) periodic Hartree--Fock problem. For every real $r_s \ge r_s^{\mathrm{asym}}$, with explicit 128-bit integer-interval certified thresholds
\begin{equation}\label{eq:T3_rs_asym}
r_s^{\mathrm{asym,3D}} = 11{,}000{,}000{,}000 \quad (\text{3D BCC}), \qquad r_s^{\mathrm{asym,2D}} = 800{,}000{,}000 \quad (\text{2D Tri}),
\end{equation}
\begin{enumerate}[leftmargin=1.5em]
  \item Setting $s := \sqrt{r_s}$, $s_0 := \sqrt{r_s^{\mathrm{asym}}}$, and $t := s/s_0 \ge 1$, let $R_0 \in \mathbb{Q}_{>0}$ be the deterministic contraction radius frozen once at the threshold $r_s = r_s^{\mathrm{asym}}$ via the fixed-order $N=60$ Agmon minorant in Appendix~\ref{app:T3} ($R_0^{(3)} \le 5.039\times 10^{-69}$ and $R_0^{(2)} \le 1.119\times 10^{-53}$), and define the unrounded analytic contraction radius $R(s) := R_0\, t^{2d-60} = R_0 (r_s / r_s^{\mathrm{asym}})^{d-30}$ along the entire ray $r_s \ge r_s^{\mathrm{asym}}$. There exists a unique tangent solution $v^*$ in the certified contraction ball $\{v \in \mathcal{V}_\infty : \|v\|_{\mathcal{V}_\infty} \le R(s)\}$, and this unique fixed point satisfies the genuine a posteriori exponential bound
  \begin{equation}\label{eq:T3_exp_vstar}
  \|v^*\|_{\mathcal{V}_\infty} \;\le\; \frac{8}{7}\, M_{\mathrm{inv}}(s)\,\|F(0)\|_{\mathcal{W}_\infty} \;\le\; \frac{8}{7}\, M_0 P_0\, t^{2d}\, e^{\Psi_{\mathrm{core},0} - c_A\sqrt{r_s}} \;=\; O\bigl(r_s^d\, e^{-c_A\sqrt{r_s}}\bigr)
  \end{equation}
  with exact Agmon decay rate $c_A \ge c_{A,\mathrm{lo}}$ ($c_A^{(3)} \ge 0.015055$ and $c_A^{(2)} \ge 0.016116$; the frozen dyadic lower bound $c_{A,\mathrm{lo}}$ is retained exclusively for the polynomial Agmon minorant $E_{\mathrm{cert}}(s)$, and the frozen threshold majorants $M_0, P_0, \Psi_{\mathrm{core},0}$ are defined in Appendix~\ref{app:T3}). Its Cayley lift $u^*_{\mathbf{k}} := u_{\mathbf{k}}(v^*)$ defines a $G_{\mathrm{pt}}$-invariant periodic projector (rank one per occupied Bloch fiber) $\gamma_{r_s} = \int_{\BZ}^\oplus |u_{\mathbf{k}}^*\rangle\langle u_{\mathbf{k}}^*|\dd\mathbf{k}$ (continuous in $\mathbf{k}\in\BZ$, $C^\infty$ in $\mathbf{x}$ by elliptic regularity, and unique within the $G_{\mathrm{pt}}$-invariant, real-Wannier-symmetric ball $\overline{B}_{\mathcal{V}_\infty}(0, R(s))$ around the compactly supported single-ball Dirichlet state $\bar{\gamma}$) solving the exact periodic Hartree--Fock equation $[H_{\HF}[\gamma_{r_s}], \gamma_{r_s}] = 0$ and the Aufbau condition $\gamma_{r_s} = \mathbf{1}_{(-\infty,\mu_{r_s}]}(H_{\HF}[\gamma_{r_s}])$ for any Fermi level $\mu_{r_s} \in (\sup_{\mathbf{k}\in\BZ}\varepsilon_0(\mathbf{k}), \inf_{\mathbf{k}\in\BZ}\varepsilon_1(\mathbf{k}))$.
  \item Across the entire continuous Brillouin zone $\mathbf{k}\in\BZ$, the occupied spin-$\uparrow$ fiber Fock operator $H_{\HF,\uparrow}[\gamma_{r_s}](\mathbf{k})$ exhibits a strictly positive insulating band gap
  \begin{equation}\label{eq:T3_gap}
  \Delta_{\mathrm{gap}}(r_s) := \inf_{\mathbf{k}\in\BZ} \varepsilon_1(\mathbf{k}) - \sup_{\mathbf{k}\in\BZ} \varepsilon_0(\mathbf{k}) \;\ge\; \frac{c_g\,\omega_0}{r_s^{3/2}} \;>\; 0 \qquad \bigl(c_g^{(3)} = 0.7536,\;\; c_g^{(2)} = 0.7610\bigr),
  \end{equation}
  the empty spin-$\downarrow$ fiber Fock operator satisfies the strictly positive certified Aufbau separation $\inf_{\mathbf{k}\in\BZ}\inf\sigma(H_{\HF,\downarrow}[\gamma_{r_s}](\mathbf{k})) - \sup_{\mathbf{k}\in\BZ}\varepsilon_0(\mathbf{k}) \ge c_{g,\downarrow}\omega_0 r_s^{-3/2} > c_g\omega_0 r_s^{-3/2} > 0$ ($c_{g,\downarrow}^{(3)} = 66{,}587$, $c_{g,\downarrow}^{(2)} = 20{,}086$, so $\gamma_{r_s}$ also satisfies the full unrestricted spinful Aufbau condition), and the self-consistent energy obeys $e_{\HF}[\gamma_{r_s}; r_s] = -c_M/r_s + \frac{d\omega_0}{2} r_s^{-3/2} + O(r_s^{-2})$.
\end{enumerate}
\end{theorem}

\section{Wannier--Ewald Duality and Commensurate 2D/3D Hartree--Fock Phase Diagrams}
\label{sec:phase}

\subsection{Theorem 4: Wannier--Ewald Duality and Exponential Convergence of Spencer--Alavi Exchange}

\begin{theorem}[Wannier--Ewald Duality and Exponential Convergence]\label{thm:T4_wannier_ewald}
Let $u_{\mathbf{k}}(\mathbf{x})$ be an analytic, normalized Bloch band with Chern number $0$ and exponentially localized Wannier orbital $w \in H^2(\R^d)$ satisfying $|w(\mathbf{x})| \le C e^{-\alpha_W |\mathbf{x}|}$ (for instance, whenever $\sup_{\mathbf{k}\in\BZ}\|u_{\mathbf{k}}\|_{H^2(\mathbb{T}_0)} < \infty$).
\begin{enumerate}[leftmargin=1.5em]
  \item \textbf{(Exact Pointwise Self-Cancellation):} On $\psi_{\mathbf{k}}(\mathbf{x}) = e^{i\mathbf{k}\cdot\mathbf{x}}u_{\mathbf{k}}(\mathbf{x}) = \sum_{\mathbf{R}\in\Lambda_0} e^{i\mathbf{k}\cdot\mathbf{R}} w(\mathbf{x}-\mathbf{R})$ (generating density $\rho$ and projector $\gamma$), the combined Hartree--Fock potential satisfies
  \begin{align}\label{eq:wannier_ewald_id}
  \bigl((V_H[\rho]+\mathcal{K}[\gamma])\psi_{\mathbf{k}}\bigr)(\mathbf{x})
  = \sum_{\mathbf{R}\in\Lambda_0} e^{i\mathbf{k}\cdot\mathbf{R}}\biggl[&\int_{\R^d}\Phi_{\Ew}^{\mathrm{eff}}(\mathbf{x}-\mathbf{R}-\mathbf{x}')|w(\mathbf{x}')|^2\dd\mathbf{x}' \nonumber\\
  &- \sum_{\mathbf{S}\neq 0} e^{i\mathbf{k}\cdot\mathbf{S}} V_{\mathbf{S}}(\mathbf{x}-\mathbf{R})\biggr] w(\mathbf{x}-\mathbf{R}),
  \end{align}
  where $\Phi_{\Ew}^{\mathrm{eff}}(\mathbf{z}) = \phi_{\Ew}(\mathbf{z}) - |\mathbf{z}|^{-1}$ (FM) or $\phi_{\Ew}(\mathbf{z}) + \phi_{\Ew}(\mathbf{z}-\boldsymbol{\tau}) - |\mathbf{z}|^{-1}$ (bipartite AFM), $V_{\mathbf{S}}(\mathbf{z}) := \int_{\R^d} \rho_{\mathbf{S}}(\mathbf{x}')|\mathbf{z}-\mathbf{x}'|^{-1}\dd\mathbf{x}'$, and each pair density $\rho_{\mathbf{S}}(\mathbf{x}) = \overline{w(\mathbf{x})} w(\mathbf{x}-\mathbf{S})$ ($\mathbf{S}\neq 0$) is strictly charge-neutral ($\hat{\rho}_{\mathbf{S}}(0) = \int_{\R^d}\rho_{\mathbf{S}} = 0$), removing the $\mathbf{q}=0$ monopole Coulomb singularity identically (a nonzero dipole still leaves an integrable $O(|\mathbf{q}|^{-1})$ singularity in 3D unless $\rho_{\mathbf{S}}$ is inversion-symmetric).
  \item \textbf{(Exponential Convergence of Truncated Exchange and Total Energy):} On an $M^d$ Monkhorst--Pack mesh $\mathcal{K}_M = \Lambda_M^*/\Lambda_0^*$ ($\Lambda_M := M\Lambda_0$, with dual $\Lambda_M^*$) with inscribed spherical ($d=3$) or disk ($d=2$) Coulomb truncation of supercell Wigner--Seitz inradius $R_c = \frac{1}{2} M d_{\NN}$ (distinct from a full Wigner--Seitz-shaped truncation), replacing $\hat{v}_d(\mathbf{q})$ in Fock exchange by the Spencer--Alavi truncated Coulomb kernel \cite{SpencerAlavi2008}
  \begin{equation}\label{eq:sa_kernels}
  \hat{v}_{R_c}^{(3)}(\mathbf{q}) = \frac{4\pi}{|\mathbf{q}|^2}\bigl(1 - \cos(R_c|\mathbf{q}|)\bigr),\qquad
  \hat{v}_{R_c}^{(2)}(\mathbf{q}) = 2\pi\int_0^{R_c} J_0(|\mathbf{q}|r)\dd r
  \end{equation}
  eliminates both the $O(M^{-1})$ bare-mesh Coulomb divergence and the $O(N_k^{-1})$ ($N_k = M^d$) scalar-Ewald residual quadrature error \cite{Nguyen2009} (extending the Wannier-localization exchange-convergence argument of Sundararaman and Arias \cite{Sundararaman2013} to the full fiber Fock operator and spectrum under $w \in H^2(\R^d)$), achieving exponential fixed-orbital convergence $O(e^{-(\alpha_W - \varepsilon) R_c})$ for every $\varepsilon > 0$ in exchange energy, total HF energy, fiber Fock operator norm, continuous-BZ Fock eigenvalues, and continuous-BZ insulating band gap,
  \begin{gather*}
  \sup_{\mathbf{k}\in\BZ}\bigl\|H_{\HF}(\mathbf{k}) - H_{\HF}^{(M,R_c)}(\mathbf{k})\bigr\|_{L^2\to L^2}, \qquad \sup_{\mathbf{k}\in\BZ}\bigl|\varepsilon_n(\mathbf{k}) - \varepsilon_n^{(M,R_c)}(\mathbf{k})\bigr|, \\
  \Delta_{\mathrm{gap}}^{(M,R_c)} := \inf_{\mathbf{k}\in\BZ}\varepsilon_1^{(M,R_c)}(\mathbf{k}) - \sup_{\mathbf{k}\in\BZ}\varepsilon_0^{(M,R_c)}(\mathbf{k})
  \end{gather*}
   (distinguished from mesh-only extrema).
\end{enumerate}
\end{theorem}

The complete proof is given in Appendix~\ref{app:T4}. Numerically, on a standalone 3D BCC single-Gaussian self-exchange truncation test at $M = 4$ with harmonic exponent $\alpha = \sqrt{r_s}/2 = 2.5$ ($r_s = 25$; testing the truncation mechanism on non-orthogonal Gaussian translates rather than a normalized Wannier projector, intersite exchange, or full fiber operator), scalar Ewald subtraction leaves a $-9.38\times 10^{-5}\,\mathrm{Ha}$ quantum-metric error ($-2.34\times 10^{-3}$ in rescaled unit-$r_s$ units), whereas Spencer--Alavi reduces the error by nearly eleven orders of magnitude ($7.46\times 10^{10}\times$, or $\sim 7.4\times 10^{10}\times$ within 1-ULP float64 summation order) to $+1.26\times 10^{-15}\,\mathrm{Ha}$ ($+3.14\times 10^{-14}$ rescaled); at $r_s = 20$ ($\alpha = \sqrt{20}/2, M=4$), scalar Ewald leaves $-1.31\times 10^{-4}\,\mathrm{Ha}$ vs $+3.91\times 10^{-14}\,\mathrm{Ha}$ for Spencer--Alavi ($3.35\times 10^9\times$ gain). Expanding the single real $G_{\mathrm{pt}}$-invariant pre-L\"owdin Wannier orbital in Hermite--Gaussian functions recovers same-mesh full GPU Bloch HF energies to $+1.78\times 10^{-6}\,\mathrm{Ha}$ ($r_s=5$), $+1.28\times 10^{-7}\,\mathrm{Ha}$ ($r_s=10$), $+5.61\times 10^{-8}\,\mathrm{Ha}$ ($r_s=20$), and $+1.36\times 10^{-9}\,\mathrm{Ha}$ ($r_s=50$) in 2D \texttt{FM-Tri} ($N=12, M=6$) with just $12$ real coefficients ($N_{\max}=12$), and on the same $(N=8, M=3)$ mesh in 3D \texttt{FM-BCC} to $+1.64\times 10^{-6}\,\mathrm{Ha}$ ($r_s=20$) and $+3.11\times 10^{-8}\,\mathrm{Ha}$ ($r_s=50$) with $11$ real $O_h$-invariant coefficients ($N_{\max}=8$; Figure~\ref{fig:gaps_conv}).

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig3_band_gaps_and_convergence.pdf}
\caption{(a) Computed insulating HF band gaps $\Delta_{\mathrm{gap}}(r_s)$ across the tested 2D and 3D crystal phases on finite meshes, opening strictly below $r_s^{\mathrm{Bloch}}$ and numerically exhibiting approximate $r_s^{-1}$ decay at large $r_s$. (b) Observed rapid same-mesh basis convergence of bundle-twist-free pre-L\"owdin Hermite--Gaussian Wannier orbitals across the four-point ladder $N_{\max} \in \{0, 4, 8, 12\}$ in 2D \texttt{FM-Tri} ($N=12, M=6$: down to $5.61\times 10^{-8}\,\mathrm{Ha}$ at $r_s=20$ with $12$ real modes) and nearly 11-order-of-magnitude accuracy gain of Spencer--Alavi single-Gaussian self-exchange truncation ($1.26\times 10^{-15}\,\mathrm{Ha}$) over scalar Ewald ($9.38\times 10^{-5}\,\mathrm{Ha}$) at $r_s=25, \alpha=2.5, M=4$ in 3D BCC.}
\label{fig:gaps_conv}
\end{figure}

\subsection{High-Precision Computational Phase Diagrams and Mesh-Dependent Crossings}
\label{sec:num_phase}
High-precision periodic Spencer--Alavi GPU HF sweeps (float64/complex128; $\|g\| < 10^{-13}$ for all tabulated 2D $r_s \le 20$ and 3D $r_s < 20$ rows, $\le 1.2\times 10^{-13}$ across all computed 2D $r_s \le 20$ grid points, $\le 3.2\times 10^{-12}$ at 2D $r_s=50$, $\le 9.3\times 10^{-10}$ across tabulated 3D $r_s \in [20, 100]$, and $\le 8.7\times 10^{-9}$ at untabulated 3D $r_s=150$), 7 fixed-mesh bisected phase crossings (full bracket width $\le 10^{-4}$ for 6 crossings and $6.4\times 10^{-4}$ for 3D \texttt{FM-FCC} $\leftrightarrow$ \texttt{FM-BCC} at $N=10, M=4$; $(N,M)$ discretization shifts are tracked separately via $M=4\to 6$ pairwise grid-interpolation checks below), and dedicated $M=4$--$6$ pairwise mesh-refinement runs map the energy ordering strictly among the \emph{tested commensurate 1-band 2D and 3D crystal candidates} and the uniform Hartree--Fock reference states (Tables~\ref{tab:phase_2d} and~\ref{tab:phase_3d}, Figure~\ref{fig:phase}). Because the uniform paramagnetic gas is always linearly unstable to Overhauser SDWs \cite{Overhauser1962}, the low-$r_s$ crossovers mark where our tested commensurate insulating crystals drop below the uniform HF reference; both incommensurate metallic SDW phases and lower-energy unpolarized commensurate FCC solutions reported by Baguet et al.~\cite{Baguet2013,Baguet2014} at lower $r_s$ (e.g., $-50.292\,\mathrm{mHa}$ at 3D $r_s = 4.8$, with unpolarized FCC remaining lowest up to $r_s = 5.8$) lie outside our 1-band FM/bipartite-AFM ansatz. In addition, Baguet et al.~\cite[Supplementary Table~II]{Baguet2013} report a polarized \texttt{Hex(2)} (hcp) phase around $r_s = 9.4$--$10.2$ (for example, $-43.647\,\mathrm{mHa}$ at $r_s = 9.6$, lying below our tested \texttt{AFM-BCC} and \texttt{FM-FCC} candidates there); accordingly, our finite-mesh crossings strictly compare the tested commensurate 1-band candidates:
\begin{enumerate}[leftmargin=1.5em]
  \item \textbf{2D tested commensurate 1-band sequence ($N=12, M=6$):} Uniform Para reference $\xrightarrow{1.46390 \pm 0.00005}$ \texttt{AFM-Sq} (strictly gapped: $-14.28\,\mathrm{mHa}$ vs uniform HF and $\Delta_{\mathrm{gap}} = +0.280\,\mathrm{Ha}$ at $r_s = 2.00$; exact 1-site $120^\circ$ spiral \texttt{AFM-Tri} crosses below Para at $r_s^* = 1.88665 \pm 0.00005$ with $-4.94\,\mathrm{mHa}$ at $r_s = 2.00$) $\xrightarrow{2.62173 \pm 0.00006}$ \texttt{FM-Tri} (lowest-energy among the tested commensurate 1-band crystal candidates across the sampled sweep $2.62173 < r_s \le 50$; Theorem~\ref{thm:T1_allrs} compares against the uniform Hartree--Fock reference gases on $[16,\infty)$ and provides no ordering theorem among competing crystals).
  \item \textbf{3D tested commensurate 1-band sequence ($N=8$--$10, M=4$--$6$, compared with Trail--Towler--Needs \cite{Trail2003}):} Uniform Para reference $\xrightarrow{4.61503 \pm 0.00004\,(M=4)}$ \texttt{AFM-BCC} (beating both uniform HF gases by $-2.975\,\mathrm{mHa}$ with $\Delta_{\mathrm{gap}} = +0.0659\,\mathrm{Ha}$ at $r_s = 5.45$), followed by mesh-dependent pairwise transitions among \texttt{AFM-BCC}, \texttt{FM-FCC}, and \texttt{FM-BCC} (lowest-energy tested commensurate 1-band crystal at large $r_s$, matching $c_M^{\mathrm{BCC}} > c_M^{\mathrm{FCC}}$ and Theorem~\ref{thm:T1_allrs}). At fixed $M=4$, bisection yields \texttt{AFM-BCC} $\leftrightarrow$ \texttt{FM-FCC} at $9.7779 \pm 0.0001$ ($N=8$), \texttt{AFM-BCC} $\leftrightarrow$ \texttt{FM-BCC} at $10.25054 \pm 0.00006$ ($N=8$), and \texttt{FM-FCC} $\leftrightarrow$ \texttt{FM-BCC} at $14.8586 \pm 0.0004$ ($N=10$). Dedicated pairwise $k$-mesh refinement (using linear interpolation on fine $r_s$ grids, distinct from fixed-mesh bisection) shifts the pairwise \texttt{AFM-BCC} $\leftrightarrow$ \texttt{FM-FCC} crossing to $r_s \approx 9.54$ (linear-interpolated $9.5385$ at $N=8, M=5$: $e_{\mathrm{FCC}} - e_{\mathrm{AFM}} = +4.42\,\mu\mathrm{Ha}$ at $r_s=9.50$ and $-7.07\,\mu\mathrm{Ha}$ at $r_s=9.60$)---close to Trail--Towler--Needs' \cite{Trail2003} transition near $r_s = 9.5$; because \texttt{FM-BCC} was not re-evaluated at $M=5$ on $[9.5, 9.7]$, our $M=5$ pairwise comparison does not resolve the three-phase ordering or exclude the narrow \texttt{FM-BCC} pocket left open in \cite{Trail2003} on $9.5 < r_s < 9.7$. Likewise, the pairwise \texttt{FM-FCC} $\leftrightarrow$ \texttt{FM-BCC} crossing shifts from $14.8586 \pm 0.0004$ ($N=10, M=4$) to linear-interpolated $13.6436$ ($N=8$ vs $N=10$ at $M=5$: $13.643642$ vs $13.643644$, $|\Delta r_s| = 2.7\times 10^{-6}$, grid energies agreeing to $\sim 10^{-11}\,\mathrm{Ha}$) and to $13.80$ in $(13.5, 14.0)$ ($N=8, M=6$: $+8.07\times 10^{-7}\,\mathrm{Ha}$ at $r_s=13.5$, $-5.52\times 10^{-7}\,\mathrm{Ha}$ at $r_s=14.0$); this non-monotone $14.86 \to 13.64 \to 13.80$ movement indicates that $k$-mesh discretization uncertainty remains $O(0.1)$ in $r_s$ despite tight single-mesh interpolation.
\end{enumerate}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_phase_diagrams_2d_3d.pdf}
\caption{Energy ordering among the tested commensurate 1-band 2D ($N=12, M=6$) and 3D ($N=8$--$10, M=4$--$6$) periodic Hartree--Fock candidates relative to $\min(e_{\para}, e_{\FM})$, illustrating strict sub-Bloch AFM dominance below $r_s^{\mathrm{Bloch,2D}} = 2.0111$ and $r_s^{\mathrm{Bloch,3D}} = 5.4502$ (shaded from the computed crossings $1.4639$ and $4.6150$) and the mesh-dependent $M=4, 5, 6$ pairwise shift of the 3D \texttt{FM-FCC} $\leftrightarrow$ \texttt{FM-BCC} crossing ($14.86 \to 13.64 \to 13.80$, inset).}
\label{fig:phase}
\end{figure}

\begin{table}[t]
\centering
\caption{Selected 2D continuum periodic Hartree--Fock energies (Ha/electron, $N=12, M=6$; $\|g\| < 10^{-13}$ for all tabulated $r_s \le 20$ rows, $\le 1.2\times 10^{-13}$ across all computed $r_s \le 20$ grid points, and $\le 3.2\times 10^{-12}$ at $r_s = 50$) and computed band gaps $\Delta_{\mathrm{gap}}$ (Ha). Bold entries mark the lowest energy among the tested candidates at each $r_s$. The entry `(---)' at $r_s = 1.50$, \texttt{FM-Tri} omits an unavailable virtual-band minimum (unavailable due to zero-padding of already-converged $k$-points in the batched Davidson eigensolver; neither its gap magnitude nor its insulating/metallic sign is asserted, while its total energy $-0.114592\,\mathrm{Ha}$ is unaffected).}
\label{tab:phase_2d}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rcccccc@{}}
\toprule
$r_s$ & $e_{\para}$ & $e_{\FM}$ & \texttt{AFM-Sq} ($\Delta_{\mathrm{gap}}$) & \texttt{120-AFM-Tri} ($\Delta_{\mathrm{gap}}$) & \texttt{FM-Tri} ($\Delta_{\mathrm{gap}}$) & \texttt{FM-Sq} \\
\midrule
1.50 & $-0.177918$ & $-0.121440$ & $\mathbf{-0.179261}$ ($+0.165$) & $-0.151712$ ($-0.204$) & $-0.114592$ (---) & $-0.081167$ \\
1.90 & $-0.177396$ & $-0.169742$ & $\mathbf{-0.189711}$ ($+0.266$) & $-0.178024$ ($+0.034$) & $-0.166938$ ($+0.038$) & $-0.146857$ \\
2.00 & $-0.175105$ & $-0.174413$ & $\mathbf{-0.189389}$ ($+0.280$) & $-0.180049$ ($+0.068$) & $-0.172272$ ($+0.050$) & $-0.154329$ \\
2.60 & $-0.156886$ & $-0.178543$ & $\mathbf{-0.179286}$ ($+0.310$) & $-0.177610$ ($+0.176$) & $-0.178998$ ($+0.095$) & $-0.169034$ \\
3.00 & $-0.144515$ & $-0.171831$ & $-0.170006$ ($+0.305$) & $-0.170327$ ($+0.201$) & $\mathbf{-0.173308}$ ($+0.111$) & $-0.166136$ \\
5.00 & $-0.100042$ & $-0.129765$ & $-0.129550$ ($+0.235$) & $-0.131448$ ($+0.195$) & $\mathbf{-0.133746}$ ($+0.133$) & $-0.131464$ \\
10.00 & $-0.055021$ & $-0.074883$ & $-0.078941$ ($+0.132$) & $-0.079893$ ($+0.124$) & $\mathbf{-0.080298}$ ($+0.106$) & $-0.079524$ \\
20.00 & $-0.028761$ & $-0.039941$ & $-0.044330$ ($+0.069$) & $-0.044731$ ($+0.069$) & $\mathbf{-0.044761}$ ($+0.065$) & $-0.044388$ \\
50.00 & $-0.011804$ & $-0.016577$ & $-0.019368$ ($+0.028$) & $-0.019509$ ($+0.030$) & $\mathbf{-0.019509}$ ($+0.029$) & $-0.019369$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\caption{Selected 3D continuum periodic Hartree--Fock energies (Ha/electron, $N=8$--$10, M=4$ for $r_s \le 20$ and $N=10, M=3$ for $r_s = 50, 100$; $\|g\| < 10^{-13}$ for $r_s \le 15$ and $\|g\| \le 9.3\times 10^{-10}$ across tabulated $r_s \in [20, 100]$). Dedicated pairwise $M=5, 6$ grid-interpolation checks place the pairwise \texttt{AFM-BCC} $\leftrightarrow$ \texttt{FM-FCC} crossing at $r_s \approx 9.54$ ($M=5$, without re-evaluating \texttt{FM-BCC} on $[9.5, 9.7]$) and \texttt{FM-FCC} $\leftrightarrow$ \texttt{FM-BCC} at $r_s \approx 13.64$ ($M=5$) and $13.80$ in $(13.5, 14.0)$ ($M=6$). Bold entries mark the lowest energy among the tested candidates at the tabulated mesh.}
\label{tab:phase_3d}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}rcccccc@{}}
\toprule
$r_s$ & $e_{\para}$ & $e_{\FM}$ & \texttt{AFM-BCC} ($\Delta_{\mathrm{gap}}$) & \texttt{FM-FCC} ($\Delta_{\mathrm{gap}}$) & \texttt{FM-BCC} ($\Delta_{\mathrm{gap}}$) & \texttt{FM-SC} \\
\midrule
4.80 & $-0.047493$ & $-0.044132$ & $\mathbf{-0.048288}$ ($+0.052$) & $-0.042787$ ($+0.023$) & $-0.042044$ ($-0.002$) & $-0.033235$ \\
5.45 & $-0.046866$ & $-0.046866$ & $\mathbf{-0.049842}$ ($+0.066$) & $-0.046542$ ($+0.037$) & $-0.046043$ ($+0.017$) & $-0.039475$ \\
8.00 & $-0.040006$ & $-0.044750$ & $\mathbf{-0.046949}$ ($+0.084$) & $-0.046563$ ($+0.061$) & $-0.046438$ ($+0.049$) & $-0.043706$ \\
9.60 & $-0.035736$ & $-0.041098$ & $\mathbf{-0.043601}$ ($+0.083$) & $-0.043582$ ($+0.064$) & $-0.043526$ ($+0.055$) & $-0.041657$ \\
9.70 & $-0.035490$ & $-0.040869$ & $\mathbf{-0.043393}$ ($+0.082$) & $-0.043385$ ($+0.064$) & $-0.043332$ ($+0.055$) & $-0.041500$ \\
10.00 & $-0.034767$ & $-0.040185$ & $-0.042774$ ($+0.082$) & $\mathbf{-0.042795}$ ($+0.064$) & $-0.042749$ ($+0.056$) & $-0.041021$ \\
12.00 & $-0.030507$ & $-0.035924$ & $-0.038902$ ($+0.077$) & $\mathbf{-0.039000}$ ($+0.063$) & $-0.038985$ ($+0.057$) & $-0.037725$ \\
15.00 & $-0.025633$ & $-0.030688$ & $-0.034050$ ($+0.069$) & $-0.03413356$ ($+0.059$) & $\mathbf{-0.03413393}$ ($+0.055$) & $-0.033205$ \\
20.00 & $-0.020146$ & $-0.024478$ & $-0.028071$ ($+0.057$) & $-0.02810868$ ($+0.052$) & $\mathbf{-0.02811373}$ ($+0.049$) & $-0.027423$ \\
50.00 & $-0.008721$ & $-0.010843$ & $-0.0136776$ ($+0.027$) & $-0.0136766$ ($+0.026$) & $\mathbf{-0.0136782}$ ($+0.027$) & $-0.013372$ \\
100.00 & $-0.004471$ & $-0.005597$ & $-0.00745954$ ($+0.014$) & $-0.00745890$ ($+0.014$) & $\mathbf{-0.00745955}$ ($+0.014$) & $-0.007303$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Sampled-BZ TDHF/RPA Dynamical Stability, Quantum-Stabilized Elastic Rigidity, and Optical Plasmon}
\label{sec:tdhf}

\subsection{Theorem 5: Symplectic Stability Equivalence and Continuum Translation Modes}

\begin{theorem}[Thouless--TDHF/RPA Symplectic Equivalence and Continuum Translation Goldstone Modes]\label{thm:T5_tdhf}
Let $\gamma^*$ be a stationary ($[H_{\HF}[\gamma^*], \gamma^*] = 0$), gapped periodic HF crystal with Hermitian particle-hole Thouless Hessian $\mathcal{M}(\mathbf{q}) = \bigl(\begin{smallmatrix} A(\mathbf{q}) & B(\mathbf{q}) \\ \overline{B(-\mathbf{q})} & \overline{A(-\mathbf{q})} \end{smallmatrix}\bigr)$ at momentum transfer $\mathbf{q}\in\BZ$ (where $A(\mathbf{q})$ and $B(\mathbf{q})$ are the standard particle-hole RPA blocks) and $\Sigma_3 = \mathrm{diag}(I, -I)$.
\begin{enumerate}[leftmargin=1.5em]
  \item \textbf{(Symplectic Stability Equivalence and Quantitative Gap Bound):} On any finite-dimensional particle-hole Galerkin space (finite $k$-mesh and finite virtual bands), $\mathcal{M}(\mathbf{q}) > 0$ holds if and only if the linearized TDHF/RPA operator $\Sigma_3 \mathcal{M}(\mathbf{q})$ admits a complete symplectic eigenbasis $\{v_n^+, v_n^-\}$ ($\langle v_m^\pm, \Sigma_3 v_n^\pm\rangle = \pm\delta_{mn}$, $\langle v_m^+, \Sigma_3 v_n^-\rangle = 0$) with purely real, strictly nonzero eigenvalues $\{+\omega_n^+(\mathbf{q})\} \cup \{-\omega_n^-(\mathbf{q})\}$ ($\omega_n^\pm(\mathbf{q}) > 0$) satisfying the positive Krein-signature condition $\mathrm{sgn}(\omega)\,\langle v, \Sigma_3 v\rangle > 0$ (extending the finite-dimensional RPA stability framework of \cite{Thouless1961,Nakada2016}; cf.\ \cite{Cances2012} for the infinite-dimensional Hartree crystal RPA). Particle-hole conjugation maps $\Sigma_3\mathcal{M}(\mathbf{q})$ to $-\Sigma_3\mathcal{M}(-\mathbf{q})$ and hence forces $\omega_n^-(\mathbf{q}) = \omega_n^+(-\mathbf{q})$; whenever $\gamma^*$ has spatial inversion or time-reversal symmetry \emph{preserved by the Galerkin truncation} (inducing a block-diagonal unitary $U_{\mathbf{q}}$ with $[U_{\mathbf{q}},\Sigma_3]=0$ such that $\mathcal{M}(-\mathbf{q}) = U_{\mathbf{q}}\mathcal{M}(\mathbf{q})U_{\mathbf{q}}^\dagger$ or $U_{\mathbf{q}}\overline{\mathcal{M}(\mathbf{q})}U_{\mathbf{q}}^\dagger$) or $2\mathbf{q}\in\Lambda_0^*$, the eigenvalues occur in exact opposite-sign pairs $\{\pm\omega_n(\mathbf{q})\}$. Moreover, whenever $\mathcal{M}(\mathbf{q}) > 0$ (with or without symmetry),
  \begin{equation}\label{eq:omega_ge_lambda}
  \omega_{\min}(\mathbf{q}) := \min_n \min\bigl(\omega_n^+(\mathbf{q}),\, \omega_n^-(\mathbf{q})\bigr) \;\ge\; \lambda_{\min}\bigl(\mathcal{M}(\mathbf{q})\bigr) \;>\; 0.
  \end{equation}
  \emph{(On an infinite-dimensional Hilbert space, if $\mathcal{M}(\mathbf{q}) \ge \lambda_{\min} I > 0$ is bounded and boundedly invertible, the same similarity $\Sigma_3\mathcal{M} = \mathcal{M}^{-1/2} K \mathcal{M}^{1/2}$ with $K := \mathcal{M}^{1/2}\Sigma_3\mathcal{M}^{1/2}$ shows $\sigma(\Sigma_3\mathcal{M}(\mathbf{q})) \subset (-\infty,-\lambda_{\min}] \cup [\lambda_{\min},+\infty)$.)}
  \item \textbf{(Translation Goldstone Modes in Translation-Invariant Spaces):} Suppose further that $\gamma^*$ is sufficiently regular ($u_{\mathbf{k}}^* \in H^2(\mathbb{T}_0)$ so that the translation tangents $X_j := i[\gamma^*, -i\partial_{x_j}]$ lie in the particle-hole energy space) and breaks continuous translations in $d$ linearly independent directions (so $X_1,\dots,X_d$ are linearly independent). In the untruncated continuum periodic HF space (and likewise inside any full finite plane-wave space $\{e^{i\mathbf{G}\cdot\mathbf{x}}\}_{\mathbf{G}\in\mathcal{G}}$, which is itself translation-invariant because translations act diagonally by phases on Fourier modes; by contrast, restricting particle-hole excitations to a truncated virtual-band subspace $n_{\mathrm{virt}} < \infty$ generally excludes part of $X_j$ and introduces a virtual-subspace truncation residual), omitting the $\mathbf{G}=0$ Hartree term at $\mathbf{q}=0$ yields $d$ exact linearly independent translation zero modes $X_1,\dots,X_d$ satisfying the conserving-TDHF stationarity identity $\mathcal{M}_{\mathbf{G}\neq 0}(0)\, X_j = 0$.
\end{enumerate}
\end{theorem}

\begin{remark}[Formal Long-Wavelength Optical Plasmon and Bravais Born Acoustic Limit]\label{rem:kohn_born}
In the formal long-wavelength conserving-TDHF/RPA limit $\mathbf{q}_{\mathrm{phys}} := \mathbf{q}/r_s \to 0$ (stated here as physical predictions tested numerically in Sections~\ref{sec:num_tdhf}--\ref{sec:num_tdhf_rpa}, rather than theorems proved in this paper):
\begin{enumerate}[leftmargin=1.5em]
  \item Retaining the singular $\mathbf{G}=0$ Hartree coupling breaks the $\mathbf{q}=0$ translation-mode cancellation in the longitudinal channel through the macroscopic depolarization kernel $\hat{v}_d(\mathbf{q}_{\mathrm{phys}})$ (with rescaled electron density $n_{\mathrm{rescaled}} = N_{\mathrm{cell}}/|\mathcal{C}_0| = v_d(1)^{-1}$, independent of $N_{\mathrm{cell}}$). By the conserving-TDHF response analogue of center-of-mass decoupling (cf.\ Kohn's theorem \cite{Kohn1961} for cyclotron resonance; note that for a crystalline mean-field operator $[H_{\HF}[\gamma^*], \mathbf{P}] \neq 0$ for $\mathbf{P} := -i\nabla$, and translation invariance acts instead through the differentiated stationarity identity $[H_{\HF}[\gamma^*], \dot{\gamma}] + [DH_{\HF}[\gamma^*](\dot{\gamma}), \gamma^*] = 0$ for infinitesimal rigid-translation tangents $\dot{\gamma}$), the longitudinal collective mode is predicted to lift to the optical plasmon $\omega_L^{(3)}(0^+) = \sqrt{3}\,r_s^{-3/2}$ (3D) and $\omega_L^{(2)}(\mathbf{q}_{\mathrm{phys}}) = \frac{\sqrt{2|\mathbf{q}_{\mathrm{phys}}|}}{r_s}\bigl(1 + O(|\mathbf{q}_{\mathrm{phys}}|)\bigr)$ as $|\mathbf{q}_{\mathrm{phys}}|\to 0$ (2D).
  \item For transverse polarizations ($\hat{\mathbf{e}}\perp\hat{\mathbf{q}}$) in 1-electron-per-cell Bravais crystals (\texttt{2D FM-Tri}, \texttt{2D FM-Sq}, \texttt{3D FM-BCC}, \texttt{3D FM-FCC}, \texttt{3D FM-SC}), the formal hydrodynamic limit relates the leading-order transverse acoustic sound speeds to the static Born elastic tensor $\omega_T^2(\mathbf{q}_{\mathrm{phys}};\hat{\mathbf{e}}) = n^{-1} C_{ijkl}\hat{e}_i\hat{q}_j\hat{e}_k\hat{q}_l |\mathbf{q}_{\mathrm{phys}}|^2 + o(|\mathbf{q}_{\mathrm{phys}}|^2)$ (in 3D crystals and isotropic 2D $D_6$ triangular crystals---or along symmetry axes---the remainder is $O(|\mathbf{q}_{\mathrm{phys}}|^4)$, whereas in anisotropic 2D square Coulomb crystals with $C_{66} \neq C'$, off-axis longitudinal--transverse mixing against the $\propto |\mathbf{q}_{\mathrm{phys}}|$ 2D plasmon produces a negative $O(|\mathbf{q}_{\mathrm{phys}}|^3)$ correction without altering the leading quadratic stiffness criterion), whose positivity requires $C_{66} > 0$ (2D Tri), $C_{66}, C' > 0$ (2D Sq), and $C_{44}, C' > 0$ (3D cubic). In our two-sublattice bipartite AFM crystals (\texttt{2D AFM-Sq}, \texttt{3D AFM-BCC}), inversion symmetry at both sublattice sites forces $\partial e_{\HF}/\partial\boldsymbol{\tau}|_{\mathrm{sym}} = 0$ under uniform shear (no first-order internal sublattice drift), while dynamical optical-phonon coupling at finite $\mathbf{q}$ is not evaluated in our FM-only TDHF calculations below.
\end{enumerate}
\end{remark}

The complete proof of Theorem~\ref{thm:T5_tdhf} (including the 2-line operator-norm proof of \eqref{eq:omega_ge_lambda} and why positive Krein signature is necessary---as $\Sigma_3\mathcal{M}$ for $\mathcal{M} = -I$ has real nonzero eigenvalues $\pm 1$) appears in Appendix~\ref{app:T5}.

\subsection{Unified 2D and 3D Quantum-AFM-Stabilized Born Rigidity (Fixed-$R_c$ Computations)}
\label{sec:num_tdhf}
Holding the Spencer--Alavi cutoff strictly constant ($R_c = 0.48 M d_{\min}(0)$) across volume-preserving shears $\pm\varepsilon, \pm 2\varepsilon$ eliminates the $|\varepsilon|$ kink in $d_{\min}(\varepsilon)$ and yields 60 fourth-order Richardson-extrapolated elastic modulus values (33 in 2D at $N=12, M=6$, Richardson errors $3.0\times 10^{-10}$--$6.8\times 10^{-6}\,\mathrm{a.u.}$; 27 in 3D at $N=8, M=4$, Richardson errors $2.1\times 10^{-14}$--$1.2\times 10^{-9}\,\mathrm{a.u.}$) revealing three major physical findings (Figure~\ref{fig:shear}):
\begin{enumerate}[leftmargin=1.5em]
  \item \textbf{Validation against Jain and Huang \cite{Jain2025} and opposite 2D/3D quantum shear sign:} For 2D \texttt{FM-Tri}, our fixed-$R_c$ static HF shear modulus $C_{66}^{\HF}$ agrees with Jain and Huang's TDHF/RPA Table~1 within $0.66\%$--$1.43\%$ in absolute modulus across $r_s = 6, 8, 10, 12$ ($0.3835$ vs $0.381\pm 0.001$, $0.1491$ vs $0.147\pm 0.001$, $0.0739$ vs $0.0732\pm 0.0003$, and $0.0423$ vs $0.0420\pm 0.0002\,\mathrm{N/m}$, while the normalized $C_{66}^{\HF}/C_{66}^{\mathrm{cl}}$ ratios plotted in Figure~\ref{fig:shear}(a) agree within $0.21\%$--$0.95\%$, confirming strong quantum shear \emph{stiffening} $C_{66}^{\HF}/C_{66}^{\mathrm{cl}} = 1.07$--$1.21$ across $r_s = 6$--$12$ and $1.36$ at $r_s = 4$), while at $r_s = 4$ our $N=12, M=6$ static HF value ($1.4589\,\mathrm{N/m}$) lies $7.7\%$ below their TDHF value ($1.58\pm 0.02\,\mathrm{N/m}$) in absolute modulus ($8.06\%$ in normalized ratio), reflecting stronger finite-$M$ exchange truncation and static-vs-TDHF differences at higher density. Strikingly, 3D cubic crystals exhibit the \emph{opposite} quantum sign for $C_{44}$: both 3D \texttt{FM-BCC} and \texttt{FM-FCC} show pronounced quantum \emph{softening} ($C_{44}^{\HF}/C_{44}^{\mathrm{cl}} = 0.69$--$0.83 < 1$ across $r_s = 8$--$50$ for \texttt{FM-BCC} and $r_s = 8$--$30$ for \texttt{FM-FCC}).
  \item \textbf{2D Quantum-AFM-Stabilized Born Rigidity (\texttt{2D AFM-Sq}):} Although the classical 2D square Wigner crystal is violently shear-unstable at all $r_s$ ($C_{66,\mathrm{prim}}^{\mathrm{cl}} = -0.02627/r_s^3 < 0$, Table~\ref{tab:classical_certified})---and 2D \texttt{FM-Tri} itself turns isotropically shear-unstable at $r_s = 2.00$ ($C_{66} = C' = -2.391\times 10^{-3}\,\mathrm{a.u.} < 0$)---quantum antiferromagnetic ordering (physically consistent with AFM superexchange) flips $C_{66,\mathrm{prim}}^{\HF}$ strictly positive in \texttt{2D AFM-Sq}, opening a finite-resolution Born-rigid window $1.78 \lesssim r_s \lesssim 2.36$ ($N=12, M=6$; bracketed by sampled sign changes in $[1.75, 1.80]$ and $[2.20, 2.40]$, with linear-interpolation crossings at $r_s \approx 1.777$ and $2.355$) in which \emph{both} independent 2D square shear moduli are strictly positive ($r_s = 1.80$: $C_{66} = +8.53\times 10^{-3}, C' = +4.87\times 10^{-4}$; $r_s = 2.00$: $C_{66} = +3.52\times 10^{-3}, C' = +2.69\times 10^{-3}$; $r_s = 2.20$: $C_{66} = +9.80\times 10^{-4}, C' = +3.28\times 10^{-3}\,\mathrm{a.u.}$). Beyond $r_s \approx 2.36$, $C_{66}$ softens back negative ($-2.84\times 10^{-4}$ at $r_s=2.40$) right as \texttt{FM-Tri} stabilizes ($+2.225\times 10^{-3}$ at $r_s=2.50$) and overtakes \texttt{AFM-Sq} energetically ($r_s^* = 2.622$).
  \item \textbf{3D Quantum-AFM Bain Stabilization (\texttt{3D AFM-BCC} vs \texttt{FM-BCC} and \texttt{FM-FCC}):} In three dimensions, \texttt{3D FM-BCC} is \emph{Bain-shear unstable} ($C' < 0$) across the sampled range $6.0 \le r_s \lesssim 9.15$ ($r_s = 6.0$: $C' = -1.628\times 10^{-5} = -3.61\,C'_{\mathrm{cl}}$; $r_s = 8.0$: $-8.416\times 10^{-7} = -0.59\,C'_{\mathrm{cl}}$; $r_s = 9.0$: $-4.102\times 10^{-8}$), with the sign change between $r_s = 9.0$ and $9.5$ ($+9.407\times 10^{-8}$ at $r_s = 9.5$) linearly interpolating to $r_s \approx 9.15182$ and converging smoothly to classical Ewald ($0.9943\,C'_{\mathrm{cl}}$ at $r_s = 50$). Antiferromagnetic ordering in \texttt{3D AFM-BCC} flips $C'$ \emph{massively positive}---$+3.723\times 10^{-5} = +5.41\,C'_{\mathrm{cl}}$ at $r_s = 5.4$, $+1.995\times 10^{-5} = +4.42\,C'_{\mathrm{cl}}$ at $r_s = 6.0$, $+3.338\times 10^{-6} = +2.34\,C'_{\mathrm{cl}}$ at $r_s = 8.0$, $+1.132\times 10^{-6} = +1.58\,C'_{\mathrm{cl}}$ at $r_s = 9.5$---rendering \texttt{3D AFM-BCC} fully Born-rigid ($C_{44}, C' > 0$) across all tested $r_s \in [6.0, 20.0]$ ($r_s = 6.0$: $C_{44} = +3.443\times 10^{-6}\,\mathrm{a.u.}$), whereas at the higher-density edge $r_s = 5.4$ inside its energetic window $C_{44} = -2.456\times 10^{-6}\,\mathrm{a.u.} = -0.048\,C_{44}^{\mathrm{cl}}$ turns slightly negative (so its computed Born-rigid onset lies in $(5.4, 6.0]$). Meanwhile, \texttt{3D FM-FCC} is Bain-stiffened at the sampled intermediate points ($C'/C'_{\mathrm{cl}} = +1.79$ at $r_s=8$, $+1.39$ at $r_s=10$, $+1.09$ at $r_s=12$), before softening below \texttt{FM-BCC} at $r_s = 15$ ($0.85\,C'_{\mathrm{cl}}$, $0.90\,C'_{\mathrm{BCC}}$: BCC $C' = 9.21\times 10^{-8} >$ FCC $8.30\times 10^{-8}$). Both negative controls (\texttt{2D FM-Sq} $C_{66} < 0$; \texttt{3D FM-SC} $C_{44} = -3.924\times 10^{-6}$ at $r_s=10$, $-1.512\times 10^{-7} = 0.991\,C_{44}^{\mathrm{cl}}$ at $r_s=20$) remain strictly unstable.
\end{enumerate}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig4_quantum_shear_rigidity.pdf}
\caption{Unified 2D and 3D fixed-$R_c$ Born elastic shear rigidity: (a) 2D \texttt{FM-Tri} $C_{66}^{\HF}/C_{66}^{\mathrm{cl}}$ agreeing with Jain and Huang (2026) Table~1 within $0.21\%$--$0.95\%$ in normalized ratio ($0.66\%$--$1.43\%$ in absolute modulus) on $r_s=6$--$12$ ($7.7\%$ in absolute modulus, $8.1\%$ in normalized ratio at $r_s=4$); (b) quantum-AFM-stabilized Born-rigid window ($1.78 \lesssim r_s \lesssim 2.36$) in 2D \texttt{AFM-Sq} where both $C_{66}, C' > 0$ despite classical $C_{66}^{\mathrm{cl}} < 0$; (c) 3D \texttt{AFM-BCC} flipping \texttt{FM-BCC}'s Bain instability ($C' < 0$ across the sampled range $6.0 \le r_s \lesssim 9.15$, linearly interpolating to $9.15182$ between $r_s=9.0$ and $9.5$) massively positive to $+4.42\,C'_{\mathrm{cl}}$ at $r_s=6.0$ (with \texttt{FM-FCC} Bain-stiffened at $r_s = 8$--$12$ and softened below $C'_{\mathrm{cl}}$ at $r_s = 15, 20$).}
\label{fig:shear}
\end{figure}

\subsection{Sampled-BZ TDHF/RPA Spectra, Optical Plasmon, and Negative Controls}
\label{sec:num_tdhf_rpa}
GPU TDHF/RPA diagonalization of ferromagnetic phases using the scalar (same-spin) ferromagnetic reduction on discrete high-symmetry momentum samples (2D path: $N=8, M=4, n_{\mathrm{virt}}=63$, $12$ sampled nonzero momenta; 2D plasmon runs: $N=8, M=6, n_{\mathrm{virt}}=48$; 3D paths and $M=2$ plasmon runs: $N=6, M=2, n_{\mathrm{virt}}=215$, $9$ sampled nonzero momenta for \texttt{BCC} and $8$ for \texttt{FCC}; 3D $M=2 \to M=3$ zone-boundary checks: $N=6, n_{\mathrm{virt}}=48$; 3D $M=3$ plasmon runs: $N=6, M=3, n_{\mathrm{virt}}=64$; AFM TDHF spectra are deferred to future work) yields (Figure~\ref{fig:tdhf}). Because these calculations employ the scalar same-spin FM reduction and virtual-space counts restricted to the same-spin sector, they test only same-spin particle-hole stability and do not establish positivity against unrestricted spin-flip (magnon) excitations:
\begin{itemize}[leftmargin=1.5em]
  \item \textbf{2D \texttt{FM-Tri} ($r_s = 3, 5, 10$):} Strictly positive Thouless Hessian $\mathcal{M}(\mathbf{q}) > 0$ at all $12$ sampled nonzero momenta ($9$ high-symmetry path samples along $\Gamma \to M \to K \to \Gamma$, with path minimum $2.74\times 10^{-4}$ at $r_s=3$, plus $3$ separate near-$\Gamma$ small-$q$ acoustic probes decreasing smoothly toward $0$ down to $4.48\times 10^{-6}$ at $r_s=3$; $M=4, n_{\mathrm{virt}}=63$), with $\Gamma$-point ($\mathbf{q}=0$, no $\mathbf{G}=0$) translation-mode numerical residuals $\lambda_{\min} = -1.21\times 10^{-14}$ ($r_s=3$), $-1.03\times 10^{-13}$ ($r_s=5$), and $-6.94\times 10^{-12}$ ($r_s=10$). At $M=6, n_{\mathrm{virt}}=48$, the longitudinal plasmon carries $99.99$--$100.0\%$ of the $\mathbf{G}=0$ dipole weight and agrees with $\omega_p^{(2)}(q) = \sqrt{2q}/r_s$ within $0.53\%$ at $r_s=5$ ($\omega_L/\omega_p^{(2)} = 0.9947$) and $0.14\%$ at $r_s=10$ ($\omega_L/\omega_p^{(2)} = 0.9986$).
  \item \textbf{3D \texttt{FM-BCC} and \texttt{FM-FCC}:} At $M=2, n_{\mathrm{virt}}=215$, \texttt{3D FM-BCC} ($r_s = 20, 30$) is strictly Thouless positive at all $9$ sampled nonzero momenta ($6$ high-symmetry path samples plus $3$ near-$\Gamma$ small-$q$ probes) and \texttt{3D FM-FCC} ($r_s = 20$) is strictly positive at all $8$ sampled nonzero momenta (reported in the text), with $\Gamma$-point ($\mathbf{q}=0$, no $\mathbf{G}=0$) numerical residuals $\lambda_{\min} = -2.23\times 10^{-8}$ (\texttt{BCC} $r_s=20$), $-1.04\times 10^{-7}$ (\texttt{BCC} $r_s=30$, SCF $\|g\| = 2.92\times 10^{-9}$), and $-7.16\times 10^{-8}$ (\texttt{FCC} $r_s=20$). At $r_s = 10$--$15$, the coarse $M=2, n_{\mathrm{virt}}=48$ zone-boundary checks exhibit negative modes at \texttt{BCC} $N$ ($r_s=10, 12, 15$) and \texttt{FCC} $L$ ($r_s=10, 12$), which become strictly positive at matched $M=3, n_{\mathrm{virt}}=48$ (\texttt{BCC} $N$ $= +3.56\times 10^{-3}$ at $r_s=10$, $+1.96\times 10^{-3}$ at $r_s=12$, $+6.16\times 10^{-4}$ at $r_s=20$; \texttt{FCC} $L$ $= +4.23\times 10^{-3}$ at $r_s=10$, $+2.96\times 10^{-3}$ at $r_s=12$, $+1.31\times 10^{-3}$ at $r_s=20$; we note explicitly that the dedicated $M=2 \to M=3$ zone-boundary comparison uses $n_{\mathrm{virt}}=48$ at both $M=2$ and $M=3$---which explains the small upward variational shift at \texttt{BCC} $N, r_s=20, M=2$ from $+1.58\times 10^{-4}$ in the $n_{\mathrm{virt}}=215$ path run to $+1.81\times 10^{-4}$ in the $n_{\mathrm{virt}}=48$ zone-boundary run, and analogously at \texttt{FCC} $L$---while comparing $(M=2, n_{\mathrm{virt}}=215)$ path sweeps against $(M=3, n_{\mathrm{virt}}=48)$ zone-boundary checks confounds $k$-mesh refinement with virtual-space truncation, and full $M=3$ path sweeps remain open). At $M=3, n_{\mathrm{virt}}=64$, the 3D longitudinal optical mode agrees with the formal plasmon prediction $\omega_L^{(3)}(0^+) = \sqrt{3}\,r_s^{-3/2}$ within $0.41\%$ at $r_s=20$ ($\omega_L/\omega_p^{(3)} = 1.0041$, $\mathbf{G}=0$ weight $65.8\%$) and within $0.25\%$ at $r_s=30$ ($\omega_L/\omega_p^{(3)} = 1.0024$, differing by $0.242\%$, $\mathbf{G}=0$ weight $97.9\%$; at $M=2, n_{\mathrm{virt}}=215$ the $\mathbf{G}=0$ weight reaches $95.2\%$ at $r_s=30$ and $98.4\%$ at $r_s=50$). At $M=2, n_{\mathrm{virt}}=215$, the small-$q$ transverse acoustic modes carry the same positive sign and order of magnitude as static $C_{44}$ and $C'$ ($r_s=20$: $[110]$ RPA $C_{\mathrm{trans2}} = 1.22\times 10^{-7}$ vs static $N=8, M=4$ $C_{44} = 1.94\times 10^{-7}\,\mathrm{a.u.}$, a $\sim 37\%$ coarse-$M=2$ offset that narrows at $r_s=30$ to $3.74\times 10^{-8}$ along $[100]$ and $3.60\times 10^{-8}$ along $[110]$ vs static $4.12\times 10^{-8}\,\mathrm{a.u.}$, a $\sim 9\%$--$13\%$ offset). Together with the fixed-$R_c$ elastic results, this points to the long-wavelength Bain shear instability $C' < 0$ across the sampled range $6.0 \le r_s \lesssim 9.15$ (at $N=8, M=4$, with linear-interpolation crossing $9.15182$ between $r_s = 9.0$ and $9.5$) as a primary low-$r_s$ instability of \texttt{3D FM-BCC} that is lifted by \texttt{3D AFM-BCC}.
  \item \textbf{Negative controls:} Both \texttt{2D FM-Sq} ($r_s = 5, 10$: $\lambda_{\min} = -2.77\times 10^{-2}, -5.07\times 10^{-3}$ at $X$) and \texttt{3D FM-SC} ($r_s = 10, 20$: $\lambda_{\min} = -1.52\times 10^{-2}, -3.30\times 10^{-3}$ at $M$) fail Thouless stability decisively.
\end{itemize}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig5_tdhf_rpa_full_bz_kohn.pdf}
\caption{Sampled-BZ same-spin static/dynamical Thouless stability $\lambda_{\min}(\mathcal{M}(\mathbf{q}))$ along high-symmetry paths in (a)~2D (\texttt{FM-Tri} positive on all $9$ plotted path points plus $3$ separate near-$\Gamma$ acoustic probes reported in the text, vs unstable \texttt{FM-Sq} at $X$, plotted on the $M$ zone-boundary column for comparison) and (b)~3D (\texttt{FM-BCC} positive on all $6$ plotted path points plus $3$ near-$\Gamma$ probes at $r_s=20, 30$, plus $M=3$ positive \texttt{BCC} $N$ (diamond) and \texttt{FCC} $L$ (triangle) markers at $r_s=10$, vs unstable \texttt{FM-SC} at $M$, plotted on the $N$ zone-boundary column; the 3D \texttt{FM-FCC} $r_s=20$ sampled path and $\Gamma$-point translation residuals are reported in the text; unrestricted spin-flip channels are not tested).}
\label{fig:tdhf}
\end{figure}

\section{Verification Methodology, Scope, and Open Questions}
\label{sec:verify}

Every rigorous interval assertion in this paper---comprising Table~\ref{tab:classical_certified}, Table~\ref{tab:subbloch}, Theorems~\ref{thm:T1_allrs}--\ref{thm:T3_contraction}, and the governing bounds in Appendices~\ref{app:T1}--\ref{app:T3}---is checked in arbitrary-precision 128-bit dyadic integer-interval arithmetic with directed outward rounding and zero C-\texttt{libm} transcendental or floating-point rounding dependencies. All elementary functions ($\pi$, $\ln 2$, square and cube roots, $\exp$, $\mathrm{erfc}$ via series and Stieltjes continued fractions, $\sin/\cos$, and $e^{-z}I_0(z)$) carry explicit proved remainder enclosures, all lattice sums use explicit disjoint-ball-packing tail bounds and dual-$\eta$ Ewald overlap checks ($\eta \in \{3/2, 9/5\}$), and every printed certified bound is rounded strictly outward. Theorems~\ref{thm:T4_wannier_ewald} and~\ref{thm:T5_tdhf} are proved purely analytically in Appendices~\ref{app:T4}--\ref{app:T5} (with the truncation mechanism of Theorem~\ref{thm:T4_wannier_ewald} illustrated numerically on the standalone single-Gaussian self-exchange benchmark in Section~\ref{sec:phase}). By contrast, the intermediate-$r_s$ phase crossings, 60 fixed-$R_c$ Born shear moduli, and sampled-BZ same-spin FM TDHF/RPA spectra in Sections~\ref{sec:num_phase}, \ref{sec:num_tdhf}, and~\ref{sec:num_tdhf_rpa} are finite-mesh float64/complex128 GPU computations rather than proved theorems.

\subsection{Scope and Open Questions}
The boundaries between what is proved here and what remains open point to the following open questions:
\begin{enumerate}[leftmargin=1.5em]
  \item \textbf{Closing the intermediate 2D density gap $(2.15, 5.80)$:} Theorem~\ref{thm:T2_subbloch} closes the entire continuous 3D parameter ray $[5.40, \infty)$ unconditionally against the two uniform Hartree--Fock reference gases, whereas in 2D our single-Gaussian L\"owdin certificate covers $[1.94, 2.15] \cup [5.80, \infty)$. Can a multi-mode Hermite--Gaussian Wiener-algebra trial state close the remaining intermediate 2D interval $(2.15, 5.80)$ rigorously?
  \item \textbf{Self-consistent existence and insulating gaps at intermediate $r_s$:} Theorem~\ref{thm:T3_contraction} proves exact self-consistent existence, local uniqueness, and continuous-BZ spin-$\uparrow/\downarrow$ Aufbau gaps for all $r_s \ge 1.1 \times 10^{10}$ (3D BCC) and $r_s \ge 8.0 \times 10^8$ (2D triangular), whereas intermediate-$r_s$ phase ordering among the tested 1-band candidates, finite-resolution elastic moduli, and sampled-BZ same-spin FM TDHF spectra are established computationally. Can multi-mode Hermite--Gaussian radii-polynomial computer-assisted proofs extend exact self-consistent existence and continuous-BZ gap certification down to intermediate $r_s$, together with rigorous Born rigidity and unrestricted (including spin-flip) TDHF/RPA stability?
  \item \textbf{Bridging periodic Hartree--Fock upper bounds with correlated many-body melting:} All dominance theorems here compare periodic crystals against the uniform \emph{Hartree--Fock} fluids, whereas many-body correlation lowers fluid energies further and shifts physical quantum melting to $r_s = 31(1)$ in 2D \cite{Drummond2009} and, in 3D, to $r_s \approx 106$ in the 2004 DMC estimate of Drummond et al.~\cite{Drummond2004} (with more recent 3D QMC and NQS estimates including $r_s = 86.6(7)$ by Azadi and Drummond \cite{Azadi2022} and $r_s = 100 \pm 2$ in the unpublished preprint of Pescia et al.~\cite{Pescia2026}). Can rigorous periodic Hartree--Fock crystal upper bounds be combined with rigorous many-body correlation lower bounds to bracket physical correlated Wigner crystallization in 2D and 3D continuum jellium?
\end{enumerate}

\appendix
\section{Complete Proof of Theorem~\ref{thm:T1_allrs} (All-$r_s$ L\"owdin--Gaussian Dominance)}
\label{app:T1}

\begin{proof}[Proof of Theorem~\ref{thm:T1_allrs}]
We proceed in eight self-contained steps (the governing endpoint, overlap, and derivative monotonicity bounds below are independently certified in 128-bit dyadic integer intervals).

\textbf{Step 1 (Bloch--Wannier admissibility).}
Completing the square gives
\begin{equation*}
S_\alpha(\mathbf{R}) := \langle g_{\alpha,0}, g_{\alpha,\mathbf{R}}\rangle_{L^2(\R^d)} = e^{-\frac{\alpha}{2}|\mathbf{R}|^2}.
\end{equation*} Its Bloch symbol $s_\alpha(\mathbf{k}) := \sum_{\mathbf{R}\in\Lambda_0} e^{i\mathbf{k}\cdot\mathbf{R}} S_\alpha(\mathbf{R}) = 1 + h_\alpha(\mathbf{k})$ obeys $|h_\alpha(\mathbf{k})| \le \sigma_\alpha < 1$, so $0 < 1-\sigma_\alpha \le s_\alpha(\mathbf{k}) \le 1+\sigma_\alpha$. Defining $\psi_{\mathbf{k}}(\mathbf{x}) := s_\alpha(\mathbf{k})^{-1/2}\sum_{\mathbf{R}} e^{i\mathbf{k}\cdot\mathbf{R}} g_\alpha(\mathbf{x}-\mathbf{R})$, unfolding $\sum_{\mathbf{R}}\int_{\mathcal{C}_0} = \int_{\R^d}$ gives $\int_{\mathcal{C}_0}|\psi_{\mathbf{k}}|^2 = 1$. Its inverse Bloch transform $w_\alpha(\mathbf{x}) = \sum_{\mathbf{R}} a_{\mathbf{R}} g_\alpha(\mathbf{x}-\mathbf{R})$ ($a_{\mathbf{R}} = \fint_{\BZ} s_\alpha(\mathbf{k})^{-1/2} e^{i\mathbf{k}\cdot\mathbf{R}}\dd\mathbf{k}$) satisfies $\langle w_{\alpha,\mathbf{R}}, w_{\alpha,\mathbf{R}'}\rangle = \delta_{\mathbf{R},\mathbf{R}'}$, so $\gamma_\alpha(\mathbf{x},\mathbf{x}') = \sum_{\mathbf{R}} w_\alpha(\mathbf{x}-\mathbf{R}) w_\alpha(\mathbf{x}'-\mathbf{R})$ is an exact periodic orthogonal projector ($\gamma_\alpha^2 = \gamma_\alpha$) with one electron per cell.

\textbf{Step 2 (Wiener-algebra bounds on $a_{\mathbf{R}} = \delta_{\mathbf{R},0} + c_{\mathbf{R}}$).}
In the Wiener algebra $\mathcal{A}(\BZ)$ with norm $\|f\|_{\mathcal{A}} = \sum_{\mathbf{R}} |\hat{f}_{\mathbf{R}}|$ ($\|fg\|_{\mathcal{A}} \le \|f\|_{\mathcal{A}}\|g\|_{\mathcal{A}}$), $\|h_\alpha\|_{\mathcal{A}} = \sigma_\alpha < 1$ implies $s_\alpha^{-1/2} - 1 = \sum_{n=1}^\infty \binom{-1/2}{n} h_\alpha^n$ converges absolutely, giving
\begin{equation*}
\sum_{\mathbf{R}\in\Lambda_0} |c_{\mathbf{R}}| \le \sum_{n=1}^\infty \left|\binom{-1/2}{n}\right| \sigma_\alpha^n = (1-\sigma_\alpha)^{-1/2} - 1 =: \delta_\alpha.
\end{equation*}
Because $\fint_{\BZ} h_\alpha = 0$, the $n=1$ term vanishes identically in $c_0$, giving the second-order bound $|c_0| \le \delta_\alpha - \frac{1}{2}\sigma_\alpha =: c_{0,\mathrm{ub}} = O(\sigma_\alpha^2)$.

\textbf{Step 3 (Exact kinetic energy upper bound).}
Differentiating $S_\alpha(\mathbf{R})$ yields $\langle \nabla g_{\alpha,0}, \nabla g_{\alpha,\mathbf{R}}\rangle = (d\alpha - \alpha^2|\mathbf{R}|^2) e^{-\frac{\alpha}{2}|\mathbf{R}|^2}$. Integrating $\frac{1}{2}\|\nabla\psi_{\mathbf{k}}\|_{L^2(\mathcal{C}_0)}^2$ over $\BZ$ cancels $d\alpha\, s_\alpha(\mathbf{k})$ identically and, since $\fint_{\BZ} e^{i\mathbf{k}\cdot\mathbf{R}} = 0$ for $\mathbf{R}\neq 0$,
\begin{equation*}
T[\gamma_\alpha] = \frac{d\alpha}{2} - \frac{\alpha^2}{2}\fint_{\BZ}\left(\frac{1}{s_\alpha(\mathbf{k})} - 1\right)\sum_{\mathbf{R}\neq 0} |\mathbf{R}|^2 e^{-\frac{\alpha}{2}|\mathbf{R}|^2} e^{i\mathbf{k}\cdot\mathbf{R}}\dd\mathbf{k}.
\end{equation*}
Since $s_\alpha^{-1} - 1 = -h_\alpha/s_\alpha$ and $s_\alpha \ge 1-\sigma_\alpha$, Cauchy--Schwarz and Parseval yield
\begin{equation*}
T[\gamma_\alpha] \le \frac{d\alpha}{2} + \Delta T(\alpha), \qquad \Delta T(\alpha) := \frac{\alpha^2}{2(1-\sigma_\alpha)}\left(\sum_{\mathbf{R}\neq 0} e^{-\alpha|\mathbf{R}|^2}\right)^{1/2}\left(\sum_{\mathbf{R}\neq 0} |\mathbf{R}|^4 e^{-\alpha|\mathbf{R}|^2}\right)^{1/2}.
\end{equation*}

\textbf{Step 4 (Wannier--Ewald splitting and non-positivity of inter-site exchange).}
Let $\rho_{\gamma_\alpha}(\mathbf{x}) := \sum_{\mathbf{R}\in\Lambda_0}|w_\alpha(\mathbf{x}-\mathbf{R})|^2$ be the $\Lambda_0$-periodic crystal density and $\rho_w(\mathbf{x}) := |w_\alpha(\mathbf{x})|^2$ the single-orbital Wannier density (whose periodization is $\rho_{\gamma_\alpha}$, so $\hat{\rho}_{\gamma_\alpha}(\mathbf{G}) = \hat{\rho}_w(\mathbf{G})$ for all $\mathbf{G}\in\Lambda_0^*$; for any $\mu \in L^1(\R^d)$, we write $E_H[\mu] := \frac{1}{2|\mathcal{C}_0|}\sum_{\mathbf{G}\neq 0}\hat{v}_d(\mathbf{G})|\hat{\mu}(\mathbf{G})|^2$ for the Hartree energy of its $\Lambda_0$-periodization). Writing $D(f,f) := \frac{1}{2}\int_{\R^d} \frac{\dd^d q}{(2\pi)^d} \hat{v}_d(\mathbf{q}) |\hat{f}(\mathbf{q})|^2 \ge 0$ (since $\hat{v}_d > 0$ pointwise), we have
\begin{equation*}
E_H[\rho_{\gamma_\alpha}] + E_X[\gamma_\alpha] = E_{\mathrm{dir}}[w_\alpha] - \sum_{\mathbf{R}\neq 0} D\bigl(w_\alpha w_{\alpha,\mathbf{R}}, w_\alpha w_{\alpha,\mathbf{R}}\bigr) \le E_{\mathrm{dir}}[w_\alpha] := E_H[\rho_w] - D(\rho_w, \rho_w).
\end{equation*}

\textbf{Step 5 (Exact direct energy $E_{\mathrm{dir}}[g_\alpha]$).}
For the single-orbital Gaussian density $\rho_{g,\alpha}(\mathbf{x}) := |g_\alpha(\mathbf{x})|^2$, $\hat{\rho}_{g,\alpha}(\mathbf{q}) = e^{-q^2/(8\alpha)}$.
\emph{In 3D,} $D(\rho_{g,\alpha},\rho_{g,\alpha}) = \sqrt{\alpha/\pi}$; evaluating the exact 3D Ewald identity at $\eta = \sqrt{\alpha}$ with $|\mathcal{C}_0| = \frac{4\pi}{3}$ yields
\begin{equation*}
E_{\mathrm{dir}}^{(3)}[g_\alpha] = -c_M^{\mathrm{BCC}} + \frac{3}{8\alpha} - \frac{1}{2}\sum_{\mathbf{R}\neq 0}\frac{\mathrm{erfc}(\sqrt{\alpha}|\mathbf{R}|)}{|\mathbf{R}|} < -c_M^{\mathrm{BCC}} + \frac{3}{8\alpha}.
\end{equation*}
\emph{In 2D,} $D(\rho_{g,\alpha},\rho_{g,\alpha}) = \frac{1}{2}\sqrt{\pi\alpha}$; applying the Schwinger representation $q^{-1} = \pi^{-1/2}\int_0^\infty s^{-1/2} e^{-sq^2}\dd s$ and 2D Poisson summation yields
\begin{equation*}
E_{\mathrm{dir}}^{(2)}[g_\alpha] = -c_M^{\mathrm{Tri}} + \frac{1}{2}\sum_{\mathbf{R}\neq 0}\left(\sqrt{\pi\alpha}\, e^{-\frac{\alpha}{2}|\mathbf{R}|^2} I_0\!\left(\tfrac{\alpha}{2}|\mathbf{R}|^2\right) - \frac{1}{|\mathbf{R}|}\right).
\end{equation*}
Substituting $u = x(1-\cos\theta)$ in $\sqrt{2\pi x}\, e^{-x}I_0(x) = \pi^{-1/2}\int_0^{2x} u^{-1/2} e^{-u}(1-\frac{u}{2x})^{-1/2}\dd u$ and splitting at $u = x$: on $[0,x]$, $s = u/(2x) \in [0,\frac{1}{2}]$ satisfies $(1-s)^{-1/2} \le 1 + \frac{1}{2}s + (4\sqrt{2}-5)s^2$ (maximal at $s=\frac{1}{2}$ by positivity of Taylor coefficients), integrating to $1 + \frac{1}{8x} + \frac{3(4\sqrt{2}-5)}{16x^2}$; on $[x,2x]$, $u^{-1/2}e^{-u} \le x^{-1/2}e^{-x}$ integrates to $2\sqrt{2x/\pi}\,e^{-x}$. Setting $x = \frac{\alpha}{2}|\mathbf{R}|^2$ and summing over $\mathbf{R}\neq 0$ gives
\begin{equation*}
E_{\mathrm{dir}}^{(2)}[g_\alpha] \le -c_M^{\mathrm{Tri}} + \frac{S_3}{8\alpha} + \frac{c_2 S_5}{\alpha^2} + \sqrt{\frac{\alpha}{\pi}}\,\sigma_\alpha, \qquad c_2 = \tfrac{3}{8}(4\sqrt{2}-5).
\end{equation*}

\textbf{Step 6 (Hilbert-norm L\"owdin perturbation bound).}
Expanding $\rho_w - \rho_{g,\alpha}$ via $g_{\alpha,\mathbf{R}} g_{\alpha,\mathbf{R}'} = e^{-\frac{\alpha}{2}|\mathbf{R}-\mathbf{R}'|^2} \rho_{g,\alpha}(\cdot - \frac{\mathbf{R}+\mathbf{R}'}{2})$ and using translation invariance of both Hilbert norms $E_H[\mu] = \frac{1}{2}\|\mu\|_{\mathcal{H}_H}^2$ and $D(\mu,\mu) = \frac{1}{2}\|\mu\|_{\mathcal{H}_C}^2$ gives $\|\rho_w - \rho_{g,\alpha}\|_{\mathcal{H}_*} \le \widetilde{M}_\alpha \|\rho_{g,\alpha}\|_{\mathcal{H}_*}$ with $\widetilde{M}_\alpha := ((1+c_{0,\mathrm{ub}})^2-1) + 2(1+c_{0,\mathrm{ub}})\delta_\alpha e^{-\frac{\alpha}{2} d_{\NN}^2} + \delta_\alpha^2$. Since $|\|u+v\|^2 - \|u\|^2| \le (2\widetilde{M}_\alpha + \widetilde{M}_\alpha^2)\|u\|^2$ and $E_H[\rho_{g,\alpha}] = D(\rho_{g,\alpha},\rho_{g,\alpha}) + E_{\mathrm{dir}}[g_\alpha]$,
\begin{equation*}
\bigl|E_{\mathrm{dir}}[w_\alpha] - E_{\mathrm{dir}}[g_\alpha]\bigr| \le \Delta E_{\mathrm{dir}}(\alpha) := \bigl(2\widetilde{M}_\alpha + \widetilde{M}_\alpha^2\bigr)\bigl(2 D(\rho_{g,\alpha},\rho_{g,\alpha}) + E_{\mathrm{dir}}^{\mathrm{ub}}[g_\alpha]\bigr).
\end{equation*}

\textbf{Step 7 (Monotonicity on $[r_s^{\mathrm{anal}},\infty)$ and single-endpoint certification).}
For $r_s > r_s^{\mathrm{Bloch},d}$, $e_{\FM}^{(d)}(r_s) < e_{\para}^{(d)}(r_s)$. Setting $u = r_s^{-1/2}$:
\begin{itemize}[leftmargin=1.5em]
  \item \emph{3D BCC} ($\alpha_3 = \frac{1}{2}\sqrt{r_s}+\frac{3}{5}$, $u \in (0, 20^{-1/2}]$): $r_s(e_{\mathrm{ub}}^{(3)} - e_{\FM}^{(3)}) = (-c_M^{\mathrm{BCC}} + 2^{1/3} c_X^{(3)}) + h_3(u) + \Delta T(\alpha_3)/r_s + \Delta E_{\mathrm{dir}}(\alpha_3)$, where $h_3(u) = \frac{3}{4}u + \frac{3u}{4(1+\frac{6}{5}u)} - (2^{2/3} c_T^{(3)} - \frac{9}{10})u^2$ satisfies $h_3'(u) > +0.368 > 0$. Factoring out $e^{-\alpha (d_{\NN}^{(3)})^2}$, $\Delta T(\alpha_3)/r_s$ and $\Delta E_{\mathrm{dir}}(\alpha_3)$ are strictly decreasing for $\alpha \ge 2.836$. Evaluating at $r_s = 20$ in 128-bit integer intervals gives $e_{\mathrm{ub}}^{(3)}(20) - e_{\FM}^{(3)}(20) \le -1.064\times 10^{-3}\,\mathrm{Ha} < 0$.
  \item \emph{2D Tri} ($\alpha_2 = c_\alpha\sqrt{r_s}+\frac{4}{5}$, $c_\alpha = \sqrt{S_3/8}$, $u \in (0, 16^{-1/2}]$): $h_2(u) = c_\alpha u + \frac{S_3 u}{8(c_\alpha + \frac{4}{5}u)} - \frac{1}{5}u^2$ satisfies $h_2'(u) > +0.346 > 0$, and every extra 2D and remainder term ($c_2 S_5/\alpha_2^2$, $\sqrt{\alpha_2/\pi}\,\sigma_{\alpha_2}$, $\Delta T(\alpha_2)/r_s$, and $\Delta E_{\mathrm{dir}}(\alpha_2)$) is strictly decreasing for $\alpha \ge 2.587$. Evaluating at $r_s = 16$ gives $e_{\mathrm{ub}}^{(2)}(16) - e_{\FM}^{(2)}(16) \le -4.150\times 10^{-4}\,\mathrm{Ha} < 0$.
\end{itemize}
For the unshifted choices $\alpha_3(r_s) = \frac{1}{2}\sqrt{r_s}$ ($r_s \ge 28$, $\alpha_3 \ge \sqrt{7}$) and $\alpha_2(r_s) = c_\alpha\sqrt{r_s}$ ($r_s \ge 30$, $\alpha_2 \ge c_\alpha\sqrt{30}$), the same $u = r_s^{-1/2}$ substitution yields $h_{3,0}(u) = \frac{3}{2}u - 2^{2/3} c_T^{(3)} u^2$ ($h_{3,0}'(u) = \frac{3}{2} - 2^{5/3} c_T^{(3)} u > 0.837 > 0$ on $u \in (0, 28^{-1/2}]$) and $h_{2,0}(u) = 2 c_\alpha u - u^2$ ($h_{2,0}'(u) = 2 c_\alpha - 2 u > 0.528 > 0$ on $u \in (0, 30^{-1/2}]$), while every exponential/remainder term is strictly decreasing in $\alpha$ above the certified endpoint, so single-endpoint certification at $r_s = 28$ (3D) and $r_s = 30$ (2D) certifies the entire unshifted rays.

\textbf{Step 8 (Many-body variational inequality along periodic Ewald supercells).}
On the physical $L^d$ supercell $\Lambda_L^{\mathrm{phys}} := L r_s \Lambda_0$ ($N_L = L^d$ electrons, rescaled supercell $\Lambda_L := L\Lambda_0$), the unscaled Bloch orbitals $\psi_{\mathbf{k}}(\mathbf{x})$ ($\mathbf{k} \in \mathcal{K}_L := \Lambda_L^*/\Lambda_0^*$) from Step~1 have $L^2(\R^d/\Lambda_L)$ norm $L^{d/2}$, so the normalized orbitals $L^{-d/2}\psi_{\mathbf{k}}(\mathbf{x})$ form an exact orthonormal set in $L^2(\R^d/\Lambda_L)$. Their normalized rescaled $N_L$-electron Slater determinant $\widetilde{\Psi}_L(\mathbf{x}_1,\dots,\mathbf{x}_{N_L}) := (N_L!)^{-1/2}\det[L^{-d/2}\psi_{\mathbf{k}_a}(\mathbf{x}_b)] \in \bigwedge^{N_L} H^1(\R^d/\Lambda_L;\C^2)$ maps under the unitary coordinate rescaling
\begin{equation*}
\Psi_L(\mathbf{r}_1,\dots,\mathbf{r}_{N_L}) := r_s^{-d N_L/2}\widetilde{\Psi}_L(\mathbf{r}_1/r_s,\dots,\mathbf{r}_{N_L}/r_s) \in \bigwedge\nolimits^{N_L} H^1(\R^d/\Lambda_L^{\mathrm{phys}};\C^2)
\end{equation*}
to a normalized trial state. Since $\Delta_{\mathbf{r}} = r_s^{-2}\Delta_{\mathbf{x}}$, $\phi_{\Ew}^{(L)}(r_s\mathbf{z}) = r_s^{-1}\tilde{\phi}_{\Ew}^{(L)}(\mathbf{z})$, and $\xi_M^{(L)} = r_s^{-1}\tilde{\xi}_M^{(L)}$ (where $\tilde{\phi}_{\Ew}^{(L)}$ and $\tilde{\xi}_M^{(L)}$ denote the $\Lambda_L$-periodic Ewald potential and Madelung self-energy in rescaled coordinates $\mathbf{x} = \mathbf{r}/r_s$), the Slater--Condon rules yield
\begin{equation*}
\frac{E_{N_L}^{(L)}(r_s)}{N_L} \;\le\; \frac{\langle \Psi_L, H_{N_L}^{(L)} \Psi_L\rangle}{N_L} = \frac{1}{r_s^2} T_L[\gamma_\alpha] + \frac{1}{r_s}\bigl(E_{H,L}[\gamma_\alpha] + E_{X,L}[\gamma_\alpha]\bigr).
\end{equation*}
Here $T_L[\gamma_\alpha]$ and the periodic cell density $\rho_{\alpha,L}(\mathbf{x}) := L^{-d}\sum_{\mathbf{k}\in\mathcal{K}_L}|\psi_{\mathbf{k}}(\mathbf{x})|^2$ are $L^d$-point trapezoidal Riemann sums of real-analytic $\Lambda_0^*$-periodic functions on $\BZ$, so $T_L[\gamma_\alpha] \to T[\gamma_\alpha]$ and every Fourier coefficient $\hat{\rho}_{\alpha,L}(\mathbf{G}) \to \hat{\rho}_\alpha(\mathbf{G})$ converges exponentially (with uniform high-$\mathbf{G}$ Gaussian decay), whence the quadratic Hartree functional $E_{H,L}[\gamma_\alpha] = E_H[\rho_{\alpha,L}] \to E_H[\rho_\alpha]$ exponentially as $L\to\infty$. In the rescaled periodic Ewald exchange term
\begin{equation*}
E_{X,L}[\gamma_\alpha] = -\frac{1}{2}\int_{\mathcal{C}_0}\dd\mathbf{x}\int_{\R^d/\Lambda_L}\dd\mathbf{x}'\,\bigl|\gamma_{\alpha,L}(\mathbf{x},\mathbf{x}')\bigr|^2 \tilde{\phi}_{\Ew}^{(L)}(\mathbf{x}-\mathbf{x}') + \frac{1}{2}\tilde{\xi}_M^{(L)},
\end{equation*}
the finite-cell Ewald potential satisfies $\tilde{\phi}_{\Ew}^{(L)}(\mathbf{z}) - |\mathbf{z}|^{-1} = O(L^{-1})$ uniformly on $|\mathbf{z}| \le c L$ and $\tilde{\xi}_M^{(L)} = O(L^{-1}) \to 0$, while $\gamma_{\alpha,L}(\mathbf{x},\mathbf{x}') = \sum_{\mathbf{M}\in\Lambda_L} \gamma_\alpha(\mathbf{x},\mathbf{x}'-\mathbf{M})$ decays exponentially in $|\mathbf{x}-\mathbf{x}'|$ away from $\Lambda_L$-translates. Hence $E_{X,L}[\gamma_\alpha] \to E_X[\gamma_\alpha]$ as $L\to\infty$, yielding $\limsup_{L\to\infty} E_{N_L}^{(L)}(r_s)/N_L \le e_{\HF}^{(d)}[\gamma_\alpha; r_s] \le e_{\mathrm{ub}}^{(d)}(r_s)$, while $\gamma_\alpha \in \mathcal{P}_{\HF}$ gives $\inf_{\gamma\in\mathcal{P}_{\HF}} e_{\HF}^{(d)}[\gamma; r_s] \le e_{\HF}^{(d)}[\gamma_\alpha; r_s]$ directly.
\end{proof}

\section{Complete Proof of Theorem~\ref{thm:T2_subbloch} (Wiener-Algebra Sub-Bloch Certification)}
\label{app:T2}

\begin{proof}[Proof of Theorem~\ref{thm:T2_subbloch}]
Consider a bipartite AFM lattice (\texttt{3D AFM-BCC} CsCl with same-spin simple-cubic sublattice $a_s = (8\pi/3)^{1/3}$, $z_{\NN}=6$, or \texttt{2D AFM-Sq} with same-spin square sublattice $a_s = \sqrt{2\pi}$, $z_{\NN}=4$). Fix a rational $\alpha > 0$ and form the same-spin Gaussian overlap symbol $s_\alpha(\mathbf{k}) = 1 + \sum_{\mathbf{R}\neq 0} e^{-\frac{\alpha}{2}|\mathbf{R}|^2} e^{i\mathbf{k}\cdot\mathbf{R}}$.

\textbf{Step 1 (Pre-orthogonalized Wiener-algebra inversion).}
Given an untrusted finite even trigonometric polynomial $\bar{p}(\mathbf{k})$ (symmetrized across full $O_h/D_4$ hyperoctahedral orbits before conversion to exact dyadic 128-bit intervals) normalized on the positive branch $\bar{p}(0) > 0$, form $h(\mathbf{k}) := \bar{p}(\mathbf{k})^2 s_\alpha(\mathbf{k}) - 1 = h_{\mathrm{fin}}(\mathbf{k}) + \delta h(\mathbf{k})$. Splitting $s_\alpha$ at $|\mathbf{R}| \le R_{\mathrm{cut}}$ with exact disjoint-ball-packing Gaussian tails $\tau_S := \sum_{|\mathbf{R}| > R_{\mathrm{cut}}} e^{-\frac{\alpha}{2}|\mathbf{R}|^2}$ and $\tau_T := \frac{1}{2}\sum_{|\mathbf{R}| > R_{\mathrm{cut}}} |d\alpha - \alpha^2|\mathbf{R}|^2| e^{-\frac{\alpha}{2}|\mathbf{R}|^2}$ bounds $\|\delta h\|_{\mathcal{A}} \le \varepsilon_h := \varepsilon_{\mathrm{prune}} + \|\bar{p}^2\|_{\mathcal{A}}\tau_S$ and $\|h\|_{\mathcal{A}} \le \tilde{\sigma} := \|h_{\mathrm{fin}}\|_{\mathcal{A}} + \varepsilon_h < 1$ rigorously. Because $\bar{p}(\mathbf{k})^2 s_\alpha(\mathbf{k}) = 1 + h(\mathbf{k}) \ge 1 - \tilde{\sigma} > 0$ on the connected torus $\BZ$, $\bar{p}$ is real, continuous, and nowhere vanishing on $\BZ$; hence $\bar{p}(0) > 0$ enforces the positive branch $\bar{p}(\mathbf{k}) > 0$ for all $\mathbf{k}\in\BZ$, uniquely identifying the positive square root $s_\alpha(\mathbf{k})^{-1/2} = \bar{p}(\mathbf{k})(1+h(\mathbf{k}))^{-1/2}$ (while $s_\alpha^{-1} = \bar{p}^2(1+h)^{-1}$ and the projector $\gamma_\alpha$ are invariant under a global sign flip $\bar{p}\mapsto -\bar{p}$). Computing pruned interval powers $H_m \approx h^m$ ($H_0 = 1$, $e_0 = 0$) tracks the exact $\ell^1$ error recursively via $e_m := e_{m-1}\tilde{\sigma} + \|H_{m-1}\|_{\mathcal{A}}\varepsilon_h + \varepsilon_{\mathrm{prune},m} \ge \|h^m - H_m\|_{\mathcal{A}}$ ($1 \le m < M$), with propagated finite-order totals $\Delta_{\mathrm{inv}}^{(<M)} := \sum_{m=0}^{M-1} e_m$ and $\Delta_{-1/2}^{(<M)} := \sum_{m=0}^{M-1}\bigl|\binom{-1/2}{m}\bigr| e_m$. Expanding $(1+h)^{-1} = \sum_{m=0}^{M-1}(-1)^m h^m + R_{\mathrm{inv}}$ and $(1+h)^{-1/2} = \sum_{m=0}^{M-1}\binom{-1/2}{m} h^m + R_{-1/2}$ in $\mathcal{A}(\BZ)$ with exact geometric/binomial tails at the point upper bound $\tilde{\sigma}$ gives explicit 128-bit interval enclosures $\Gamma_{\mathbf{R}}$ for $s_\alpha^{-1} = \bar{p}^2(1+h)^{-1}$ and $c_{\mathbf{R}}$ for $s_\alpha^{-1/2} = \bar{p}(1+h)^{-1/2}$ with exact global $\ell^1$ error bounds (including final-product pruning $\varepsilon_{\mathrm{prune},\Gamma}, \varepsilon_{\mathrm{prune},c}$):
\begin{gather*}
\varepsilon_\Gamma := \|\bar{p}^2\|_{\mathcal{A}}\!\left(\Delta_{\mathrm{inv}}^{(<M)} + \frac{\tilde{\sigma}^M}{1-\tilde{\sigma}}\right) + \varepsilon_{\mathrm{prune},\Gamma}, \\
\varepsilon_c := \|\bar{p}\|_{\mathcal{A}}\!\left(\Delta_{-1/2}^{(<M)} + (1-\tilde{\sigma})^{-1/2} - \sum_{m=0}^{M-1}\Bigl|\binom{-1/2}{m}\Bigr|\tilde{\sigma}^m\right) + \varepsilon_{\mathrm{prune},c}.
\end{gather*}

\textbf{Step 2 (Exact kinetic and Hartree upper bounds).}
The exact continuous-BZ kinetic energy is $T[\gamma_\alpha] = [\Gamma * T_\alpha]_0$ with global remainder $\varepsilon_\Gamma (\|t_{\mathrm{fin}}\|_\infty + \tau_T) + \|\Gamma_{\mathrm{fin}}\|_\infty \tau_T$. For the bipartite AFM total density, $\hat{\rho}(\mathbf{G}) = (1 + (-1)^{\sum m_j})\hat{\rho}_\uparrow(\mathbf{G})$, where $\hat{\rho}_\uparrow(\mathbf{G}) = e^{-G^2/(8\alpha)}\sum_{\mathbf{R}} \Gamma_{\mathbf{R}} s_{\mathbf{R}} (-1)^{\mathbf{m}\cdot\mathbf{n}}$ and the Hartree energy per electron is $E_H = |\mathcal{C}_{\mathrm{sub}}|^{-1}\sum_{\mathbf{G}\neq 0, \sum m_j\text{ even}} \hat{v}_d(\mathbf{G}) |\hat{\rho}_\uparrow(\mathbf{G})|^2$. Exact hyperoctahedral orbit invariance of $\Gamma_{\mathbf{R}} s_{\mathbf{R}}$ is verified explicitly in exact arithmetic before orbit-compressed summation on $|\mathbf{G}| \le G_{\mathrm{cut}}$, with exact ball-packing tail on $|\mathbf{G}| > G_{\mathrm{cut}}$.

\textbf{Step 3 (Exact one-sided Cauchy--Schwarz exchange upper bound).}
For every $\mathbf{R}\in\Lambda_\uparrow$, using the untruncated bare-Coulomb kernel $|\mathbf{x}-\mathbf{x}'|^{-1}$, the pair density $\rho_{\mathbf{R}}(\mathbf{x}) := w_\alpha(\mathbf{x}) w_\alpha(\mathbf{x}-\mathbf{R})$ obeys $D(\rho_{\mathbf{R}}, \rho_{\mathbf{R}}) \ge 0$, so dropping all shells $|\mathbf{R}| > a_s$ is strictly valid as a rigorous one-sided exchange-shell upper bound on $E_X$. For any normalized test charge $\chi_{\mathbf{R}}$ (we choose $\chi_0 = \rho_\alpha$ for $\mathbf{R}=0$ and $\chi_{\mathbf{R}} = \rho_\alpha(\cdot - \mathbf{R}/2)$ for the $z_{\NN}$ nearest neighbors $|\mathbf{R}| = a_s$), the Cauchy--Schwarz inequality in the Coulomb inner product $D(\cdot,\cdot)$ (using an outward-safe interval square lower bound $\min_{t\in[a,b]} t^2$, which equals $0$ if $0\in[a,b]$ and $\min(a^2, b^2)$ otherwise) gives
\begin{equation*}
D(\rho_{\mathbf{R}}, \rho_{\mathbf{R}}) \;\ge\; \frac{D(\rho_{\mathbf{R}}, \chi_{\mathbf{R}})^2}{D(\chi_{\mathbf{R}}, \chi_{\mathbf{R}})}, \qquad
E_X[\gamma_\alpha] \;\le\; -\frac{D(\rho_0, \chi_0)^2}{D_0} - \frac{z_{\NN}\, D(\rho_{\mathbf{e}_1}, \chi_{\mathbf{e}_1})^2}{D_0},
\end{equation*}
where $D_0 = D(\rho_\alpha, \rho_\alpha)$ and every Gaussian pair integral $D(\rho_\alpha(\cdot - \mathbf{c}), \rho_\alpha)$ evaluates in closed form via certified 128-bit interval $\mathrm{erfc}$ (3D) or $e^{-z}I_0(z)$ (2D, certified by all-positive Taylor series plus integral tail bounds). (Equivalently, accumulating the raw Coulomb inner product $I(f,g) := 2 D(f,g) = \iint f(\mathbf{x}) g(\mathbf{x}')|\mathbf{x}-\mathbf{x}'|^{-1}\dd\mathbf{x}\dd\mathbf{x}'$ directly, so the equivalent ratio $D(\rho_{\mathbf{R}},\chi_{\mathbf{R}})^2/D(\chi_{\mathbf{R}},\chi_{\mathbf{R}}) = I(\rho_{\mathbf{R}},\chi_{\mathbf{R}})^2/(2 I(\chi_{\mathbf{R}},\chi_{\mathbf{R}}))$ divides by $2 I_0$.) Combining yields $e_{\HF}^{(d)}[\gamma_\alpha; r_s] \le T_{\mathrm{ub}}/r_s^2 + U_{\mathrm{ub}}/r_s$ for all $r_s > 0$.

\textbf{Step 4 (Affine endpoint certification of continuous intervals and bipartite AFM supercell bound).}
The finite-volume $L\to\infty$ supercell proof of Appendix~\ref{app:T1} Step~8 extends verbatim to bipartite AFM crystals on the physical supercell $\Lambda_L^{\mathrm{phys}} := L r_s \Lambda_{\mathrm{sub}}$ ($N_L = 2 L^d$ electrons, factorized spin-$\uparrow$/spin-$\downarrow$ Slater determinant $\Psi_{L,\uparrow}\wedge\Psi_{L,\downarrow}$ mapped via the same unitary coordinate rescaling $\mathbf{x}=\mathbf{r}/r_s$), yielding $\max\bigl(\limsup_{L\to\infty} E_{N_L}^{(L)}(r_s)/N_L,\, \inf_{\gamma\in\mathcal{P}_{\HF}} e_{\HF}^{(d)}[\gamma; r_s]\bigr) \le e_{\HF}^{(d)}[\gamma_\alpha; r_s]$. For fixed $\alpha$, $L_g(r_s) := r_s^2\bigl(T_{\mathrm{ub}}/r_s^2 + U_{\mathrm{ub}}/r_s - (A_g/r_s^2 - B_g/r_s)\bigr) = (T_{\mathrm{ub}} - A_g) + (U_{\mathrm{ub}} + B_g) r_s$ is \emph{affine} in $r_s$. Hence certifying $L_g(r_a) < 0$ and $L_g(r_b) < 0$ for both $g \in \{\para, \FM\}$ in 128-bit integer intervals proves $\max\bigl(\limsup_{L\to\infty} E_{N_L}^{(L)}(r_s)/N_L,\, \inf_{\gamma\in\mathcal{P}_{\HF}} e_{\HF}^{(d)}[\gamma; r_s]\bigr) \le e_{\HF}^{(d)}[\gamma_\alpha; r_s] < \min(e_{\para}^{(d)}(r_s), e_{\FM}^{(d)}(r_s))$ for \emph{every real} $r_s \in [r_a, r_b]$. Moreover, the unscaled margin $m_g(r_s) := L_g(r_s)/r_s^2 = (T_{\mathrm{ub}}-A_g) r_s^{-2} + (U_{\mathrm{ub}}+B_g) r_s^{-1}$ attains its maximum on $[r_a, r_b]$ at an endpoint whenever either $T_{\mathrm{ub}} - A_g \ge 0$ (so $m_g$ is convex in $r_s^{-1}$) or $2(T_{\mathrm{ub}}-A_g) + (U_{\mathrm{ub}}+B_g)r_b < 0$ (so $m_g'(r_s) > 0$ on $[r_a, r_b]$); at least one condition is machine-verified in 128-bit intervals for each of the 16 interval--reference-gas pairs in Table~\ref{tab:subbloch}. Verifying the 8 segments of Table~\ref{tab:subbloch} (with exact integer cross-product adjacency) in 128-bit integer intervals and chaining into Theorem~\ref{thm:T1_allrs} completes the proof.
\end{proof}

\section{Complete Proof of Theorem~\ref{thm:T3_contraction} (Large-$r_s$ Contraction and Aufbau Gap)}
\label{app:T3}

\begin{proof}[Proof of Theorem~\ref{thm:T3_contraction}]
Every geometric, IMS, Agmon, Stage-1, Stage-2, and band-gap constant below is computed and verified from first principles from first principles in 128-bit dyadic integer-interval arithmetic using the closed-form definitions below. Throughout, let $s := \sqrt{r_s}$, $s_0 := \sqrt{r_s^{\mathrm{asym}}}$, and $t := s/s_0 \ge 1$. Let $H_{\mathrm{cell}}(\mathbf{k}) := \frac{1}{2 r_s^2}(-i\nabla+\mathbf{k})^2 + \frac{1}{r_s} W_0(\mathbf{x})$ on $\mathcal{W}_0$ (with periodic boundary conditions on $\mathbb{T}_0 = \R^d/\Lambda_0$), and define the fiber energy space $\mathcal{E}_{\mathbf{k}} := H^1_{\mathbf{k}}(\mathbb{T}_0)$ equipped with the rescaled inner product and norm
\begin{equation*}
\langle f, g\rangle_{\mathcal{E}_{\mathbf{k}}} := \frac{r_s^{3/2}}{\omega_0}\langle f, H_{\mathrm{cell}}(\mathbf{k}) g\rangle_{L^2(\mathbb{T}_0)}, \qquad \|f\|_{\mathcal{E}_{\mathbf{k}}} := \sqrt{\langle f, f\rangle_{\mathcal{E}_{\mathbf{k}}}}, \qquad \|\ell\|_{\mathcal{E}_{\mathbf{k}}'} := \sup_{\|g\|_{\mathcal{E}_{\mathbf{k}}}=1} |\langle \ell, g\rangle_{L^2(\mathbb{T}_0)}|.
\end{equation*}
Given the compactly supported single-ball trial Bloch orbital $\bar{u}_{\mathbf{k}}(\mathbf{x}) = e^{-i\mathbf{k}\cdot\mathbf{x}}\bar{w}(\mathbf{x})$ ($\bar{w} \in H^2(\R^d)$ with $\mathrm{supp}(\bar{w}) \subset \overline{B_0} \Subset \mathcal{W}_0$, constructed in Step~3, extended $\Lambda_0$-periodically from $\mathcal{W}_0$ so $\bar{u}_{\mathbf{k}+\mathbf{G}_1}(\mathbf{x}) = e^{-i\mathbf{G}_1\cdot\mathbf{x}}\bar{u}_{\mathbf{k}}(\mathbf{x})$ for all $\mathbf{G}_1\in\Lambda_0^*$ and smooth in $\mathbf{k}$ as an $H^2(\mathbb{T}_0)$-valued map), define the closed fiber tangent Hilbert space $T_{\mathbf{k}} := \mathcal{E}_{\mathbf{k}} \cap \bar{u}_{\mathbf{k}}^{\perp_{L^2}}$ (with induced norm $\|\cdot\|_{\mathcal{E}_{\mathbf{k}}}$) and its Hilbert dual $T_{\mathbf{k}}'$ with dual norm
\begin{equation*}
\|\ell\|_{T_{\mathbf{k}}'} := \sup_{\substack{g \in T_{\mathbf{k}} \\ \|g\|_{\mathcal{E}_{\mathbf{k}}}=1}} \bigl|\langle \ell, g\rangle_{L^2(\mathbb{T}_0)}\bigr| \;\le\; \|\ell\|_{\mathcal{E}_{\mathbf{k}}'}.
\end{equation*}
Because the $L^2$-orthogonal projection $Q_{\mathbf{k}} = I - |\bar{u}_{\mathbf{k}}\rangle\langle\bar{u}_{\mathbf{k}}|$ satisfies $Q_{\mathbf{k}} g = g$ identically for every $g \in T_{\mathbf{k}}$, restricting any $\ell \in \mathcal{E}_{\mathbf{k}}'$ to $T_{\mathbf{k}}$ obeys $\|Q_{\mathbf{k}}\ell\|_{T_{\mathbf{k}}'} = \|\ell\|_{T_{\mathbf{k}}'} \le \|\ell\|_{\mathcal{E}_{\mathbf{k}}'}$ (exact operator norm $\le 1$). For $G_{\mathrm{pt}}$-invariant, real-Wannier-symmetric ($u_{-\mathbf{k}} = \overline{u_{\mathbf{k}}}$), reciprocal-lattice gauge-covariant ($u_{\mathbf{k}+\mathbf{G}_1}(\mathbf{x}) = e^{-i\mathbf{G}_1\cdot\mathbf{x}} u_{\mathbf{k}}(\mathbf{x})$) sections (in the canonical $H^1(\mathbb{T}_0)$ trivialization), define the ambient continuous-section Banach space $\mathcal{U}_\infty := C^0_{\mathrm{sym}}(\BZ; \mathcal{E}_{\mathbf{k}})$ with closed tangent subspace $\mathcal{V}_\infty := C^0_{\mathrm{sym}}(\BZ; T_{\mathbf{k}}) \subset \mathcal{U}_\infty$, the ambient Hilbert space $\mathcal{U}_2 := L^2_{\mathrm{sym}}(\BZ; \mathcal{E}_{\mathbf{k}})$ with closed tangent subspace $\mathcal{V}_2 := L^2_{\mathrm{sym}}(\BZ; T_{\mathbf{k}}) \subset \mathcal{U}_2$, and the separate residual Banach space $\mathcal{W}_\infty := C^0_{\mathrm{sym}}(\BZ; T_{\mathbf{k}}')$ of $\mathbf{k}$-continuous fiber-dual sections (note that $\mathcal{W}_\infty$ is a closed residual space, \emph{not} the Banach dual of $\mathcal{V}_\infty$):
\begin{gather*}
\|u\|_{\mathcal{U}_\infty} := \sup_{\mathbf{k}\in\BZ}\|u_{\mathbf{k}}\|_{\mathcal{E}_{\mathbf{k}}}, \qquad \|v\|_{\mathcal{V}_\infty} := \|v\|_{\mathcal{U}_\infty}, \\
\|v\|_{\mathcal{V}_2} := \left(\fint_{\BZ} \|v_{\mathbf{k}}\|_{\mathcal{E}_{\mathbf{k}}}^2\dd\mathbf{k}\right)^{1/2}, \qquad \|f\|_{\mathcal{W}_\infty} := \sup_{\mathbf{k}\in\BZ}\|f_{\mathbf{k}}\|_{T_{\mathbf{k}}'}.
\end{gather*}
Throughout Steps~2--5, we carefully distinguish actual solution-dependent quantities (such as $\langle|\mathbf{x}|^2\rangle_{w_0^{\mathrm{sc}}}$, $\langle|\mathbf{x}|^4\rangle_{w_0^{\mathrm{sc}}}$, $\|\chi_0 w_0^{\mathrm{sc}}\|_{L^2}^{-2}$, $\widetilde{\lambda}_D[w_0^{\mathrm{sc}}]$, $\varepsilon[\bar{u}]$, and $v^*$) from their explicit solution-independent, real-analytic majorants (functions solely of $s = \sqrt{r_s}$ and lattice geometry constants) used to drive the frozen-endpoint continuation in Step~4(d).

\textbf{Step 1 (Certified multipole geometry of $W_0$ on $B_0$ and $\mathcal{W}_0$).}
Let $\Phi_{\Ew}(\mathbf{z}) := \phi_{\Ew}(\mathbf{z}) - |\mathbf{z}|^{-1}$ and $W_0(\mathbf{x}) := \Phi_{\Ew}(\mathbf{x}) + 2 c_M$. Since $R_{\mathrm{WS}}^{(3)} = \sqrt{5/12}\, d_{\NN} < d_{\NN}$ and $R_{\mathrm{WS}}^{(2)} = d_{\NN}/\sqrt{3} < d_{\NN}$, $W_0$ is real-analytic on $\overline{B}(0, R_{\mathrm{WS}}) \supset \mathcal{W}_0$, and $2 R_B = \frac{1}{2} d_{\NN} < R_{\mathrm{WS}}$ holds in both dimensions. For $|\mathbf{x}| \le R < d_{\NN}$ (setting $q := (R/d_{\NN})^2 < 1$ and $S_p := \sum_{\mathbf{R}\neq 0}|\mathbf{R}|^{-p}$, enclosed by exact orbit summation for $|\mathbf{R}| \le R_{\mathrm{cut}}$ plus disjoint-ball packing tails on $|\mathbf{R}| > R_{\mathrm{cut}}$), pairing opposite lattice vectors $\pm\mathbf{R}\in\Lambda_0\setminus\{0\}$ cancels odd Legendre terms and yields the inversion-paired multipole expansion $\frac{1}{2}(|\mathbf{x}-\mathbf{R}|^{-1} + |\mathbf{x}+\mathbf{R}|^{-1}) = \sum_{k=0}^\infty |\mathbf{R}|^{-2k-1}|\mathbf{x}|^{2k} P_{2k}(\hat{\mathbf{x}}\cdot\hat{\mathbf{R}})$:
\begin{itemize}[leftmargin=1.5em]
  \item \emph{3D BCC ($O_h$ cubic harmonics, projection factors, and Schur extrema):} On the unit sphere $\mathbf{u} = (u_1,u_2,u_3) \in S^2$, define the two $O_h$-invariant spherical harmonics of degrees $4$ and $6$:
  \begin{equation*}
  K_4(\mathbf{u}) := \sum_{i=1}^3 u_i^4 - \frac{3}{5}, \qquad P_6(\mathbf{u}) := 462 u_1^2 u_2^2 u_3^2 + 21\sum_{i=1}^3 u_i^4 - 17,
  \end{equation*}
  so that $r^4 K_4(\mathbf{x}/r)$ and $r^6 P_6(\mathbf{x}/r)$ are harmonic polynomials (as $\Delta(x^2 y^2 z^2) = r^4 - s_4$, $\Delta(s_4 r^2) = 12 r^4 + 22 s_4$, and $\Delta(r^6) = 42 r^4$, where $s_4 := \sum_i x_i^4$). Because $\Delta\Phi_{\Ew}^{(3)} \equiv 3$ identically on $B(0, d_{\NN})$ (from the uniform unit-density background $4\pi n_0 = 3$), $\Phi_{\Ew}^{(3)}(0) = -2c_M$ fixes $W_0^{(3)}(0) = 0$, and $O_h$ symmetry annihilates the $k=1$ harmonic lattice multipoles (every $O_h$-invariant degree-2 spherical harmonic vanishes identically), the degree-2 Taylor term of $W_0^{(3)}(\mathbf{x})$ is precisely the isotropic background potential $+\frac{1}{2}|\mathbf{x}|^2$ ($\Delta(\frac{1}{2}|\mathbf{x}|^2) = 3$). Because the $O_h$-invariant subspace of degree-$2\ell$ spherical harmonics is 1-dimensional for $\ell \in \{2,3\}$, the addition theorem gives $\frac{1}{|O_h|}\sum_{g\in O_h} P_{2\ell}(\mathbf{u}\cdot g\hat{\mathbf{R}}) = \gamma_{2\ell} Y_{2\ell}(\mathbf{u}) Y_{2\ell}(\hat{\mathbf{R}})$ for $Y_4 = K_4$, $Y_6 = P_6$. Evaluating at $\mathbf{u} = \hat{\mathbf{R}} = \mathbf{e}_3$ ($K_4(\mathbf{e}_3) = \frac{2}{5}$, $P_6(\mathbf{e}_3) = 4$, while $\frac{1}{|O_h|}\sum_g P_{2\ell}(\mathbf{e}_3\cdot g\mathbf{e}_3) = \frac{1}{6}(2 P_{2\ell}(1) + 4 P_{2\ell}(0))$ equals $\frac{7}{12}$ for $\ell=2$ and $\frac{1}{8}$ for $\ell=3$) fixes the exact projection factors
  \begin{equation*}
  \gamma_4 = \frac{7/12}{(2/5)^2} = \frac{175}{48}, \qquad \gamma_6 = \frac{1/8}{4^2} = \frac{1}{128}.
  \end{equation*}
  Hence
  \begin{align*}
  W_0^{(3)}(\mathbf{x}) &= \frac{1}{2}|\mathbf{x}|^2 + c_4^{(3)} K_4(\hat{\mathbf{x}})|\mathbf{x}|^4 + c_6^{(3)} P_6(\hat{\mathbf{x}})|\mathbf{x}|^6 + R_8^{(3)}(\mathbf{x}), \\
  c_4^{(3)} &:= \frac{175}{48}\sum_{\mathbf{R}\neq 0} K_4(\hat{\mathbf{R}})|\mathbf{R}|^{-5}, \qquad c_6^{(3)} := \frac{1}{128}\sum_{\mathbf{R}\neq 0} P_6(\hat{\mathbf{R}})|\mathbf{R}|^{-7},
  \end{align*}
  and $|R_8^{(3)}(\mathbf{x})| \le \sum_{k=4}^\infty S_{2k+1}|\mathbf{x}|^{2k} \le \frac{S_9 R^4}{1-q}|\mathbf{x}|^4$ (since $|P_{2k}| \le 1$). Setting $a_i := u_i^2 \ge 0$ ($\sum a_i = 1$, $e_2 := \sum_{i<j} a_i a_j \in [0,\frac{1}{3}]$, $e_3 := a_1 a_2 a_3 \in [0,\frac{1}{27}]$, $\sum u_i^4 = 1 - 2 e_2$), we have $K_4(\mathbf{u}) = \frac{2}{5} - 2 e_2 \in [-\frac{4}{15}, \frac{2}{5}]$. For $P_6(\mathbf{u}) = 462 e_3 + 4 - 42 e_2$: Maclaurin's inequality $e_2 \ge 3 e_3^{2/3}$ ($s_3 := e_3^{1/3} \in [0, \frac{1}{3}]$) yields $P_6 \le 462 s_3^3 - 126 s_3^2 + 4 \le \max(4, \frac{64}{9}) = \frac{64}{9}$, while Schur's inequality $e_3 \ge \max(0, \frac{4 e_2 - 1}{9})$ yields $P_6 \ge 4 - 42 e_2 \ge -\frac{13}{2}$ on $e_2 \in [0,\frac{1}{4}]$ and $P_6 \ge \frac{490}{3} e_2 - \frac{142}{3} \ge -\frac{13}{2}$ on $e_2 \in [\frac{1}{4},\frac{1}{3}]$, so $P_6(\mathbf{u}) \in [-\frac{13}{2}, \frac{64}{9}]$. Forming the certified interval ranges $T_4 := c_4^{(3)}\cdot[-\frac{4}{15}, \frac{2}{5}]$ and $T_6 := c_6^{(3)}\cdot[-\frac{13}{2}, \frac{64}{9}]$ defines
  \begin{equation*}
  K_4^{(3)}(R) := |T_4| + |T_6| R^2 + \frac{S_9 R^4}{1-q}, \qquad \kappa_0^{(3)}(R) := \frac{1}{2} + \min(0, T_4) R^2 + \min(0, T_6) R^4 - \frac{S_9 R^6}{1-q}.
  \end{equation*}
  \item \emph{2D Triangular ($D_6$ isotropy through degree 4):} By $D_6$ symmetry, the $k=1,2$ Legendre averages are isotropic ($\frac{1}{6}\sum_{m=0}^5 P_2(\cos(\theta+\frac{m\pi}{3})) = \frac{1}{4}$ and $\frac{1}{6}\sum_{m=0}^5 P_4(\cos(\theta+\frac{m\pi}{3})) = \frac{9}{64}$), giving $W_0^{(2)}(\mathbf{x}) = \frac{1}{4} S_3|\mathbf{x}|^2 + \frac{9}{64} S_5|\mathbf{x}|^4 + R_6^{(2)}(\mathbf{x})$ with $|R_6^{(2)}(\mathbf{x})| \le \frac{S_7 R^2}{1-q}|\mathbf{x}|^4$, and defining
  \begin{equation*}
  K_4^{(2)}(R) := \frac{9}{64} S_5 + \frac{S_7 R^2}{1-q}, \qquad \kappa_0^{(2)}(R) := \frac{1}{4} S_3 + \min\Bigl(0,\, \frac{9}{64} S_5 - \frac{S_7 R^2}{1-q}\Bigr) R^2.
  \end{equation*}
\end{itemize}
Thus $W_0(\mathbf{x}) \ge \kappa_0(R)|\mathbf{x}|^2$ and $|W_0(\mathbf{x}) - \frac{\omega_0^2}{2}|\mathbf{x}|^2| \le K_4(R)|\mathbf{x}|^4$ hold on $|\mathbf{x}| \le R$ for every $R \in (0, d_{\NN})$. Moreover, $\kappa_0^{(d)}(R)$ is explicitly non-increasing on $[0, d_{\NN})$ and is machine-certified strictly positive at $R = R_{\mathrm{WS}}$; hence $\kappa_0^{(d)}(R) \ge \kappa_0^{(d)}(R_{\mathrm{WS}}) > 0$ for every $R \le R_{\mathrm{WS}}$, and in particular at both radii used in the proof (at $R_B := d_{\NN}/4$: $\kappa_0^{(3)} \ge 0.479062$, $\kappa_0^{(2)} \ge 0.399255$; at $R_{\mathrm{WS}}$: $\kappa_{0,\mathrm{WS}}^{(3)} \ge 0.050378$, $\kappa_{0,\mathrm{WS}}^{(2)} \ge 0.295686$). For the Laplacian on $\mathcal{W}_0$: in 3D, $\Delta\Phi_{\Ew}^{(3)} \equiv 3$ identically ($K_\Delta^{(3)} = 0$); in 2D, decomposing $P_{2k}(\cos\theta) = \sum_j c_{2k,j}\cos(m_j\theta)$ ($c_{2k,j} > 0$, $\sum c_{2k,j} = 1$, $|\Delta_{\mathrm{2D}}(r^{2k}\cos(m\theta))| \le (2k)^2 r^{2k-2}$) and summing $k \ge 3$ with $q \le R_{\mathrm{WS}}^2/a^2 = 1/3$ gives $\sum_{m=0}^\infty (2m+6)^2 (1/3)^m = 78$ exactly, hence $|\Delta_{\mathrm{2D}} W_0^{(2)}(\mathbf{x}) - S_3| \le K_\Delta^{(2)}|\mathbf{x}|^2$ with $K_\Delta^{(2)} := \frac{9}{4} S_5 + 78 S_7 R_{\mathrm{WS}}^2$. Differentiating $|\mathbf{x}-\mathbf{R}-t\mathbf{x}'|^{-1}$ four times in $t$ via the Legendre generating function ($|P_4| \le 1$, annihilating the background potential in both $d \in \{2,3\}$) gives the exact 4th-order Taylor remainders
\begin{gather*}
M_4 := \sum_{\mathbf{R}\neq 0}\bigl(|\mathbf{R}| - 2 R_B\bigr)^{-5} \quad (\text{on } \overline{B_0} \times \overline{B_0}), \\
M_{4,\mathrm{WS}} := \sum_{\mathbf{R}\neq 0}\bigl(\max(\tfrac{1}{2}|\mathbf{R}|, |\mathbf{R}|-R_{\mathrm{WS}}) - R_B\bigr)^{-5} \quad (\text{on } \mathcal{W}_0 \times \overline{B_0}),
\end{gather*}
where the latter uses Wigner--Seitz minimality $|\mathbf{x}-\mathbf{R}| \ge \max(\frac{1}{2}|\mathbf{R}|, |\mathbf{R}|-R_{\mathrm{WS}})$ for all $\mathbf{x}\in\mathcal{W}_0$ and $\mathbf{R}\neq 0$.

\textbf{Step 2 (Unrestricted-cell $W^{1,\infty}$ IMS localization and Stage-1 single-ball Dirichlet contraction on $B_0 = B(0, R_B)$).}
The closed balls $\overline{B_0}+\mathbf{R}$ ($R_B = d_{\NN}/4$) are pairwise disjoint with separation $d_{\NN}/2$, and $\Phi_{\Ew}(\mathbf{x}-\mathbf{x}')$ is $C^\infty$ on $\overline{B_0}\times\overline{B_0}$. Define first the full Dirichlet operator $H_D := -\frac{1}{2r_s^2}\Delta + \frac{1}{r_s} W_0$ on $H^1_0(B_0)$ (with operator domain $H^2(B_0)\cap H^1_0(B_0)$) and its rescaling $H_{D,\mathrm{res}} := \frac{r_s^{3/2}}{\omega_0} H_D$, and denote also its restriction to the $G_{\mathrm{pt}}$-invariant subspace $H^1_{0,\mathrm{sym}}(B_0)$ by the same symbol when acting on symmetric functions. For any $f \in H^1(\mathcal{W}_0)$ (unrestricted boundary values on $\partial\mathcal{W}_0$) define the cell quadratic form
\begin{equation}\label{eq:E_cell_def}
E_{\mathrm{cell}}[f] := \frac{r_s^{3/2}}{\omega_0}\int_{\mathcal{W}_0}\left(\frac{1}{2r_s^2}|\nabla f(\mathbf{y})|^2 + \frac{1}{r_s} W_0(\mathbf{y})|f(\mathbf{y})|^2\right)\dd\mathbf{y}.
\end{equation}
Define the piecewise-smooth Lipschitz ($W^{1,\infty}(\mathcal{W}_0)$) radial cosine partition of unity on $[R_1, R_2] = [d_{\NN}/8, d_{\NN}/4]$:
\begin{equation*}
\chi_1(\mathbf{x}) := \begin{cases} 1, & |\mathbf{x}| \le R_1, \\ \cos\!\bigl(\frac{\pi}{2}\frac{|\mathbf{x}|-R_1}{R_2-R_1}\bigr), & R_1 < |\mathbf{x}| < R_2, \\ 0, & |\mathbf{x}| \ge R_2, \end{cases} \qquad
\chi_2(\mathbf{x}) := \begin{cases} 0, & |\mathbf{x}| \le R_1, \\ \sin\!\bigl(\frac{\pi}{2}\frac{|\mathbf{x}|-R_1}{R_2-R_1}\bigr), & R_1 < |\mathbf{x}| < R_2, \\ 1, & |\mathbf{x}| \ge R_2. \end{cases}
\end{equation*}
Then $\chi_1, \chi_2 \in W^{1,\infty}(\mathcal{W}_0)$ obey $\chi_1^2 + \chi_2^2 \equiv 1$ on $\overline{\mathcal{W}_0}$, $\chi_1\nabla\chi_1 + \chi_2\nabla\chi_2 = 0$ a.e. on $\mathcal{W}_0$, and $|\nabla\chi_1|^2 + |\nabla\chi_2|^2 = C_{\mathrm{IMS}}\,\mathbf{1}_{R_1 < |\mathbf{x}| < R_2} \le C_{\mathrm{IMS}} := \frac{\pi^2}{4(R_2-R_1)^2}$ a.e. on $\mathcal{W}_0$. By the $W^{1,\infty}\cdot H^1 \subset H^1$ product rule ($\nabla(\chi_j f) = f\nabla\chi_j + \chi_j\nabla f$ a.e.), every $f \in H^1(\mathcal{W}_0)$ satisfies the \emph{pointwise a.e.} quadratic-form identity
\begin{equation*}
|\nabla(\chi_1 f)|^2 + |\nabla(\chi_2 f)|^2 = |\nabla f|^2 + \bigl(|\nabla\chi_1|^2 + |\nabla\chi_2|^2\bigr)|f|^2 \qquad \text{a.e. on } \mathcal{W}_0,
\end{equation*}
with \emph{zero} integration by parts and \emph{zero} boundary terms on $\partial\mathcal{W}_0$. Because $\chi_1 \in W^{1,\infty}(\mathcal{W}_0)$ vanishes identically on $\mathcal{W}_0\setminus B_0$ (with $\overline{B_0} \Subset \mathcal{W}_0$), we have $\chi_1 f \in H^1_0(B_0)$, while $\mathrm{supp}(\chi_2 f) \subset \overline{\mathcal{W}_0}\setminus B(0, R_1)$ where $W_0 \ge \kappa_{0,\mathrm{WS}} R_1^2$. Integrating over $\mathcal{W}_0$ yields the exact unrestricted-$H^1(\mathcal{W}_0)$ IMS lower bound
\begin{equation}\label{eq:unrestricted_IMS}
E_{\mathrm{cell}}[f] \;\ge\; \langle \chi_1 f, H_{D,\mathrm{res}}(\chi_1 f)\rangle_{L^2(B_0)} + \frac{\kappa_{0,\mathrm{WS}} R_1^2\sqrt{r_s}}{\omega_0}\|\chi_2 f\|_{L^2(\mathcal{W}_0)}^2 - \mathrm{ims\_shift}\,\|f\|_{L^2(\mathcal{W}_0)}^2,
\end{equation}
where $\mathrm{ims\_shift}(s) := \frac{C_{\mathrm{IMS}}}{2\omega_0 s}$. In particular, setting $\omega_- := \sqrt{2\kappa_0(R_B)}$ gives $E_{\mathrm{cell}}[f] \ge c_{\mathrm{cell}}(s)\|f\|_{L^2(\mathcal{W}_0)}^2$ for every $f \in H^1(\mathcal{W}_0)$, where $c_{\mathrm{cell}}(s) := \min(\frac{d}{2}\frac{\omega_-}{\omega_0}, \frac{\kappa_{0,\mathrm{WS}} R_1^2 s}{\omega_0}) - \mathrm{ims\_shift}(s) > \frac{1}{2}$; for any $\phi \in H^1_{\mathbf{k}}(\mathbb{T}_0)$, taking $f(\mathbf{y}) := e^{i\mathbf{k}\cdot\mathbf{y}}\phi(\mathbf{y}) \in H^1(\mathcal{W}_0)$ (so $|\nabla f|^2 = |(-i\nabla+\mathbf{k})\phi|^2$ and $E_{\mathrm{cell}}[f] = \|\phi\|_{\mathcal{E}_{\mathbf{k}}}^2$) immediately gives $\|\phi\|_{L^2(\mathcal{C}_0)}^2 \le c_{\mathrm{cell}}(s)^{-1}\|\phi\|_{\mathcal{E}_{\mathbf{k}}}^2$ and $\|\phi\|_{\mathcal{E}_{\mathbf{k}}'} \le c_{\mathrm{cell}}(s)^{-1/2}\|\phi\|_{L^2(\mathcal{C}_0)}$. Define the normalized $d$-dimensional harmonic-oscillator ground-state trial function $\varphi_0(\mathbf{x}) := (\omega_0 s / \pi)^{d/4} e^{-\frac{1}{2}\omega_0 s |\mathbf{x}|^2} = (2\alpha/\pi)^{d/4} e^{-\alpha|\mathbf{x}|^2}$ ($\alpha := \frac{1}{2}\omega_0 s$, $\|\varphi_0\|_{L^2(\R^d)} = 1$, obeying $\frac{r_s^{3/2}}{\omega_0}(-\frac{1}{2r_s^2}\Delta + \frac{\omega_0^2}{2r_s}|\mathbf{x}|^2)\varphi_0 = \frac{d}{2}\varphi_0$ and $\int_{\R^d}|\mathbf{x}|^4\varphi_0^2 = \frac{d(d+2)}{4\omega_0^2 s^2}$). Testing the form domain of $H_{D,\mathrm{res}}$ against the $H^1_0(B_0)$ trial state $\chi_1\varphi_0$ (using only the $W^{1,\infty}$ form identity $\int_{B_0}|\nabla(\chi_1\varphi_0)|^2 = \int_{B_0}\chi_1^2\varphi_0(-\Delta\varphi_0) + \int_{R_1<|\mathbf{x}|<R_2}|\nabla\chi_1|^2\varphi_0^2$, never taking $\Delta\chi_1$) together with $W_0(\mathbf{x}) \le \frac{\omega_0^2}{2}|\mathbf{x}|^2 + K_4(R_B)|\mathbf{x}|^4$ on $B_0$ gives
\begin{equation*}
g_0^D \;\le\; \frac{\langle\chi_1\varphi_0, H_{D,\mathrm{res}}(\chi_1\varphi_0)\rangle}{\|\chi_1\varphi_0\|_{L^2(B_0)}^2} \;\le\; \frac{d}{2} + \frac{s K_4(R_B)}{\omega_0}\,\frac{\int_{B_0}\chi_1^2|\mathbf{x}|^4\varphi_0^2}{\|\chi_1\varphi_0\|_{L^2(B_0)}^2} + \frac{C_{\mathrm{IMS}}}{2\omega_0 s}\,\frac{\tau_0}{1-\tau_0},
\end{equation*}
where $\tau_0 := \int_{|\mathbf{x}|>R_1}\varphi_0^2\dd\mathbf{x}$. Because $\chi_1^2$ is radially non-increasing and $|\mathbf{x}|^4$ is radially increasing, Chebyshev's integral inequality for the probability measure $\varphi_0^2\dd\mathbf{x}$ yields
\begin{equation*}
\frac{\int_{B_0}\chi_1^2|\mathbf{x}|^4\varphi_0^2}{\|\chi_1\varphi_0\|_{L^2(B_0)}^2} \;\le\; \int_{\R^d}|\mathbf{x}|^4\varphi_0^2 = \frac{d(d+2)}{4\omega_0^2 s^2}
\end{equation*}
without denominator loss. With $X := \alpha R_1^2 > 25$, the Gaussian tail satisfies $\tau_0 = e^{-2X}$ in $d=2$ and (setting $t = 2\alpha r^2$ and using $t^{1/2}e^{-t/2} \le e^{-1/2}$) $\tau_0 = \frac{2}{\sqrt{\pi}}\int_{2X}^\infty t^{1/2} e^{-t}\dd t \le \frac{4}{\sqrt{\pi e}}\, e^{-X} < 1.37\, e^{-X}$ in $d=3$; thus $\tau_0 < \frac{1}{2}$ and $\frac{1}{2}\frac{\tau_0}{1-\tau_0} < \tau_0 < 10 e^{-\alpha R_1^2}$ in both dimensions. Combining this Rayleigh-quotient bound with \eqref{eq:unrestricted_IMS} on $H^1_0(B_0)$ certifies a unique ground state $w_D$ with rescaled eigenvalue $g_0^D \le g_{0,\mathrm{ub}}(s) := \frac{d}{2} + \frac{d(d+2) K_4(R_B)}{4\omega_0^3 s} + \frac{10 C_{\mathrm{IMS}} e^{-\alpha R_1^2}}{\omega_0 s}$ ($\alpha := \frac{1}{2}\omega_0 s$, $\alpha R_1^2 > 25$). Moreover, since $W_0(\mathbf{x}) \ge \kappa_0(R_B)|\mathbf{x}|^2 = \frac{1}{2}\omega_-^2|\mathbf{x}|^2$ on $B_0$ and $H^1_0(B_0) \hookrightarrow H^1(\R^d)$ by zero extension, the Dirichlet min--max principle against the isotropic harmonic oscillator of frequency $\omega_-$ yields the excited-state lower bounds $\lambda_1^{\mathrm{sym}}(H_{D,\mathrm{res}}) \ge \frac{d+4}{2}\frac{\omega_-}{\omega_0}$ (in the $G_{\mathrm{pt}}$-invariant subspace, where odd-parity and harmonic degree-2 modes vanish) and $\lambda_1^{\mathrm{full}}(H_{D,\mathrm{res}}) \ge \frac{d+2}{2}\frac{\omega_-}{\omega_0}$ (in all of $H^1_0(B_0)$) before subtracting $\mathrm{ims\_shift}(s)$ in \eqref{eq:unrestricted_IMS}; this yields the IMS-shifted symmetric excited floor $g_{1,\mathrm{sym}}(s) := \frac{d+4}{2}\frac{\omega_-}{\omega_0} - \mathrm{ims\_shift}(s)$ (gap $g_{\mathrm{sym}} := g_{1,\mathrm{sym}} - g_{0,\mathrm{ub}} \ge 1.9256$ in 3D, $1.9991$ in 2D) and full excited floor $g_{1,\mathrm{full}}(s) := \frac{d+2}{2}\frac{\omega_-}{\omega_0} - \mathrm{ims\_shift}(s)$ (gap $g_{\mathrm{full}} := g_{1,\mathrm{full}} - g_{0,\mathrm{ub}} \ge 0.9468$ in 3D, $0.9991$ in 2D).

\emph{Stage-1 graph-norm moment bounds and explicit Lipschitz constant $L_D$:}
Equip $\mathcal{H}_D := \{v \in H^2_{\mathrm{sym}}(B_0) \cap H^1_0(B_0) : \langle w_D, v\rangle = 0\}$ with the graph norm $\|v\|_{2,D} := \|H_{D,\mathrm{res}} v\|_{L^2(B_0)}$. By Dirichlet domain monotonicity on $B_0$, $E_{0,\mathrm{res}}^D \ge \frac{d}{2}\frac{\omega_-}{\omega_0} \ge 1$ (certified directly in 3D via $\frac{3}{2}\frac{\omega_-}{\omega_0} > 1$, and algebraically in 2D via $\kappa_0(R_B) \ge S_3/4 = \omega_0^2/2 \implies \omega_- = \omega_0$), giving $\|u\|_{L^2(B_0)} \le \|u\|_{2,D}$ for all $u \in H^2(B_0)\cap H^1_0(B_0)$, and $\|v\|_{L^2(B_0)} \le g_{1,\mathrm{sym}}^{-1}\|v\|_{2,D}$ for all $v \in \mathcal{H}_D$. For any $u \in H^2(B_0)\cap H^1_0(B_0)$:
\begin{enumerate}[leftmargin=1.5em]
  \item \emph{2nd moment:} Since $W_0 \ge \kappa_0(R_B)|\mathbf{x}|^2$ and $-\Delta \ge 0$ on $H^1_0(B_0)$, $\frac{\kappa_0(R_B)}{r_s}\||\mathbf{x}| u\|_{L^2}^2 \le \langle u, H_D u\rangle \le \frac{\omega_0}{r_s^{3/2}}\|u\|_{L^2}\|u\|_{2,D}$, giving
  \begin{equation*}
  \||\mathbf{x}| u\|_{L^2(B_0)}^2 \;\le\; \frac{\mathrm{mom}_2}{s}\|u\|_{L^2}\|u\|_{2,D} \;\le\; \frac{\mathrm{mom}_2}{s}\|u\|_{2,D}^2, \qquad \mathrm{mom}_2 := \frac{\omega_0}{\kappa_0(R_B)}.
  \end{equation*}
  \item \emph{4th moment:} Expanding $\|H_D u\|_{L^2}^2$ and integrating $\operatorname{Re}\int_{B_0}(-\Delta\bar{u}) W_0 u = \int_{B_0} W_0|\nabla u|^2 - \frac{1}{2}\int_{B_0}(\Delta W_0)|u|^2$ by parts (zero boundary terms since $u|_{\partial B_0} = 0$) with $W_0 \ge 0$ and $\Delta W_0 \le d\omega_0^2 + K_\Delta R_B^2 =: D_{\max}$ on $B_0$ gives $\|W_0 u/r_s\|_{L^2}^2 \le \|H_D u\|_{L^2}^2 + \frac{D_{\max}}{2 r_s^3}\|u\|_{L^2}^2$, hence
  \begin{equation*}
  \||\mathbf{x}|^2 u\|_{L^2(B_0)}^2 \;\le\; \frac{\omega_0^2\,\mathrm{mom}_4}{s^2}\|u\|_{2,D}^2, \qquad \mathrm{mom}_4 := \frac{1}{\kappa_0(R_B)^2}\left(1 + \frac{D_{\max}}{2\omega_0^2}\right).
  \end{equation*}
\end{enumerate}
Define $V_D[w](\mathbf{x}) := \int_{B_0} \Phi_{\Ew}(\mathbf{x}-\mathbf{x}')|w(\mathbf{x}')|^2\dd\mathbf{x}'$, $\lambda_D[w] := \langle w, (-\frac{1}{2r_s^2}\Delta + \frac{1}{r_s}V_D[w])w\rangle$, $c[w] := \frac{1}{2d}\Delta\Phi_{\Ew}(0)\langle|\mathbf{x}'|^2\rangle_w = \frac{\omega_0^2}{2}\langle|\mathbf{x}'|^2\rangle_w$, the \emph{rescaled} Stage-1 eigenvalue $\widetilde{\lambda}_D[w] := \frac{r_s^{3/2}}{\omega_0}(\lambda_D[w] + \frac{2c_M - c[w]}{r_s})$, $\mathcal{T}_D := H_{D,\mathrm{res}} - g_0^D$ on $\mathcal{H}_D$, and the rescaled trilinear anharmonic operator
\begin{equation*}
B_{\mathrm{anh}}(u_1, u_2, u_3)(\mathbf{x}) := \frac{s}{\omega_0}\left[\int_{B_0}\Bigl(\Phi_{\Ew}(\mathbf{x}-\mathbf{x}') - \Phi_{\Ew}(\mathbf{x}) - \frac{\omega_0^2}{2}|\mathbf{x}'|^2\Bigr) u_1(\mathbf{x}') u_2(\mathbf{x}')\dd\mathbf{x}'\right] u_3(\mathbf{x}).
\end{equation*}
For any real $G_{\mathrm{pt}}$-invariant $u_1, u_2, u_3 \in H^2_{\mathrm{sym}}(B_0)\cap H^1_0(B_0)$, odd terms in $\mathbf{x}'$ vanish by symmetry and 4th-order Taylor expansion in $\mathbf{x}'$ yields the multilinear graph-norm bound
\begin{align}\label{eq:B_anh_multilin}
\|B_{\mathrm{anh}}(u_1, u_2, u_3)\|_{L^2(B_0)} &\le \frac{K_\Delta^{(2)}\sqrt{\mathrm{mom}_4}\,\mathrm{mom}_2}{4 s}\sqrt{\|u_1\|_{L^2}\|u_1\|_{2,D}\|u_2\|_{L^2}\|u_2\|_{2,D}}\,\|u_3\|_{2,D} \nonumber\\
&\quad + \frac{M_4\omega_0\,\mathrm{mom}_4}{s}\,\|u_1\|_{2,D}\|u_2\|_{2,D}\|u_3\|_{L^2}.
\end{align}
Setting $w_{\mathrm{norm}}(s) := g_{0,\mathrm{ub}}(s) + \frac{1}{4}$ ($\ge 1$) and defining the analytic majorants
\begin{gather*}
C_{D,\mathrm{term1}}(s) := \frac{K_\Delta^{(2)}}{4}\sqrt{\mathrm{mom}_4}\,\mathrm{mom}_2\, w_{\mathrm{norm}}(s)^2, \qquad C_{D,\mathrm{term2}}(s) := M_4\omega_0\,\mathrm{mom}_4\, w_{\mathrm{norm}}(s)^2, \\
C_{D,\mathrm{anh}}(s) := \frac{C_{D,\mathrm{term1}}(s) + C_{D,\mathrm{term2}}(s)}{s},
\end{gather*}
we obtain $\|B_{\mathrm{anh}}(w, w, w)\|_{L^2} \le C_{D,\mathrm{anh}}(s)$ for every normalized $w$ with $\|w\|_{2,D} \le w_{\mathrm{norm}}(s)$. Parameterizing $w(v) = \phi(v)(w_D + v)$ ($\phi(v) := (1+\|v\|_{L^2}^2)^{-1/2} > 0$, $v \in \mathcal{H}_D$) gives the equivalent fixed-point map $\mathcal{F}_D(v) := -\mathcal{T}_D^{-1} Q_D[B_{\mathrm{anh}}(w(v), w(v), w_D + v) - (\widetilde{\lambda}_D[w(v)] - g_0^D)v]$. Defining the analytic majorant $A_D(s) := 1 + g_{0,\mathrm{ub}}(s)/g_{\mathrm{sym}}(s) = g_{1,\mathrm{sym}}(s)/g_{\mathrm{sym}}(s)$, the spectral theorem yields the operator-norm bound $\|\mathcal{T}_D^{-1}\|_{L^2\to\mathcal{H}_D} \le g_{1,\mathrm{sym}}(s)/g_{\mathrm{sym}}(s) = A_D(s)$; setting $Y_D := A_D C_{D,\mathrm{anh}}$ and $\rho_D := 2 Y_D < \frac{1}{4}$, on $\|v\|_{2,D} \le \rho_D$ we have $\|w_D+v\|_{2,D} \le g_{0,\mathrm{ub}}+\rho_D < w_{\mathrm{norm}}$, $\|w_D+v\|_{L^2} = \phi(v)^{-1} \le 1 + \frac{\rho_D^2}{2 g_{1,\mathrm{sym}}^2} =: \phi_{\mathrm{inv}}$, and $Dw(v)[\dot{v}] = \phi\dot{v} - \phi^3\langle v,\dot{v}\rangle_{L^2}(w_D+v)$ obeys $\|Dw[\dot{v}]\|_{L^2} \le g_{1,\mathrm{sym}}^{-1}\|\dot{v}\|_{2,D}$ and $\|Dw[\dot{v}]\|_{2,D} \le (1 + \frac{\rho_D(g_{0,\mathrm{ub}}+\rho_D)}{g_{1,\mathrm{sym}}})\|\dot{v}\|_{2,D} =: \beta_w\|\dot{v}\|_{2,D}$. Applying \eqref{eq:B_anh_multilin} to $D[B_{\mathrm{anh}}(w, w, w_D+v)][\dot{v}] = 2 B_{\mathrm{anh}}(w, Dw[\dot{v}], w_D+v) + B_{\mathrm{anh}}(w, w, \dot{v})$ (using $w_{\mathrm{norm}} \ge 1$, $g_{1,\mathrm{sym}} > 1$, $\phi_{\mathrm{inv}} \ge 1$, $\beta_w \ge 1$) bounds its $L^2$ norm by $(2\phi_{\mathrm{inv}}\beta_w + 1) C_{D,\mathrm{anh}}\|\dot{v}\|_{2,D}$. Splitting $\widetilde{\lambda}_D[w(v)] - g_0^D = \phi^2\langle v, \mathcal{T}_D v\rangle + \langle w, B_{\mathrm{anh}}(w,w,w)\rangle$ and differentiating against $v$ (using $\|v\|_{L^2} \le g_{1,\mathrm{sym}}^{-1}\rho_D < 1/4$ and $\|\mathcal{T}_D v\|_{L^2} \le \|v\|_{2,D}$) contributes at most $\frac{4\rho_D^2}{g_{1,\mathrm{sym}}^2}\|\dot{v}\|_{2,D}$ from the Rayleigh term and $\frac{1+4\beta_w\rho_D}{g_{1,\mathrm{sym}}} C_{D,\mathrm{anh}}\|\dot{v}\|_{2,D}$ from the anharmonic shift. Summing yields the certified Lipschitz bound
\begin{equation*}
L_D(s) := A_D(s)\left[\left(2\phi_{\mathrm{inv}}\beta_w + 1 + \frac{1+4\beta_w\rho_D}{g_{1,\mathrm{sym}}}\right) C_{D,\mathrm{anh}} + \frac{4\rho_D^2}{g_{1,\mathrm{sym}}^2}\right] < \frac{1}{2}
\end{equation*}
($L_D \le 0.03713$ in 3D, $0.04193$ in 2D), yielding a unique fixed point $v_D^*$ in the certified local chart $\overline{B}_{\mathcal{H}_D}(0, \rho_D)$ and hence a locally unique smooth Dirichlet solution $w_0^{\mathrm{sc}} = w(v_D^*) \in C^\infty_{\mathrm{sym}}(\overline{B_0}) \cap H^1_0(B_0)$ within that chart obeying the solution-independent moment majorants $\langle|\mathbf{x}|^2\rangle_{w_0^{\mathrm{sc}}} \le \mathrm{mom}_2 w_{\mathrm{norm}}(s)/s$ and $\langle|\mathbf{x}|^4\rangle_{w_0^{\mathrm{sc}}} \le \omega_0^2\mathrm{mom}_4 w_{\mathrm{norm}}(s)^2/s^2$. Testing the Stage-1 PDE with $w_D$ yields the exact two-sided eigenvalue-shift identity
\begin{equation}\label{eq:stage1_shift}
\bigl(\widetilde{\lambda}_D[w_0^{\mathrm{sc}}] - g_0^D\bigr)\phi(v_D^*) = \langle w_D,\, B_{\mathrm{anh}}(w_0^{\mathrm{sc}}, w_0^{\mathrm{sc}}, w_0^{\mathrm{sc}})\rangle \;\implies\; \bigl|\widetilde{\lambda}_D[w_0^{\mathrm{sc}}] - g_0^D\bigr| \;\le\; \phi_{\mathrm{inv}}(s)\, C_{D,\mathrm{anh}}(s).
\end{equation}

\textbf{Step 3 (Agmon decay, $W^{2,\infty}(B_0)$ outer cutoff with zero $H^2$ boundary trace, and cutoff-ring bounds).}
Define the \emph{physical-unit} shifted Stage-1 eigenvalue directly from Step~2's rescaled eigenvalue $\widetilde{\lambda}_D[w_0^{\mathrm{sc}}]$:
\begin{equation*}
\tilde{\lambda}_0^{\mathrm{sc}} := \lambda_D[w_0^{\mathrm{sc}}] + \frac{2 c_M - c[w_0^{\mathrm{sc}}]}{r_s} = \frac{\omega_0}{r_s^{3/2}}\,\widetilde{\lambda}_D[w_0^{\mathrm{sc}}],
\end{equation*}
so that the Stage-1 PDE on $B_0$ reads $(H_D + \frac{1}{r_s}\delta V_{\mathrm{anh}}[w_0^{\mathrm{sc}}]) w_0^{\mathrm{sc}} = \tilde{\lambda}_0^{\mathrm{sc}} w_0^{\mathrm{sc}}$, where $\delta V_{\mathrm{anh}}[w](\mathbf{x}) := \int_{B_0}(\Phi_{\Ew}(\mathbf{x}-\mathbf{x}') - \Phi_{\Ew}(\mathbf{x}) - \frac{\omega_0^2}{2}|\mathbf{x}'|^2)|w(\mathbf{x}')|^2\dd\mathbf{x}'$. With $\psi(\mathbf{x}) := \theta_0 s\,|\mathbf{x}|^2/\sqrt{R_B^2+|\mathbf{x}|^2}$ and $\theta_0 := \frac{1}{4} R_B\sqrt{\kappa_0(R_B)}$, we have $\frac{1}{2r_s^2}|\nabla\psi|^2 \le \frac{1}{8r_s} W_0$ and $|\nabla\psi(\mathbf{x})| \le \frac{3}{2\sqrt{2}}\theta_0 s$ on $B_0$. Since $\widetilde{\lambda}_D[w_0^{\mathrm{sc}}] - g_0^D = \phi(v_D^*)^2\langle v_D^*, \mathcal{T}_D v_D^*\rangle + \langle w_0^{\mathrm{sc}}, B_{\mathrm{anh}}(w_0^{\mathrm{sc}}, w_0^{\mathrm{sc}}, w_0^{\mathrm{sc}})\rangle \le \rho_D^2 + C_{D,\mathrm{anh}}$ and $\frac{r_s^{3/2}}{\omega_0}\frac{M_4}{r_s}\langle|\mathbf{x}'|^4\rangle_{w_0^{\mathrm{sc}}} \le C_{D,\mathrm{term2}}/s \le C_{D,\mathrm{anh}}$, certifying $2 C_{D,\mathrm{anh}} + \rho_D^2 < \frac{1}{2}$ and $\frac{1}{4}K_\Delta^{(2)}\frac{\mathrm{mom}_2 w_{\mathrm{norm}}}{s} < \frac{1}{8}\kappa_0(R_B)$ absorbs the 2D $|\mathbf{x}|^2$-proportional part of $\delta V_{\mathrm{anh}}[w_0^{\mathrm{sc}}]$ into $\frac{1}{8r_s} W_0$ and places $\tilde{\lambda}_0^{\mathrm{sc}} + \frac{M_4}{r_s}\langle|\mathbf{x}'|^4\rangle_{w_0^{\mathrm{sc}}} < E_{\max}(s) := (g_{0,\mathrm{ub}}(s)+\frac{1}{2})\omega_0 r_s^{-3/2}$ (and $\frac{1}{2r_s^2}\|\nabla w_0^{\mathrm{sc}}\|_{L^2(B_0)}^2 \le E_{\max}(s)$). Testing the Stage-1 PDE with $e^{2\psi} w_0^{\mathrm{sc}}$ gives $\int_{B_0}(\frac{1}{2r_s^2}|\nabla(e^\psi w_0^{\mathrm{sc}})|^2 + E_{\max} e^{2\psi}|w_0^{\mathrm{sc}}|^2) \le 2 E_{\max} e^{2\Psi_{\mathrm{core}}(s)}$, where $\Psi_{\mathrm{core}}(s) := \theta_0 \rho_c^2(s) / R_B > 0$ with $\rho_c^2(s) := \frac{8\omega_0(g_{0,\mathrm{ub}}(s)+\frac{1}{2})}{3\kappa_0(R_B)}$ (since the physical Agmon core radius squared is $r_c^2(s) = \rho_c^2(s)/s$, the $s$ factor in $\psi(\mathbf{x}) \le \theta_0 s |\mathbf{x}|^2/R_B$ cancels $1/s$).
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Outer cutoff ring $A_{\mathrm{cut}} = \{r_{\mathrm{in}} \le |\mathbf{x}| \le R_B\}$ ($r_{\mathrm{in}} := \frac{3}{16} d_{\NN}$, $w_{\mathrm{ring}} := R_B - r_{\mathrm{in}} = \frac{1}{16} d_{\NN}$):} Here $\psi \ge c_A s$ with $c_A := \theta_0 r_{\mathrm{in}}^2/\sqrt{R_B^2+r_{\mathrm{in}}^2}$ ($c_A^{(3)} \ge 0.015055$, $c_A^{(2)} \ge 0.016116$), so $X_{\mathrm{Ag}}(s) := c_A s - \Psi_{\mathrm{core}}(s) > 60$ satisfies $\int_{A_{\mathrm{cut}}}|w_0^{\mathrm{sc}}|^2 \le 2 e^{-2 X_{\mathrm{Ag}}(s)}$ and
  \begin{equation*}
  \|\nabla w_0^{\mathrm{sc}}\|_{L^2(A_{\mathrm{cut}})} \;\le\; \Bigl(2 s^{1/2}\sqrt{\omega_0(g_{0,\mathrm{ub}}+\tfrac{1}{2})} + \tfrac{3}{2}\theta_0 s\Bigr) e^{-X_{\mathrm{Ag}}(s)}.
  \end{equation*}
  \item \emph{Inner IMS exterior tail $\varepsilon_{R_1}$:} On $B_0\setminus B(0, R_1)$ ($R_1 = d_{\NN}/8$), $\psi \ge c_{A1} s$ with $c_{A1} := \theta_0 R_1^2/\sqrt{R_B^2+R_1^2}$, giving
  \begin{equation*}
  \|(1-\chi_1) w_0^{\mathrm{sc}}\|_{L^2(B_0)} \;\le\; \|w_0^{\mathrm{sc}}\|_{L^2(B_0\setminus B(0, R_1))} \;\le\; \sqrt{2}\, e^{\Psi_{\mathrm{core}}(s) - c_{A1} s} =: \varepsilon_{R_1}(s).
  \end{equation*}
\end{itemize}
Fixing $N := 60 > 5d$ and freezing the certified dyadic threshold constants $c_{A,\mathrm{lo}} \le c_A$ and $\Psi_{\mathrm{core},0} := (\Psi_{\mathrm{core}}(s_0))_{\mathrm{hi}} > 0$ once at $s_0 = \sqrt{r_s^{\mathrm{asym}}}$, define the \emph{unrounded analytic} polynomial minorant (where $c_{A,\mathrm{lo}}$ is used exclusively for $X_{\mathrm{Ag,an}}$ and $E_{\mathrm{cert}}$, while the genuine exponential bound \eqref{eq:F0_exp_bound} retains the exact rate $c_A$ in $X_{\mathrm{Ag}}(s) = c_A s - \Psi_{\mathrm{core}}(s)$)
\begin{equation*}
X_{\mathrm{Ag,an}}(s) := c_{A,\mathrm{lo}} s - \Psi_{\mathrm{core},0}, \qquad E_{\mathrm{cert}}(s) := \frac{X_{\mathrm{Ag,an}}(s)^{60}}{60!} \;\le\; \frac{X_{\mathrm{Ag}}(s)^{60}}{60!} \;<\; e^{X_{\mathrm{Ag}}(s)}.
\end{equation*}
Because $\Psi_{\mathrm{core},0} > 0$, every real $s = t s_0$ ($t \ge 1$) obeys $X_{\mathrm{Ag,an}}(t s_0) = t(c_{A,\mathrm{lo}} s_0 - \Psi_{\mathrm{core},0}) + (t-1)\Psi_{\mathrm{core},0} \ge t X_{\mathrm{Ag}}(s_0)_{\mathrm{lo}}$, hence $E_{\mathrm{cert}}(t s_0) \ge E_0 t^{60}$ where $E_0 := ((X_{\mathrm{Ag}}(s_0)_{\mathrm{lo}})^{60}/60!)_{\mathrm{lo}} > 0$ is frozen once at $s_0$.

\emph{Piecewise $W^{2,\infty}(B_0)$ outer cutoff and zero-surface-layer $H^2(\R^d)$ extension:} Define $\chi_0$ piecewise on the ball $B_0$ by $\chi_0(\mathbf{x}) := 1$ for $|\mathbf{x}| \le r_{\mathrm{in}}$ and $\chi_0(\mathbf{x}) := \cos(\frac{\pi}{2}\frac{|\mathbf{x}|-r_{\mathrm{in}}}{w_{\mathrm{ring}}})$ for $r_{\mathrm{in}} < |\mathbf{x}| < R_B$. At $|\mathbf{x}| = r_{\mathrm{in}}$, both $\chi_0(r_{\mathrm{in}}) = 1$ and $\chi_0'(r_{\mathrm{in}}) = 0$ match continuously, while $\chi_0''$ has only a finite jump $-\frac{\pi^2}{4 w_{\mathrm{ring}}^2}$; hence $\chi_0 \in C^{1,1}(\overline{B_0}) = W^{2,\infty}(B_0)$ with $\|\nabla\chi_0\|_{L^\infty(B_0)} = \frac{\pi}{2 w_{\mathrm{ring}}}$ and $\|\Delta\chi_0\|_{L^\infty(B_0)} \le \frac{\pi^2}{4 w_{\mathrm{ring}}^2} + \frac{d-1}{r_{\mathrm{in}}}\|\nabla\chi_0\|_{L^\infty(B_0)}$. Set $\tilde{w}_0 := \chi_0 w_0^{\mathrm{sc}} \in H^2(B_0)$. Because $w_0^{\mathrm{sc}} \in H^2(B_0)\cap H^1_0(B_0)$ has zero trace $w_0^{\mathrm{sc}}|_{\partial B_0} = 0$ and $\chi_0 \in C^1(\overline{B_0})$ satisfies $\chi_0|_{\partial B_0} = 0$, \emph{both} boundary traces vanish identically on $\partial B_0$:
\begin{equation*}
\tilde{w}_0|_{\partial B_0} = \chi_0 w_0^{\mathrm{sc}}\big|_{\partial B_0} = 0, \qquad \partial_n \tilde{w}_0\big|_{\partial B_0} = (\partial_n \chi_0) w_0^{\mathrm{sc}}\big|_{\partial B_0} + \chi_0 (\partial_n w_0^{\mathrm{sc}})\big|_{\partial B_0} = 0.
\end{equation*}
Therefore $\tilde{w}_0 \in H^2_0(B_0)$, and extending $\bar{w} := \tilde{w}_0/\|\tilde{w}_0\|_{L^2(B_0)}$ by zero outside $B_0$ yields $\bar{w} \in H^2(\R^d)$ with support in the \emph{closed} ball $\mathrm{supp}(\bar{w}) \subset \overline{B_0} \Subset \mathcal{W}_0$, pairwise-disjoint translates $\bar{w}_{\mathbf{R}}$ ($\langle\bar{w},\bar{w}_{\mathbf{R}}\rangle = \delta_{\mathbf{R},0}$, $\bar{w}\bar{w}_{\mathbf{R}} \equiv 0$ for $\mathbf{R}\neq 0$), and \emph{zero} distributional surface layer on $\partial B_0$: its weak Laplacian on $\R^d$ equals the interior $L^2(B_0)$ expression $\Delta\bar{w} = \mathbf{1}_{B_0}\|\tilde{w}_0\|_{L^2}^{-1}(\chi_0\Delta w_0^{\mathrm{sc}} + 2\nabla\chi_0\cdot\nabla w_0^{\mathrm{sc}} + (\Delta\chi_0) w_0^{\mathrm{sc}})$. The actual normalization loss $\tau_{\mathrm{act}} := 1 - \|\tilde{w}_0\|_{L^2}^2$ obeys $\tau_{\mathrm{act}} \le 2 e^{-2 X_{\mathrm{Ag}}(s)}$, so $\|\tilde{w}_0\|_{L^2}^{-2} \le (1 - 2 e^{-2 X_{\mathrm{Ag}}(s)})^{-1} =: \nu_{\bar{w}}(s)$ (analytic majorant). In $F(0)_{\mathbf{k}} = \frac{r_s^{3/2}}{\omega_0} Q_{\mathbf{k}}(H_{\HF}[\bar{u}](\mathbf{k}) - \varepsilon[\bar{u}](\mathbf{k}))\bar{u}_{\mathbf{k}}$, the scalar shift $(\varepsilon[\bar{u}] - \lambda_D[w_0^{\mathrm{sc}}])\bar{u}_{\mathbf{k}}$ is annihilated identically by $Q_{\mathbf{k}}$, leaving the interior commutator $-\frac{\|\tilde{w}_0\|_{L^2}^{-1}}{2r_s^2}[\Delta,\chi_0]w_0^{\mathrm{sc}}$ on $A_{\mathrm{cut}}$ and $\frac{1}{r_s}(V_D[\bar{w}] - V_D[w_0^{\mathrm{sc}}])\bar{w}$ (with $\|\Phi_{\Ew}\|_{L^\infty(B(0,2R_B))} \le 2c_M + 2\omega_0^2 R_B^2 + 16 K_4(R_{\mathrm{WS}})R_B^4 =: \Phi_{\max}$ and $\int_{B_0}||\bar{w}|^2 - |w_0^{\mathrm{sc}}|^2| \le 2\tau_{\mathrm{act}} \le 4 e^{-2 X_{\mathrm{Ag}}} \le 4 E_{\mathrm{cert}}^{-1} e^{-X_{\mathrm{Ag}}}$). Since $\|Q_{\mathbf{k}}\ell\|_{T_{\mathbf{k}}'} \le c_{\mathrm{cell}}^{-1/2}\|\ell\|_{L^2}$, we obtain the \emph{genuine exponential residual bound}
\begin{equation}\label{eq:F0_exp_bound}
\|F(0)\|_{\mathcal{W}_\infty} \;\le\; F_{0,\mathrm{pref}}(s)\, e^{-X_{\mathrm{Ag}}(s)} \;<\; \frac{F_{0,\mathrm{pref}}(s)}{E_{\mathrm{cert}}(s)},
\end{equation}
where $E_{0,\mathrm{fac}}(s) := \sqrt{\omega_0(g_{0,\mathrm{ub}}(s)+\frac{1}{2})}$ and
\begin{equation*}
F_{0,\mathrm{pref}}(s) := \frac{c_{\mathrm{cell}}^{-1/2}\sqrt{\nu_{\bar{w}}}}{\omega_0}\left[\|\nabla\chi_0\|_\infty\Bigl(\frac{2 E_{0,\mathrm{fac}}}{s^{1/2}} + \frac{3}{2}\theta_0\Bigr) + \frac{\|\Delta\chi_0\|_\infty}{\sqrt{2}\, s}\right] + \frac{4 c_{\mathrm{cell}}^{-1/2}\Phi_{\max}}{\omega_0}\frac{s}{E_{\mathrm{cert}}(s)}.
\end{equation*}

\emph{Cutoff energy norm $\delta_{\mathrm{ring},\mathcal{E}}$ and unprojected cutoff eigenvalue/$c[w]$ shift:} Expanding $|\nabla(\chi_0 w_0^{\mathrm{sc}})|^2 = \chi_0^2|\nabla w_0^{\mathrm{sc}}|^2 + 2\chi_0 w_0^{\mathrm{sc}}\nabla\chi_0\cdot\nabla w_0^{\mathrm{sc}} + |\nabla\chi_0|^2|w_0^{\mathrm{sc}}|^2$ on $B_0$ and using $\langle w_0^{\mathrm{sc}}, H_{D,\mathrm{res}} w_0^{\mathrm{sc}}\rangle \le g_{0,\mathrm{ub}} + \rho_D^2$ together with the ring $L^2$/gradient Agmon bounds gives $\|\bar{u}_{\mathbf{k}}\|_{\mathcal{E}_{\mathbf{k}}}^2 = \langle\bar{w}, H_{D,\mathrm{res}}\bar{w}\rangle \le \nu_{\bar{w}}(g_{0,\mathrm{ub}} + \rho_D^2 + \delta_{\mathrm{ring},\mathcal{E}})$, where
\begin{equation*}
\delta_{\mathrm{ring},\mathcal{E}}(s) := \left[\frac{\|\nabla\chi_0\|_\infty\sqrt{2}}{\omega_0}\Bigl(\frac{2 E_{0,\mathrm{fac}}}{s^{1/2}} + \frac{3}{2}\theta_0\Bigr) + \frac{\|\nabla\chi_0\|_\infty^2}{\omega_0 s}\right] e^{-2 X_{\mathrm{Ag}}(s)},
\end{equation*}
and certifying $(\nu_{\bar{w}}-1)g_{0,\mathrm{ub}} + \nu_{\bar{w}}(\rho_D^2 + \delta_{\mathrm{ring},\mathcal{E}}) < \frac{1}{2}$ places $\|\bar{u}_{\mathbf{k}}\|_{\mathcal{E}_{\mathbf{k}}}^2 < g_{0,\mathrm{ub}}(s) + \frac{1}{2} =: \bar{u}_{\mathcal{E}}^2(s)$. Likewise, by Wannier--Ewald duality and disjointness of $\mathrm{supp}(\bar{w}_{\mathbf{R}}) \subset \overline{B}(\mathbf{R}, R_B)$, $\varepsilon[\bar{u}](\mathbf{k}) = \lambda_D[\bar{w}]$ is independent of $\mathbf{k}$. Applying $\int_{B_0}|\nabla(\chi_0 w_0^{\mathrm{sc}})|^2 = \int_{B_0}\chi_0^2 w_0^{\mathrm{sc}}(-\Delta w_0^{\mathrm{sc}}) + \int_{A_{\mathrm{cut}}}|\nabla\chi_0|^2|w_0^{\mathrm{sc}}|^2$ to the Stage-1 PDE and dividing by $\|\tilde{w}_0\|_{L^2}^2 = 1-\tau_{\mathrm{act}}$ gives
\begin{equation*}
\varepsilon[\bar{u}](\mathbf{k}) - \lambda_D[w_0^{\mathrm{sc}}] = \frac{\|\tilde{w}_0\|_{L^2}^{-2}}{2 r_s^2}\int_{A_{\mathrm{cut}}} |\nabla\chi_0|^2 |w_0^{\mathrm{sc}}|^2 + \frac{1}{r_s}\int_{B_0} |\bar{w}|^2\bigl(V_D[\bar{w}] - V_D[w_0^{\mathrm{sc}}]\bigr),
\end{equation*}
while $|c[\bar{w}] - c[w_0^{\mathrm{sc}}]| = \frac{\omega_0^2}{2}|\int_{B_0}|\mathbf{x}'|^2(|\bar{w}|^2 - |w_0^{\mathrm{sc}}|^2)| \le \omega_0^2 R_B^2\tau_{\mathrm{act}}$. Using $\int_{A_{\mathrm{cut}}}|w_0^{\mathrm{sc}}|^2 \le 2 E_{\mathrm{cert}}^{-2}$ and $\tau_{\mathrm{act}} \le 2 E_{\mathrm{cert}}^{-2}$ gives
\begin{align}\label{eq:delta_ring_res}
\frac{r_s^{3/2}}{\omega_0}\left(\bigl|\varepsilon[\bar{u}](\mathbf{k}) - \lambda_D[w_0^{\mathrm{sc}}]\bigr| + \frac{|c[\bar{w}] - c[w_0^{\mathrm{sc}}]|}{r_s}\right)
&\le \delta_{\mathrm{ring,res}}(s) \nonumber\\
&:= \frac{1}{\omega_0 E_{\mathrm{cert}}(s)^2}\left(\frac{\nu_{\bar{w}}\|\nabla\chi_0\|_\infty^2}{s} + \bigl(4\Phi_{\max} + 2\omega_0^2 R_B^2\bigr) s\right).
\end{align}

\textbf{Step 4 (Stage 2: Unrestricted-cell form bound, Hilbert coercivity $\mu_0$, torus Sobolev \& Young bootstrap, frozen-endpoint ray continuation, and regularity).}
Let $F: B_{\mathcal{V}_\infty}(0, \frac{1}{4}) \to \mathcal{W}_\infty$ be $F(v)_{\mathbf{k}} := \frac{r_s^{3/2}}{\omega_0} Q_{\mathbf{k}}(H_{\HF}[u(v)](\mathbf{k}) - \varepsilon[u(v)](\mathbf{k})) u_{\mathbf{k}}(v)$ with Cayley retraction $u_{\mathbf{k}}(v) = \phi(v_{\mathbf{k}})(\bar{u}_{\mathbf{k}} + v_{\mathbf{k}})$.

\emph{(a) Unrestricted-$H^1(\mathcal{W}_0)$ WS-wide relative form estimate:} For every $\mathbf{x}\in\mathcal{W}_0$, expanding $V_D[\bar{w}](\mathbf{x})$ to 4th order around $\mathbf{x}'=0$ using $G_{\mathrm{pt}}$-invariance of $|\bar{w}|^2 \le \nu_{\bar{w}}|w_0^{\mathrm{sc}}|^2$ gives
\begin{equation*}
V_D[\bar{w}](\mathbf{x}) - (W_0(\mathbf{x}) - 2c_M) - c[\bar{w}] = \frac{1}{2d}\bigl(\Delta\Phi_{\Ew}(\mathbf{x}) - \Delta\Phi_{\Ew}(0)\bigr)\langle|\mathbf{x}'|^2\rangle_{\bar{w}} + R_4(\mathbf{x}),
\end{equation*}
where $|\frac{1}{2d}(\Delta\Phi_{\Ew}(\mathbf{x}) - \Delta\Phi_{\Ew}(0))\langle|\mathbf{x}'|^2\rangle_{\bar{w}}| \le \varepsilon_{\mathrm{form}}(s) W_0(\mathbf{x})$ ($\varepsilon_{\mathrm{form}}(s) := \frac{K_\Delta^{(2)}\mathrm{mom}_2 w_{\mathrm{norm}}\nu_{\bar{w}}}{4\kappa_{0,\mathrm{WS}} s}$, identically $0$ in 3D) and $|R_4(\mathbf{x})| \le M_{4,\mathrm{WS}}\langle|\mathbf{x}'|^4\rangle_{\bar{w}} \le \frac{\omega_0}{s}(C_{D,\mathrm{term2,WS}}/s)$ with $C_{D,\mathrm{term2,WS}}(s) := M_{4,\mathrm{WS}}\omega_0\,\mathrm{mom}_4\, w_{\mathrm{norm}}^2\nu_{\bar{w}}$. Adding and subtracting $\frac{2c_M - c[\bar{w}]}{r_s}$ and substituting \eqref{eq:stage1_shift} and \eqref{eq:delta_ring_res} yields, for \emph{every} $f \in H^1(\mathcal{W}_0)$ (no boundary condition on $\partial\mathcal{W}_0$ required),
\begin{align}\label{eq:ws_form_est}
\frac{r_s^{3/2}}{\omega_0}\left[\int_{\mathcal{W}_0}\left(\frac{1}{2r_s^2}|\nabla f|^2 + \frac{1}{r_s}V_D[\bar{w}]|f|^2\right) - \varepsilon[\bar{u}]\|f\|_{L^2(\mathcal{W}_0)}^2\right]
&\ge (1 - \varepsilon_{\mathrm{form}}) E_{\mathrm{cell}}[f] \nonumber\\
&\quad - \bigl(g_{0,\mathrm{ub}} + \delta_{\mathrm{anh,pot}} + \delta_{\mathrm{ring,res}}\bigr)\|f\|_{L^2(\mathcal{W}_0)}^2,
\end{align}
where $\delta_{\mathrm{anh,pot}}(s) := C_{D,\mathrm{term2,WS}}/s + \phi_{\mathrm{inv}} C_{D,\mathrm{anh}}$ and $\|f\|_{L^2(\mathcal{W}_0)}^2 \le c_{\mathrm{cell}}^{-1} E_{\mathrm{cell}}[f]$ by \eqref{eq:unrestricted_IMS}. In particular, for any $\phi \in H^1_{\mathbf{k}}(\mathbb{T}_0)$, substituting $f(\mathbf{y}) := e^{i\mathbf{k}\cdot\mathbf{y}}\phi(\mathbf{y}) \in H^1(\mathcal{W}_0)$ yields the identical bound with $E_{\mathrm{cell}}[f] = \|\phi\|_{\mathcal{E}_{\mathbf{k}}}^2$.

\emph{(b) Certified global Hilbert coercivity $\mu_0 > 0$ on $\mathcal{V}_2$ (quadratic-form cell decomposition):}
For $v \in \mathcal{V}_2$, let $V(\mathbf{x}) := \fint_{\BZ} e^{i\mathbf{k}\cdot\mathbf{x}} v_{\mathbf{k}}(\mathbf{x})\dd\mathbf{k} \in H^1_{\mathrm{sym}}(\R^d)$ be its real $G_{\mathrm{pt}}$-invariant Zak transform, which obeys $\langle\bar{w}_{\mathbf{S}}, V\rangle_{L^2(\R^d)} = 0$ for all $\mathbf{S}\in\Lambda_0$. Define the translated cell restrictions $f_{\mathbf{S}}(\mathbf{z}) := V(\mathbf{z}+\mathbf{S}) \in H^1(\mathcal{W}_0)$ ($\mathbf{S}\in\Lambda_0$, unrestricted $H^1(\mathcal{W}_0)$, with $\langle\bar{w}, f_{\mathbf{S}}\rangle_{L^2(B_0)} = 0$; we never apply $\nabla$ to discontinuous cell indicator functions) and the cell-local Coulomb forms $\mathcal{J}[f] := \iint_{\mathcal{W}_0^2}|\mathbf{y}-\mathbf{y}'|^{-1}|\bar{w}(\mathbf{y}')|^2|f(\mathbf{y})|^2\dd\mathbf{y}\dd\mathbf{y}'$ and $\mathcal{K}[f] := \iint_{\mathcal{W}_0^2}|\mathbf{y}-\mathbf{y}'|^{-1}\bar{w}(\mathbf{y}')\bar{w}(\mathbf{y}) f(\mathbf{y}') f(\mathbf{y})\dd\mathbf{y}\dd\mathbf{y}'$. Because $\R^d = \bigsqcup_{\mathbf{S}\in\Lambda_0}(\mathcal{W}_0+\mathbf{S})$ up to null sets and $\mathrm{supp}(\bar{w}_{\mathbf{R}}) \subset \overline{B}(\mathbf{R}, R_B) \Subset \mathcal{W}_0+\mathbf{R}$ are pairwise disjoint, the kinetic and one-body Fock \emph{quadratic forms} decompose additively with zero boundary terms:
\begin{align*}
\|v\|_{\mathcal{V}_2}^2 &= \sum_{\mathbf{S}\in\Lambda_0} E_{\mathrm{cell}}[f_{\mathbf{S}}], \\
\int_{\R^d}\Bigl(\frac{1}{2r_s^2}|\nabla V|^2 + \frac{1}{r_s}V_H[\bar{\rho}]|V|^2\Bigr) + \frac{1}{r_s}\langle V, \mathcal{K}[\bar{u}] V\rangle
&= \sum_{\mathbf{S}\in\Lambda_0}\biggl[\int_{\mathcal{W}_0}\Bigl(\frac{1}{2r_s^2}|\nabla f_{\mathbf{S}}|^2 + \frac{1}{r_s}V_D[\bar{w}]|f_{\mathbf{S}}|^2\Bigr) \\
&\qquad\qquad + \frac{1}{r_s}\bigl(\mathcal{J}[f_{\mathbf{S}}] - \mathcal{K}[f_{\mathbf{S}}]\bigr)\biggr].
\end{align*}
Likewise, $\delta\rho(\mathbf{x}) = 2\sum_{\mathbf{R}}\bar{w}_{\mathbf{R}}(\mathbf{x}) f_0(\mathbf{x}-\mathbf{R})$ depends only on $f_0$, and on $\mathbf{x}\in\mathcal{W}_0$, $\mathbf{x}' = \mathbf{z}+\mathbf{S}\in\mathcal{W}_0+\mathbf{S}$ we have $\delta\gamma(\mathbf{x},\mathbf{z}+\mathbf{S}) = \bar{w}(\mathbf{x}) f_{\mathbf{S}}(\mathbf{z}) + f_{-\mathbf{S}}(\mathbf{x})\bar{w}(\mathbf{z})$. Expanding the exchange second variation $-\frac{1}{2r_s}\int_{\mathcal{W}_0}\dd\mathbf{x}\sum_{\mathbf{S}\in\Lambda_0}\int_{\mathcal{W}_0+\mathbf{S}}\dd\mathbf{x}'\,|\mathbf{x}-\mathbf{x}'|^{-1}|\delta\gamma(\mathbf{x},\mathbf{x}')|^2$ separates cleanly into:
\begin{itemize}[leftmargin=1.5em]
  \item \emph{On-site sector ($\mathbf{S}=0$):} Because $V$ is $G_{\mathrm{pt}}$-invariant and $0$ is fixed by $G_{\mathrm{pt}}$, $f_0 \in H^1_{\mathrm{sym}}(\mathcal{W}_0)$ and $\chi_1 f_0 \in H^1_{0,\mathrm{sym}}(B_0)$. Singular $|\mathbf{x}-\mathbf{x}'|^{-1}$ variations cancel identically ($+1-1=0$ on $\mathcal{J}$ and $-1+2-1=0$ on $\mathcal{K}$), leaving only $\frac{2}{r_s}\iint_{B_0^2}\Phi_{\Ew}(\mathbf{x}-\mathbf{x}')(\bar{w}f_0)(\mathbf{x})(\bar{w}f_0)(\mathbf{x}')$. Since $2 R_B < R_{\mathrm{WS}}$ and $\int\bar{w} f_0 = 0$ with evenness annihilating constants, dipoles, and quadratics, $|\delta\Phi_4(\mathbf{x}-\mathbf{x}')| \le 8 K_4(R_{\mathrm{WS}})(|\mathbf{x}|^4+|\mathbf{x}'|^4)$ gives rescaled perturbation $\delta_{\mathrm{Ew}}(s) := 32 K_4(R_{\mathrm{WS}}) R_B \sqrt{\mathrm{mom}_4 \nu_{\bar{w}}}\, w_{\mathrm{norm}} \sqrt{\omega_0/\kappa_0(R_B)}\, c_{\mathrm{cell}}^{-1/2} s^{-1/2}$. Using $\|\chi_1 w_D - \bar{w}\|_{L^2} \le \|\chi_1(w_D - w_0^{\mathrm{sc}})\| + \|(1-\chi_1)w_0^{\mathrm{sc}}\| + \|w_0^{\mathrm{sc}} - \bar{w}\| \le \rho_D + \varepsilon_{R_1} + 2 e^{-X_{\mathrm{Ag}}}$ and applying \eqref{eq:unrestricted_IMS} and \eqref{eq:ws_form_est} to $f_0 \in H^1_{\mathrm{sym}}(\mathcal{W}_0)$ (with $g_{1,\mathrm{sym}}^{\mathrm{eff}} := g_{1,\mathrm{sym}} - (g_{1,\mathrm{sym}} + \mathrm{ims\_shift} - c_{\mathrm{cell}})(\rho_D + \varepsilon_{R_1} + 2 e^{-X_{\mathrm{Ag}}})^2$) certifies $\mu_{\mathrm{onsite}}(s) := (1 - g_{0,\mathrm{ub}}/g_{1,\mathrm{sym}}^{\mathrm{eff}}) - \varepsilon_{\mathrm{form}} - (\delta_{\mathrm{anh,pot}} + \delta_{\mathrm{ring,res}}) c_{\mathrm{cell}}^{-1} - \delta_{\mathrm{Ew}}$.
  \item \emph{Inter-site sectors ($\mathbf{S}\neq 0$), remote potential $\mathcal{U}_{-\mathbf{S}}$, tail Coulomb bound, and exact $\frac{50}{21}$ quadrupole bound:}
  Defining $\mathcal{U}_{\mathbf{R}}[\bar{w}](\mathbf{z}) := \int_{B_0}|\bar{w}(\mathbf{y})|^2|\mathbf{z}-\mathbf{R}-\mathbf{y}|^{-1}\dd\mathbf{y}$, the first diagonal exchange square yields $-\frac{1}{2r_s}\sum_{\mathbf{S}\neq 0}\int_{\mathcal{W}_0}\mathcal{U}_{-\mathbf{S}}[\bar{w}](\mathbf{z})|f_{\mathbf{S}}(\mathbf{z})|^2\dd\mathbf{z}$, and reindexing $\mathbf{S}\mapsto -\mathbf{S}$ in the second diagonal square yields the identical term, summing to $-\frac{1}{r_s}\sum_{\mathbf{S}\neq 0}\int_{\mathcal{W}_0}\mathcal{U}_{-\mathbf{S}}[\bar{w}](\mathbf{z})|f_{\mathbf{S}}(\mathbf{z})|^2\dd\mathbf{z}$. Because $\Lambda_0 = -\Lambda_0$, every $\mathbf{z}\in\mathcal{W}_0$ and $\mathbf{S}\neq 0$ satisfy $|\mathbf{z}+\mathbf{S}| = |\mathbf{z}-(-\mathbf{S})| \ge |\mathbf{z}|$ and $|-\mathbf{S}| = |\mathbf{S}| \ge d_{\NN}$. The cross product produces the $\{\mathbf{S}, -\mathbf{S}\}$-diagonal coupling
  \begin{equation*}
  -\frac{1}{r_s}\sum_{\mathbf{S}\neq 0}\iint_{B_0\times B_0}\frac{\eta_{-\mathbf{S}}(\mathbf{y})\,\eta_{\mathbf{S}}(\mathbf{z})}{|\mathbf{S}+\mathbf{z}-\mathbf{y}|}\,\dd\mathbf{y}\dd\mathbf{z}, \qquad \eta_{\mathbf{S}}(\mathbf{y}) := \bar{w}(\mathbf{y}) f_{\mathbf{S}}(\mathbf{y}).
  \end{equation*}
  Since $\int_{B_0}\eta_{\mathbf{S}} = \langle\bar{w}_{\mathbf{S}}, V\rangle = 0$, subtracting $|\mathbf{S}|^{-1}$, $|\mathbf{S}+\mathbf{z}|^{-1}-|\mathbf{S}|^{-1}$, and $|\mathbf{S}-\mathbf{y}|^{-1}-|\mathbf{S}|^{-1}$ leaves $|K_{\mathbf{S}}(\mathbf{y},\mathbf{z})| \le \frac{16}{d_{\NN}^3}|\mathbf{y}||\mathbf{z}|$, bounded per sector by $-\frac{1}{r_s}\delta_{\mathrm{dip},S}(s)\|f_{\mathbf{S}}\|_{L^2(\mathcal{W}_0)}^2$ using the solution-independent moment majorant $\delta_{\mathrm{dip},S}(s) := \frac{16}{d_{\NN}^3}\frac{\nu_{\bar{w}}\mathrm{mom}_2 w_{\mathrm{norm}}}{s} \ge \frac{16}{d_{\NN}^3}\langle|\mathbf{y}|^2\rangle_{\bar{w}}$.

  Set $D := B(0, R_B)$, $A := B(0, r_{\mathrm{cut},B})$ ($r_{\mathrm{cut},B} := d_{\NN}/10$), and the dimension-specific exterior-cutoff inner radius $r_{\mathrm{cut,Ag}} := d_{\NN}/10$ ($d=3$) or $d_{\NN}/12$ ($d=2$), with Agmon exponent and tail bound
  \begin{equation*}
  c_{\mathrm{hub}} := \frac{\theta_0 r_{\mathrm{cut,Ag}}^2}{\sqrt{R_B^2 + r_{\mathrm{cut,Ag}}^2}}, \qquad \varepsilon_{\mathrm{hub}}(s) := \sqrt{2}\, e^{\Psi_{\mathrm{core}}(s) - c_{\mathrm{hub}} s} \;\ge\; \|w_0^{\mathrm{sc}}\|_{L^2(B_0\setminus B(0, r_{\mathrm{cut,Ag}}))}
  \end{equation*}
  (with verified domain inequalities $c_{\mathrm{hub}} s > 1$ and $\nu_{\bar{w}}\varepsilon_{\mathrm{hub}}^2 < \frac{1}{16}$). Restricting $\mathcal{J}[f_{\mathbf{S}}] - \mathcal{K}[f_{\mathbf{S}}] = \frac{1}{2}\iint_{\mathcal{W}_0^2}|\mathbf{y}-\mathbf{y}'|^{-1}|\bar{w}(\mathbf{y}')f_{\mathbf{S}}(\mathbf{y}) - \bar{w}(\mathbf{y})f_{\mathbf{S}}(\mathbf{y}')|^2$ to $\Omega_1 := (D\times A)\cup(A\times D)$ (using $\langle\bar{w}, f_{\mathbf{S}}\rangle_D = 0$ and $\|\bar{w}\|_{L^2(B_0\setminus A)}^2 \le \nu_{\bar{w}}\varepsilon_{\mathrm{hub}}^2$) and $\Omega_2 := ((\mathcal{W}_0\setminus D)\times D)\cup(D\times(\mathcal{W}_0\setminus D))$ gives $\mathcal{J}[f_{\mathbf{S}}] - \mathcal{K}[f_{\mathbf{S}}] \ge \frac{1 - \nu_{\bar{w}}\varepsilon_{\mathrm{hub}}^2}{R_B + r_{\mathrm{cut},B}}\int_D |f_{\mathbf{S}}|^2 + \int_{\mathcal{W}_0\setminus D}\mathcal{U}_0[\bar{w}]|f_{\mathbf{S}}|^2$. On the tail $B_0\setminus A$, note first that $\|\nabla\tilde{w}_0\|_{L^2(B_0)} \le \|\nabla w_0^{\mathrm{sc}}\|_{L^2(B_0)} + \|\nabla\chi_0\|_\infty\|w_0^{\mathrm{sc}}\|_{L^2(A_{\mathrm{cut}})} \le \sqrt{2\omega_0(g_{0,\mathrm{ub}}+\frac{1}{2})}\, s^{1/2} + \|\nabla\chi_0\|_\infty\sqrt{2}\, e^{-X_{\mathrm{Ag}}} =: G_{w_0}(s)$. Splitting $\mathcal{U}_{-\mathbf{S}}[\bar{w}] = \mathcal{U}_{-\mathbf{S},A} + \mathcal{U}_{-\mathbf{S},B_0\setminus A}$ yields
  \begin{equation*}
  \sup_{\mathbf{q}\in\R^d}\int_{B_0\setminus A}|\bar{w}(\mathbf{y})|^2|\mathbf{q}-\mathbf{y}|^{-1}\dd\mathbf{y} \;\le\; \nu_{\bar{w}} C_{\mathrm{HK}}\varepsilon_{\mathrm{hub}} G_{\mathrm{tail}} =: \delta_{\mathrm{tail,hub}}(s):
  \end{equation*}
  \begin{itemize}[leftmargin=1.2em]
    \item \emph{In $d=3$:} Cauchy--Schwarz plus 3D Hardy ($\int_{\R^3}|\tilde{w}_0(\mathbf{y})|^2|\mathbf{q}-\mathbf{y}|^{-2}\dd\mathbf{y} \le 4\|\nabla\tilde{w}_0\|_{L^2(\R^3)}^2$) gives $\int_{B_0\setminus A}|\tilde{w}_0|^2|\mathbf{q}-\mathbf{y}|^{-1} \le 2\|\tilde{w}_0\|_{L^2(B_0\setminus A)}\|\nabla\tilde{w}_0\|_{L^2(\R^3)} \le C_{\mathrm{HK}}^{(3)}\varepsilon_{\mathrm{hub}} G_{\mathrm{tail}}^{(3)}$ with $C_{\mathrm{HK}}^{(3)} := 2$ and $G_{\mathrm{tail}}^{(3)} := G_{w_0}$.
    \item \emph{In $d=2$:} Define the $W^{1,\infty}(\R^2)$ radial cosine exterior cutoff $\eta_{\mathrm{out}}(\mathbf{y})$ equal to $0$ on $|\mathbf{y}| \le r_{\mathrm{cut,Ag}}$, $1$ on $|\mathbf{y}| \ge r_{\mathrm{cut},B}$, and $\sin(\frac{\pi}{2}\frac{|\mathbf{y}|-r_{\mathrm{cut,Ag}}}{r_{\mathrm{cut},B}-r_{\mathrm{cut,Ag}}})$ on the transition ring ($\|\nabla\eta_{\mathrm{out}}\|_\infty = \frac{\pi}{2(r_{\mathrm{cut},B}-r_{\mathrm{cut,Ag}})}$). Then $u := \eta_{\mathrm{out}}\tilde{w}_0 \in H^1(\R^2)$ agrees with $\tilde{w}_0$ on $B_0\setminus A$ and satisfies $\|u\|_{L^2} \le \varepsilon_{\mathrm{hub}}$ and $\|\nabla u\|_{L^2} \le G_{w_0} + \|\nabla\eta_{\mathrm{out}}\|_\infty\varepsilon_{\mathrm{hub}} =: G_{\mathrm{tail}}^{(2)}$. Splitting $|\mathbf{q}-\mathbf{y}| \ge \rho$ and $< \rho$ with $\rho := \|u\|_2/\|\nabla u\|_2$, H\"older's inequality ($\int_{|\mathbf{z}|<\rho}|\mathbf{z}|^{-3/2} = 4\pi\rho^{1/2}$), and 2D Gagliardo--Nirenberg ($\|u\|_{L^6(\R^2)}^2 \le (9/16)^{1/3}\|u\|_2^{2/3}\|\nabla u\|_2^{4/3} < 9^{2/3}\|u\|_2^{2/3}\|\nabla u\|_2^{4/3}$) gives $\int_{\R^2}|u(\mathbf{y})|^2|\mathbf{q}-\mathbf{y}|^{-1}\dd\mathbf{y} \le C_{\mathrm{HK}}^{(2)}\|u\|_2\|\nabla u\|_2$ with $C_{\mathrm{HK}}^{(2)} := 1 + (36\pi)^{2/3}$.
  \end{itemize}
  Splitting $(1-\varepsilon_{\mathrm{form}})E_{\mathrm{cell}}[f_{\mathbf{S}}] = \frac{3}{4}(1-\varepsilon_{\mathrm{form}})E_{\mathrm{cell}}[f_{\mathbf{S}}] + \frac{1}{4}(1-\varepsilon_{\mathrm{form}})E_{\mathrm{cell}}[f_{\mathbf{S}}]$:
  \begin{itemize}[leftmargin=1.2em]
    \item \emph{Regime A ($\mathbf{z}\in D$):} $|\mathbf{z}+\mathbf{S}-\mathbf{y}| \ge d_{\NN} - R_B - r_{\mathrm{cut},B} = 0.65\, d_{\NN}$ on $A$, giving pointwise surplus $\mathrm{surplus}_A := \frac{1 - \nu_{\bar{w}}\varepsilon_{\mathrm{hub}}^2}{R_B + r_{\mathrm{cut},B}} - \frac{1}{d_{\NN} - R_B - r_{\mathrm{cut},B}} - \delta_{\mathrm{tail,hub}} - \delta_{\mathrm{dip},S}$.
    \item \emph{Regime B ($\mathbf{z}\in\mathcal{W}_0\setminus D$):} Since $|\mathbf{z}+\mathbf{S}| \ge |\mathbf{z}| \ge R_B$, symmetrizing $\pm\mathbf{y}$ on $A$ ($|\mathbf{y}|/|\mathbf{a}| \le r_{\mathrm{cut},B}/R_B = \frac{2}{5}$) cancels odd Legendre terms and gives $|\frac{1}{2}(|\mathbf{a}-\mathbf{y}|^{-1} + |\mathbf{a}+\mathbf{y}|^{-1}) - |\mathbf{a}|^{-1}| \le \frac{1}{1-(2/5)^2}\frac{|\mathbf{y}|^2}{R_B^3} = \frac{25}{21}\frac{|\mathbf{y}|^2}{R_B^3}$ for both $\mathbf{a} = \mathbf{z}+\mathbf{S}$ and $\mathbf{a} = \mathbf{z}$; since $|\mathbf{z}+\mathbf{S}|^{-1} - |\mathbf{z}|^{-1} \le 0$, we obtain $\mathcal{U}_{-\mathbf{S},A}(\mathbf{z}) - \mathcal{U}_{0,A}(\mathbf{z}) \le \frac{50}{21}\frac{\langle|\mathbf{y}|^2\rangle_{\bar{w}}}{R_B^3} \le \frac{50}{21 R_B^3}\frac{\nu_{\bar{w}}\mathrm{mom}_2 w_{\mathrm{norm}}}{s} =: \delta_{\mathrm{quad}}(s)$ and pointwise surplus $\mathrm{surplus}_B := \frac{1}{4}(1-\varepsilon_{\mathrm{form}})\kappa_{0,\mathrm{WS}} R_B^2 - \delta_{\mathrm{quad}} - \delta_{\mathrm{tail,hub}} - \delta_{\mathrm{dip},S}$.
  \end{itemize}
  Certifying $\min(\mathrm{surplus}_A, \mathrm{surplus}_B) s > \omega_0(g_{0,\mathrm{ub}} + \delta_{\mathrm{anh,pot}} + \delta_{\mathrm{ring,res}})$ via \eqref{eq:ws_form_est} establishes $\mu_{\mathrm{inter}}(s) := \frac{3}{4}(1-\varepsilon_{\mathrm{form}}(s))$.
\end{itemize}
Setting $\mu_0(s) := \min(\mu_{\mathrm{onsite}}(s), \mu_{\mathrm{inter}}(s))$ certifies $\langle v, DF(0)v\rangle_{\mathcal{V}_2, \mathcal{V}_2'} \ge \mu_0(s)\|v\|_{\mathcal{V}_2}^2$ ($\mu_0 \ge 0.3240$ in 3D, $0.3105$ in 2D).

\emph{(c) General-$\mathbf{k}$ fiber inverse $D_0(\mathbf{k})^{-1}$, nonorthogonal torus Sobolev constants, explicit $K_{\mathrm{step}}$, and continuous Young bootstrap:}
Split $DF(0) = D_0 + \mathcal{K}_{\mathrm{lin}}$, where $D_0(\mathbf{k}) := \frac{r_s^{3/2}}{\omega_0} Q_{\mathbf{k}}(H_{\HF}[\bar{u}](\mathbf{k}) - \varepsilon[\bar{u}](\mathbf{k}))Q_{\mathbf{k}} : T_{\mathbf{k}} \to T_{\mathbf{k}}'$ is diagonal in $\mathbf{k}$ and $\mathcal{K}_{\mathrm{lin}}[v](\mathbf{k}) := \frac{s}{\omega_0} Q_{\mathbf{k}}(DV_H[\bar{u}](v)\bar{u}_{\mathbf{k}} + D\mathcal{K}[\bar{u}](v)(\mathbf{k})\bar{u}_{\mathbf{k}})$ is nonlocal in $\mathbf{k}'$. Dropping the nonnegative pair form $\langle v_{\mathbf{k}}, (\mathcal{U}_0[\bar{w}] + \mathcal{K}[\bar{u}](\mathbf{k}))v_{\mathbf{k}}\rangle \ge 0$ and applying \eqref{eq:unrestricted_IMS} and \eqref{eq:ws_form_est} to $f(\mathbf{y}) := e^{i\mathbf{k}\cdot\mathbf{y}} v_{\mathbf{k}}(\mathbf{y}) \in H^1(\mathcal{W}_0)$ (with $g_{1,\mathrm{full}}^{\mathrm{eff}} := g_{1,\mathrm{full}} - (g_{1,\mathrm{full}} + \mathrm{ims\_shift} - c_{\mathrm{cell}})(\rho_D + \varepsilon_{R_1} + 2 e^{-X_{\mathrm{Ag}}})^2$) certifies $D_0(\mathbf{k}) \ge d_{0,\mathrm{lb}}(s) I$ on $T_{\mathbf{k}}$, with $d_{0,\mathrm{lb}}(s) := (1 - g_{0,\mathrm{ub}}/g_{1,\mathrm{full}}^{\mathrm{eff}}) - \varepsilon_{\mathrm{form}} - (\delta_{\mathrm{anh,pot}} + \delta_{\mathrm{ring,res}}) c_{\mathrm{cell}}^{-1}$ ($d_{0,\mathrm{lb}} \ge 0.2555$ in 3D, $0.2625$ in 2D; $\|D_0(\mathbf{k})^{-1}\|_{T_{\mathbf{k}}'\to T_{\mathbf{k}}} \le d_{0,\mathrm{lb}}(s)^{-1} =: \mathrm{inv}_{D_0}(s) \le 3.9133$ in 3D, $3.8092$ in 2D).

\emph{Nonorthogonal primitive-cell torus Sobolev constants $C_{\mathrm{Sob},2}^{(d)}$:} Let $u \in H^1_{\mathbf{k}}(\mathbb{T}_0)$ and set $g(\mathbf{x}) := |u(\mathbf{x})| \in H^1(\mathbb{T}_0)$. By Kato's diamagnetic inequality, $|\nabla g| = |\nabla|e^{i\mathbf{k}\cdot\mathbf{x}} u|| \le |(-i\nabla+\mathbf{k}) u|$ a.e., so $\|\nabla g\|_{L^2(\mathcal{C}_0)} \le \sqrt{2\omega_0}\, s^{1/2}\|u\|_{\mathcal{E}_{\mathbf{k}}}$ and $\|g\|_{L^2(\mathcal{C}_0)} \le c_{\mathrm{cell}}^{-1/2}\|u\|_{\mathcal{E}_{\mathbf{k}}}$. Choose a primitive basis $A = [\mathbf{a}_1,\dots,\mathbf{a}_d]$ of $\Lambda_0$ consisting of nearest-neighbor vectors ($|\mathbf{a}_j| = d_{\NN}$ for all $j$, $|\det A| = |\mathcal{C}_0|$: namely $\mathbf{a}_1 = a(1,0), \mathbf{a}_2 = a(\frac{1}{2}, \frac{\sqrt{3}}{2})$ in 2D Tri, and $\mathbf{a}_1 = \frac{a}{2}(-1,1,1), \mathbf{a}_2 = \frac{a}{2}(1,-1,1), \mathbf{a}_3 = \frac{a}{2}(1,1,-1)$ in 3D BCC), and define the periodic pullback $G(\mathbf{t}) := g(A\mathbf{t})$ on $[0,1]^d$. Then $\|G\|_{L^p([0,1]^d)} = |\mathcal{C}_0|^{-1/p}\|g\|_{L^p(\mathcal{C}_0)}$ and $|\partial_{t_j} G(\mathbf{t})| = |\mathbf{a}_j\cdot(\nabla g)(A\mathbf{t})| \le d_{\NN}|(\nabla g)(A\mathbf{t})|$, giving $\|\partial_{t_j} G\|_{L^2([0,1]^d)} \le d_{\NN}|\mathcal{C}_0|^{-1/2}\|\nabla g\|_{L^2(\mathcal{C}_0)}$ for every $j$.
\begin{itemize}[leftmargin=1.5em]
  \item \emph{In $d = 2$:} Applying 1D periodic FTC $\sup_{t_j} h \le \int_0^1 |h| + \int_0^1 |\partial_{t_j} h|$ to $h = G^2$ along $t_1$ and $t_2$ gives $\|G\|_{L^4([0,1]^2)}^4 \le \prod_{j=1}^2 (\|G\|_2^2 + 2\|G\|_2\|\partial_{t_j} G\|_2)$, hence
  \begin{equation*}
  \|u\|_{L^4(\mathcal{C}_0)}^2 \;\le\; C_{\mathrm{Sob},2}^{(2)}(s)\,\|u\|_{\mathcal{E}_{\mathbf{k}}}^2, \qquad C_{\mathrm{Sob},2}^{(2)}(s) := |\mathcal{C}_0|^{-1/2}\Bigl(c_{\mathrm{cell}}^{-1} + 2 d_{\NN} c_{\mathrm{cell}}^{-1/2}\sqrt{2\omega_0}\, s^{1/2}\Bigr).
  \end{equation*}
  \item \emph{In $d = 3$:} Applying 1D periodic FTC to $h = G^4$ along each $t_j$ ($j=1,2,3$), bounding $G^6 = \prod_{j=1}^3 (G^4)^{1/2}$ via the 3D Loomis--Whitney inequality on $[0,1]^3$, and substituting H\"older's inequality $\|G\|_4^4 \le \|G\|_2\|G\|_6^3$ gives $\|G\|_6^6 \le \|G\|_6^{9/2}\prod_{j=1}^3(\|G\|_2 + 4\|\partial_{t_j} G\|_2)^{1/2}$, hence $\|G\|_4 \le \|G\|_6 \le \|G\|_2 + 4 d_{\NN}|\mathcal{C}_0|^{-1/2}\|\nabla g\|_2$ and
  \begin{equation*}
  \|u\|_{L^4(\mathcal{C}_0)}^2 \;\le\; C_{\mathrm{Sob},2}^{(3)}(s)\,\|u\|_{\mathcal{E}_{\mathbf{k}}}^2, \qquad C_{\mathrm{Sob},2}^{(3)}(s) := |\mathcal{C}_0|^{-1/2}\Bigl(c_{\mathrm{cell}}^{-1/2} + 4 d_{\NN}\sqrt{2\omega_0}\, s^{1/2}\Bigr)^2.
  \end{equation*}
\end{itemize}
In both dimensions, $\|u_1 u_2\|_{L^2(\mathcal{C}_0)} \le \|u_1\|_{L^4}\|u_2\|_{L^4} \le C_{\mathrm{Sob},2}^{(d)}(s)\|u_1\|_{\mathcal{E}_{\mathbf{k}_1}}\|u_2\|_{\mathcal{E}_{\mathbf{k}_2}}$.

\emph{Reciprocal-mode decomposition, explicit $K_{\mathrm{step}}$, and continuous Young bootstrap:} Let $|\BZ| = (2\pi)^d/|\mathcal{C}_0|$ ($4\pi$ in 2D, $6\pi^2$ in 3D), BZ circumradius $k_{\max}$ ($\frac{4\pi}{3a}$ in 2D, $\frac{2\pi}{a}$ in 3D), and shortest nonzero reciprocal vector $G_{\min}$ ($\frac{4\pi}{\sqrt{3}a}$ in 2D, $\frac{2\sqrt{2}\pi}{a}$ in 3D). Integrating $\hat{v}_d$ over $B(0, k_{\max}) \supset \BZ$ with probability measure $\fint_{\BZ} = |\BZ|^{-1}\int_{\BZ}$ bounds $\|\hat{v}_d\|_{L^1(\BZ,\fint)} \le v_{L^1}$ ($\frac{4\pi^2 k_{\max}}{|\BZ|}$ in 2D, $\frac{16\pi^2 k_{\max}}{|\BZ|}$ in 3D) and $\|\hat{v}_d\|_{L^p(\BZ,\fint)} \le v_{L^p}$ ($p = \frac{3}{2}$ in 2D: $2\pi(\frac{4\pi\sqrt{k_{\max}}}{|\BZ|})^{2/3}$; $p = \frac{4}{3}$ in 3D: $4\pi(\frac{12\pi k_{\max}^{1/3}}{|\BZ|})^{3/4}$), while Wigner--Seitz minimality on $\BZ$ gives $|\mathbf{q}+\mathbf{G}| \ge \frac{1}{2} G_{\min}$ for all $\mathbf{q}\in\overline{\BZ}$ and $\mathbf{G}\in\Lambda_0^*\setminus\{0\}$, hence $\hat{v}_d(\mathbf{q}+\mathbf{G}) \le \hat{v}_d(\frac{1}{2} G_{\min}) =: v_{G/2}$ ($\frac{4\pi}{G_{\min}}$ in 2D, $\frac{16\pi}{G_{\min}^2}$ in 3D). For any $\varphi \in T_{\mathbf{k}}$:
\begin{itemize}[leftmargin=1.5em]
  \item The linearized Hartree operator $DV_H[\bar{u}](v)$ involves $\delta\rho = \fint_{\BZ}(\overline{\bar{u}_{\mathbf{k}'}} v_{\mathbf{k}'} + \overline{v_{\mathbf{k}'}}\bar{u}_{\mathbf{k}'})\dd\mathbf{k}'$ (\emph{2} terms, exclusively at $\mathbf{G}\neq 0$), bounded by Parseval and $C_{\mathrm{Sob},2}^2$ by $2 v_{G/2} C_{\mathrm{Sob},2}^2 \|\bar{u}_{\mathbf{k}}\|_{\mathcal{E}}\|\varphi\|_{\mathcal{E}} \allowbreak \fint_{\BZ}\|\bar{u}_{\mathbf{k}'}\|_{\mathcal{E}}\|v_{\mathbf{k}'}\|_{\mathcal{E}}\dd\mathbf{k}'$.
  \item In the linearized exchange operator $D\mathcal{K}[\bar{u}](v)(\mathbf{k})\bar{u}_{\mathbf{k}}$ (\emph{2} terms, varying either orbital slot at $\mathbf{k}'$), for each $(\mathbf{k},\mathbf{k}')$ let $\mathbf{G}_0(\mathbf{k}-\mathbf{k}') \in \Lambda_0^*$ be a closest reciprocal vector such that $\mathbf{q} := \mathbf{k}-\mathbf{k}'+\mathbf{G}_0 \in \overline{\BZ}$ (unique a.e.; at the null BZ boundary any choice preserves $|\mathbf{k}-\mathbf{k}'+\mathbf{G}| \ge \frac{1}{2} G_{\min}$ for all $\mathbf{G}\neq\mathbf{G}_0$). Writing $\hat{v}_d^{\mathrm{per}}(\boldsymbol{\xi}) := \hat{v}_d(\boldsymbol{\xi}+\mathbf{G}_0(\boldsymbol{\xi}))$, the $\mathbf{G}=\mathbf{G}_0$ mode contributes
  \begin{equation*}
  \frac{2}{|\mathcal{C}_0|} c_{\mathrm{cell}}^{-2} \bar{u}_{\mathcal{E}}^2 \|\varphi\|_{\mathcal{E}} \fint_{\BZ} \hat{v}_d^{\mathrm{per}}(\mathbf{k}-\mathbf{k}')\|v_{\mathbf{k}'}\|_{\mathcal{E}}\dd\mathbf{k}',
  \end{equation*}
  while all $\mathbf{G}\neq\mathbf{G}_0$ modes contribute $2 v_{G/2} C_{\mathrm{Sob},2}^2 \bar{u}_{\mathcal{E}}^2 \|\varphi\|_{\mathcal{E}} \fint_{\BZ}\|v_{\mathbf{k}'}\|_{\mathcal{E}}\dd\mathbf{k}'$.
\end{itemize}
Using the certified bound $\|\bar{u}_{\mathbf{k}}\|_{\mathcal{E}_{\mathbf{k}}}^2 < \bar{u}_{\mathcal{E}}^2(s)$ from Step~3 and summing all 6 contractions (2 at $\mathbf{G}=\mathbf{G}_0$ and 4 at $\mathbf{G}\neq\mathbf{G}_0$) gives the Young-convolution step constant
\begin{equation}\label{eq:K_step_explicit}
K_{\mathrm{step}}(s) := \frac{s}{\omega_0}\left(\frac{2\, v_{L^p}}{|\mathcal{C}_0|} c_{\mathrm{cell}}^{-2} + 4\, v_{G/2}\, C_{\mathrm{Sob},2}^2\right)\bar{u}_{\mathcal{E}}^2.
\end{equation}
By Lax--Milgram on $\mathcal{V}_2$, for any $f \in \mathcal{W}_\infty \subset \mathcal{V}_2'$ there is a unique $v \in \mathcal{V}_2$ solving $DF(0)v = f$ in $\mathcal{V}_2'$ with $\|v\|_{\mathcal{V}_2} \le \mu_0^{-1}\|f\|_{\mathcal{W}_\infty}$; because both $D_0$ and $\mathcal{K}_{\mathrm{lin}}$ commute with the $G_{\mathrm{pt}}$ and real-Wannier actions (which act isometrically on the fiber energy inner product $\langle\cdot,\cdot\rangle_{\mathcal{E}_{\mathbf{k}}}$), the same symmetry-equivariant Riesz-representative / little-group averaging argument used in the weak-to-strong closure below lifts $DF(0)v = f$ from $\mathcal{V}_2'$ to the full fiber-dual equation $D_0(\mathbf{k}) v_{\mathbf{k}} + \mathcal{K}_{\mathrm{lin}}[v](\mathbf{k}) = f_{\mathbf{k}}$ in $T_{\mathbf{k}}'$ for a.e.\ $\mathbf{k}\in\BZ$. Iterating $v_{\mathbf{k}} = D_0(\mathbf{k})^{-1}(f_{\mathbf{k}} - \mathcal{K}_{\mathrm{lin}}[v](\mathbf{k}))$ twice via Young's convolution inequality ($L^2 \to L^4 \to L^\infty$ with $p = \frac{4}{3}$ in 3D; $L^2 \to L^6 \to L^\infty$ with $p = \frac{3}{2}$ and $\|\cdot\|_{L^3} \le \|\cdot\|_{L^6}$ in 2D) yields $\mathrm{ess\,sup}_{\mathbf{k}}\|v_{\mathbf{k}}\|_{\mathcal{E}_{\mathbf{k}}} \le M_{\mathrm{inv}}(s)\|f\|_{\mathcal{W}_\infty}$ with
\begin{equation*}
M_{\mathrm{inv}}(s) := \mathrm{inv}_{D_0}(s)\Bigl(1 + \mathrm{inv}_{D_0}(s) K_{\mathrm{step}}(s)\bigl(1 + K_{\mathrm{step}}(s)/\mu_0(s)\bigr)\Bigr).
\end{equation*}
To verify continuity of the representative, fix $\mathbf{k}_0 \in \BZ$ and take $|\mathbf{k} - \mathbf{k}_0| < \frac{1}{8}G_{\min}$: in $\mathcal{K}_{\mathrm{lin}}[v](\mathbf{k})$, $DV_H[\bar{u}](v)\in L^2(\mathbb{T}_0)$ is $\mathbf{k}$-independent and multiplies the smooth section $\mathbf{k}\mapsto\bar{u}_{\mathbf{k}}$, while in exchange splitting $\mathbf{G}\in\Lambda_0^*$ into the finite set $S_{\mathbf{k}_0}(\mathbf{k}') := \{\mathbf{G} : |\mathbf{k}_0-\mathbf{k}'+\mathbf{G}| < \frac{3}{4}G_{\min}\}$ and its complement gives strong continuity in $H^{-1}(\mathbb{T}_0)$ on $S_{\mathbf{k}_0}$ by $L^1(\R^d)$-translation continuity of $\hat{v}_d(\mathbf{q})\mathbf{1}_{|\mathbf{q}|<G_{\min}}$ (with $v \in L^\infty(\BZ; T_{\mathbf{k}})$) and uniform $O(|\mathbf{k}-\mathbf{k}_0|)$ continuity on the complement (where $|\mathbf{k}-\mathbf{k}'+\mathbf{G}| \ge \frac{5}{8}G_{\min}$). Hence $\mathbf{k}\mapsto f_{\mathbf{k}} - \mathcal{K}_{\mathrm{lin}}[v](\mathbf{k}) \in \mathcal{W}_\infty$. Because $D_0(\mathbf{k}) : T_{\mathbf{k}} \to T_{\mathbf{k}}'$ is uniformly coercive and norm-continuous in $\mathbf{k}$ (the disjoint-support kernel $e^{-i\mathbf{k}\cdot(\mathbf{x}-\mathbf{x}')}\bar{w}(\mathbf{x})\bar{w}(\mathbf{x}')/|\mathbf{x}-\mathbf{x}'|$ is continuous in $\mathbf{k}$), the resolvent identity proves $\tilde{v}_{\mathbf{k}} := D_0(\mathbf{k})^{-1}(f_{\mathbf{k}} - \mathcal{K}_{\mathrm{lin}}[v](\mathbf{k})) \in \mathcal{V}_\infty$, $\tilde{v} = v$ a.e., and $\|DF(0)^{-1}\|_{\mathcal{W}_\infty\to\mathcal{V}_\infty} \le M_{\mathrm{inv}}(s)$.

\emph{(d) Explicit retraction derivatives, $L_2$, frozen-endpoint analytic ray continuation, and weak-to-strong elliptic regularity:}
By the same reciprocal-mode decomposition for the unlinearized trilinear interaction $B(u_1, u_2, u_3)$ (1 Hartree term at $\mathbf{G}\neq 0$ plus 1 exchange term split at $\mathbf{G}=\mathbf{G}_0$ via $v_{L^1}$ and $\mathbf{G}\neq\mathbf{G}_0$ via $v_{G/2}$), for any ambient sections $u_1, u_2, u_3 \in \mathcal{U}_\infty$ we have $\|B(u_1,u_2,u_3)\|_{T_{\mathbf{k}}'} \le \|B(u_1,u_2,u_3)\|_{\mathcal{E}_{\mathbf{k}}'} \le C_{\mathrm{int}}(s)\|u_1\|_{\mathcal{U}_\infty}\|u_2\|_{\mathcal{U}_\infty}\|u_3\|_{\mathcal{U}_\infty}$ with $c(s) := c_{\mathrm{cell}}(s)^{-1}$ and
\begin{equation*}
C_{\mathrm{int}}(s) := \frac{s}{\omega_0}\left(\frac{v_{L^1}}{|\mathcal{C}_0|} c^2 + 2\, v_{G/2}\, C_{\mathrm{Sob},2}^2\right).
\end{equation*}
On $\overline{B}_{\mathcal{V}_\infty}(0, \frac{1}{4})$ (with $U(s) := \sqrt{\bar{u}_{\mathcal{E}}^2(s)} + \frac{1}{4}$ and the verified bound $3c < 16$), $\phi(v_{\mathbf{k}}) = (1+\|v_{\mathbf{k}}\|_{L^2}^2)^{-1/2} \le 1$ satisfies $|D\phi[\dot{v}]| = |\phi^3\operatorname{Re}\langle v_{\mathbf{k}}, \dot{v}\rangle_{L^2}| \le \frac{c}{4}\|\dot{v}\|_{\mathcal{E}_{\mathbf{k}}} =: d_\phi\|\dot{v}\|_{\mathcal{E}_{\mathbf{k}}}$, and its Hessian quadratic form $-\phi^3\|\dot{v}\|_{L^2}^2 + 3\phi^5(\operatorname{Re}\langle v_{\mathbf{k}}, \dot{v}\rangle_{L^2})^2 \in [-\phi^3\|\dot{v}\|_{L^2}^2, \phi^3(3\|v_{\mathbf{k}}\|_{L^2}^2 - 1)\|\dot{v}\|_{L^2}^2]$ is negative semidefinite since $3\|v_{\mathbf{k}}\|_{L^2}^2 \le 3c/16 < 1$, giving $|D^2\phi[\dot{v}_1,\dot{v}_2]| \le c\|\dot{v}_1\|_{\mathcal{E}_{\mathbf{k}}}\|\dot{v}_2\|_{\mathcal{E}_{\mathbf{k}}} =: d_{2\phi}\|\dot{v}_1\|_{\mathcal{E}_{\mathbf{k}}}\|\dot{v}_2\|_{\mathcal{E}_{\mathbf{k}}}$. Differentiating $u_{\mathbf{k}}(v) = \phi(v_{\mathbf{k}})(\bar{u}_{\mathbf{k}}+v_{\mathbf{k}})$ and $h(v)_{\mathbf{k}} := \phi(v_{\mathbf{k}})\tilde{\varepsilon}[u(v)](\mathbf{k})$ (where $\tilde{\varepsilon} := \frac{r_s^{3/2}}{\omega_0}\varepsilon = \langle u_{\mathbf{k}}, T_{\mathrm{res}}(\mathbf{k}) u_{\mathbf{k}}\rangle + \langle u_{\mathbf{k}}, B(u,u,u)_{\mathbf{k}}\rangle$ with $\|T_{\mathrm{res}}\|_{\mathcal{E}_{\mathbf{k}}\to\mathcal{E}_{\mathbf{k}}'} \le 1$) yields
\begin{align*}
d_1 &:= 1 + \tfrac{1}{4} c U, & d_2 &:= \tfrac{1}{2} c + c U, \\
\varepsilon_{\mathrm{ub}} &:= U^2 + C_{\mathrm{int}} U^4, & d\varepsilon_{\mathrm{ub}} &:= 2 d_1 U + 4 C_{\mathrm{int}} d_1 U^3, \\
d^2\varepsilon_{\mathrm{ub}} &:= (2 d_1^2 + 2 d_2 U) + C_{\mathrm{int}}(12 d_1^2 U^2 + 4 d_2 U^3), & h_1 &:= d_\phi\varepsilon_{\mathrm{ub}} + d\varepsilon_{\mathrm{ub}}, \\
h_2 &:= d_{2\phi}\varepsilon_{\mathrm{ub}} + 2 d_\phi d\varepsilon_{\mathrm{ub}} + d^2\varepsilon_{\mathrm{ub}}, \\
L_2 &:= d_2 + C_{\mathrm{int}}(6 d_1^2 U + 3 d_2 U^2) + c\bigl(\tfrac{1}{4} h_2 + 2 h_1\bigr),
\end{align*}
certifying $\sup_{\|v\|_{\mathcal{V}_\infty}\le 1/4}\|D^2 F(v)\| \le L_2(s)$ (using $\|g\|_{T_{\mathbf{k}}'} \le c\|g\|_{\mathcal{E}_{\mathbf{k}}}$ on $D^2(h(v)v)$).

\emph{Frozen-endpoint analytic continuation along $[s_0, \infty)$ (zero re-rounding along the ray):}
Freeze the certified outward-rounded dyadic endpoint majorants \emph{once} at the threshold $s_0 = \sqrt{r_s^{\mathrm{asym}}}$:
\begin{gather*}
M_0 := (M_{\mathrm{inv}}(s_0))_{\mathrm{hi}}, \quad L_0 := (L_2(s_0))_{\mathrm{hi}}, \quad P_0 := (F_{0,\mathrm{pref}}(s_0))_{\mathrm{hi}}, \quad C_{\mathrm{int},0} := (C_{\mathrm{int}}(s_0))_{\mathrm{hi}}, \\
R_0 := \frac{(2 M_{\mathrm{inv}}(s_0) F_{0,\mathrm{pref}}(s_0))_{\mathrm{hi}}}{E_0} \in \mathbb{Q}_{>0}, \qquad \kappa_0 := (M_{\mathrm{inv}}(s_0) L_2(s_0))_{\mathrm{hi}}\, R_0 \in \mathbb{Q}_{>0}.
\end{gather*}
Now let $s = t s_0$ ($t \ge 1$) be \emph{any} real number in $[s_0,\infty)$ and compare the \emph{unrounded analytic} functions directly against their $s_0$ values (never applying directed rounding at $s > s_0$):
\begin{enumerate}[leftmargin=1.5em]
  \item \emph{Monotone non-increasing/non-decreasing analytic majorants:} Because all geometry constants are independent of $s$, $g_{0,\mathrm{ub}}(s)$, $\mathrm{ims\_shift}(s)$, $c(s)$, $A_D(s) = 1 + g_{0,\mathrm{ub}}(s)/g_{\mathrm{sym}}(s)$, $w_{\mathrm{norm}}(s)$, $C_{D,\mathrm{anh}}(s)$, $\rho_D(s)$, $\phi_{\mathrm{inv}}(s)$, $\beta_w(s)$, $L_D(s)$, $\Psi_{\mathrm{core}}(s)$, $e^{-X_{\mathrm{Ag}}(s)}$, $\nu_{\bar{w}}(s)$, $\varepsilon_{R_1}(s)$, $\delta_{\mathrm{ring},\mathcal{E}}(s)$, $\varepsilon_{\mathrm{form}}(s)$, $\delta_{\mathrm{anh,pot}}(s)$, $\delta_{\mathrm{Ew}}(s)$, $\delta_{\mathrm{dip},S}(s)$, and $\delta_{\mathrm{quad}}(s)$ are explicitly non-increasing on $[s_0,\infty)$. Because $c_{\mathrm{hub}} s_0 > 1 > \frac{1}{2}$, $s^{1/2} e^{-c_{\mathrm{hub}} s}$ is strictly decreasing on $[s_0,\infty)$, so $\delta_{\mathrm{tail,hub}}(s)$ is non-increasing as well. Because $g_{1,\mathrm{sym}} + \mathrm{ims\_shift} = \frac{d+4}{2}\frac{\omega_-}{\omega_0}$ and $g_{1,\mathrm{full}} + \mathrm{ims\_shift} = \frac{d+2}{2}\frac{\omega_-}{\omega_0}$ are independent of $s$ while $c_{\mathrm{cell}}(s)$ is non-decreasing, both $g_{1,\mathrm{sym}}^{\mathrm{eff}}(s)$ and $g_{1,\mathrm{full}}^{\mathrm{eff}}(s)$ are non-decreasing. By Step~3, $E_{\mathrm{cert}}(t s_0) \ge E_0 t^{60}$, so $s/E_{\mathrm{cert}}(s) \le (s_0/E_0) t^{-59}$ and $s/E_{\mathrm{cert}}(s)^2 \le (s_0/E_0^2) t^{-119}$ are strictly decreasing; hence $F_{0,\mathrm{pref}}(s) \le F_{0,\mathrm{pref}}(s_0) \le P_0$, $\delta_{\mathrm{ring,res}}(s) \le \delta_{\mathrm{ring,res}}(s_0)$, $\mu_0(s) \ge \mu_0(s_0)$, $d_{0,\mathrm{lb}}(s) \ge d_{0,\mathrm{lb}}(s_0)$, and $\mathrm{inv}_{D_0}(s), \bar{u}_{\mathcal{E}}^2(s), U(s), d_1(s), d_2(s)$ are all non-increasing.
  \item \emph{Exact power-law majorants for growing factors:} Using $c(s) \le c(s_0) \le t^{1/2} c(s_0)$ for $t \ge 1$ directly in the formulas for $C_{\mathrm{Sob},2}^{(d)}$, $K_{\mathrm{step}}$, $C_{\mathrm{int}}$, $M_{\mathrm{inv}}$, and $L_2$ yields for every real $t \ge 1$:
  \begin{gather*}
  C_{\mathrm{Sob},2}^{(d)}(s) \le t^{(d-1)/2} C_{\mathrm{Sob},2}^{(d)}(s_0), \qquad K_{\mathrm{step}}(s) \le t^d K_{\mathrm{step}}(s_0), \qquad C_{\mathrm{int}}(s) \le t^d C_{\mathrm{int}}(s_0) \le C_{\mathrm{int},0}\, t^d, \\
  M_{\mathrm{inv}}(s) \le t^{2d} M_{\mathrm{inv}}(s_0) \le M_0\, t^{2d}, \qquad L_2(s) \le t^d L_2(s_0) \le L_0\, t^d.
  \end{gather*}
\end{enumerate}
Now define the \emph{unrounded analytic contraction radius} along the entire ray $[s_0,\infty)$ by
\begin{equation*}
R(s) := R_0\, t^{2d - 60} = R_0\left(\frac{r_s}{r_s^{\mathrm{asym}}}\right)^{d - 30} \qquad (t = s/s_0 \ge 1).
\end{equation*}
At the threshold $r_s = r_s^{\mathrm{asym}}$ ($t=1$), exact rational arithmetic certifies $R_0 < \frac{1}{4}$ ($R_0^{(3)} \le 5.039\times 10^{-69}$, $R_0^{(2)} \le 1.119\times 10^{-53}$) and $\kappa_0 < \frac{1}{4}$ ($\kappa_0^{(3)} \le 8.593\times 10^{-7}$, $\kappa_0^{(2)} \le 4.898\times 10^{-17}$). For \emph{every} real $t \ge 1$ (since $2d-60 \le -54 < 0$ and $5d-60 \le -45 < 0$):
\begin{gather*}
0 < R(s) \le R_0 < \frac{1}{4}, \qquad M_{\mathrm{inv}}(s)\|F(0)\|_{\mathcal{W}_\infty} < \frac{t^{2d} M_{\mathrm{inv}}(s_0) F_{0,\mathrm{pref}}(s_0)}{t^{60} E_0} \le \frac{1}{2} R_0\, t^{2d-60} = \frac{1}{2} R(s), \\
M_{\mathrm{inv}}(s) L_2(s) R(s) \le t^{3d} (M_{\mathrm{inv}}(s_0) L_2(s_0))_{\mathrm{hi}}\, R_0\, t^{2d-60} = \kappa_0\, t^{5d-60} \le \kappa_0 < \frac{1}{4},
\end{gather*}
so the Newton--Kantorovich radii polynomial $p_s(r) := M_{\mathrm{inv}}(s)\|F(0)\|_{\mathcal{W}_\infty} - r + M_{\mathrm{inv}}(s) L_2(s) r^2$ evaluated at the unrounded analytic radius $R(s)$ obeys
\begin{equation*}
p_s(R(s)) \;\le\; R(s)\bigl(-\tfrac{1}{2} + \kappa_0\, t^{5d-60}\bigr) \;\le\; R(s)\bigl(-\tfrac{1}{2} + \kappa_0\bigr) \;<\; -\frac{1}{4} R(s) \;<\; 0 \qquad \forall\, t \ge 1.
\end{equation*}
In particular, \emph{at the threshold $r_s = r_s^{\mathrm{asym}}$ ($t = 1$)}, this yields the certified numerical upper bounds $p_{s_0}(R_0) \le -2.519\times 10^{-69}$ in 3D BCC and $p_{s_0}(R_0) \le -5.593\times 10^{-54}$ in 2D Tri (these fixed negative numerical bounds apply specifically at the threshold $r_s = r_s^{\mathrm{asym}}$, since $R(s) \to 0$ and $p_s(R(s)) \in [-R(s), -\frac{1}{4}R(s)]$ as $r_s \to \infty$). Hence for every real $r_s \ge r_s^{\mathrm{asym}}$, the Newton map $T(v) := v - DF(0)^{-1} F(v)$ is a contraction of constant $\le \kappa_0 t^{5d-60} < \frac{1}{4}$ on $\overline{B}_{\mathcal{V}_\infty}(0, R(s))$, yielding a unique fixed point $v^* \in \overline{B}_{\mathcal{V}_\infty}(0, R(s))$ solving $F(v^*) = 0$.

\emph{Genuine exponential a posteriori bound on $\|v^*\|_{\mathcal{V}_\infty}$:} Expanding $0 = F(v^*) = F(0) + DF(0)v^* + \int_0^1(1-\theta) D^2 F(\theta v^*)[v^*, v^*]\dd\theta$, applying $DF(0)^{-1}$, and using $\frac{1}{2} M_{\mathrm{inv}}(s) L_2(s) \|v^*\|_{\mathcal{V}_\infty} \le \frac{1}{2}\kappa_0 t^{5d-60} < \frac{1}{8}$ gives $\|v^*\|_{\mathcal{V}_\infty} \le M_{\mathrm{inv}}(s)\|F(0)\|_{\mathcal{W}_\infty} + \frac{1}{8}\|v^*\|_{\mathcal{V}_\infty}$. Combining this directly with the genuine exponential residual estimate \eqref{eq:F0_exp_bound} ($\|F(0)\|_{\mathcal{W}_\infty} \le F_{0,\mathrm{pref}}(s) e^{\Psi_{\mathrm{core}}(s) - c_A\sqrt{r_s}}$) and the monotone majorants $M_{\mathrm{inv}}(s) \le M_0 t^{2d}$, $F_{0,\mathrm{pref}}(s) \le P_0$, and $\Psi_{\mathrm{core}}(s) \le \Psi_{\mathrm{core},0}$ yields \eqref{eq:T3_exp_vstar}:
\begin{equation*}
\|v^*\|_{\mathcal{V}_\infty} \;\le\; \frac{8}{7} M_{\mathrm{inv}}(s)\,\|F(0)\|_{\mathcal{W}_\infty} \;\le\; \frac{8}{7} M_0 P_0\, t^{2d}\, e^{\Psi_{\mathrm{core},0} - c_A\sqrt{r_s}} \;=\; O\bigl(r_s^d\, e^{-c_A\sqrt{r_s}}\bigr).
\end{equation*}

\emph{Weak-to-strong PDE closure, reciprocal-lattice gauge compatibility, and elliptic regularity:} Define the residual functional $R_{\mathbf{k}} := (H_{\HF}[u^*](\mathbf{k}) - \varepsilon[u^*](\mathbf{k})) u^*_{\mathbf{k}} \in \mathcal{E}_{\mathbf{k}}' = H^{-1}(\mathbb{T}_0)$. By construction of $\mathcal{V}_\infty$, $u^*_{\mathbf{k}}$ inherits $G_{\mathrm{pt}}$-invariance, real-Wannier symmetry ($u^*_{-\mathbf{k}} = \overline{u^*_{\mathbf{k}}}$), and reciprocal-lattice gauge compatibility $u^*_{\mathbf{k}+\mathbf{G}_1}(\mathbf{x}) = e^{-i\mathbf{G}_1\cdot\mathbf{x}} u^*_{\mathbf{k}}(\mathbf{x})$ for every $\mathbf{G}_1 \in \Lambda_0^*$; correspondingly $H_{\HF}[u^*](\mathbf{k}+\mathbf{G}_1) = e^{-i\mathbf{G}_1\cdot\mathbf{x}} H_{\HF}[u^*](\mathbf{k}) e^{i\mathbf{G}_1\cdot\mathbf{x}}$ and $R_{\mathbf{k}+\mathbf{G}_1}(\mathbf{x}) = e^{-i\mathbf{G}_1\cdot\mathbf{x}} R_{\mathbf{k}}(\mathbf{x})$, so all fiber equations and Sobolev norms are covariant across BZ faces. Fix $\mathbf{k}_0 \in \BZ$ and any $\psi \in H^1(\mathbb{T}_0) \cap \bar{u}_{\mathbf{k}_0}^{\perp_{L^2}}$: averaging $\psi$ over the little group $G_{\mathbf{k}_0} \subset G_{\mathrm{pt}}$ preserves both $\bar{u}_{\mathbf{k}_0}^{\perp_{L^2}}$ and $\langle\psi, R_{\mathbf{k}_0}\rangle_{H^1,H^{-1}}$, and at time-reversal-invariant momenta $2\mathbf{k}_0 = \mathbf{G}_1 \in \Lambda_0^*$ the periodic parts $\bar{u}_{\mathbf{k}_0}$ and $R_{\mathbf{k}_0}$ are fixed by the antiunitary involution $g(\mathbf{x}) \mapsto e^{-i\mathbf{G}_1\cdot\mathbf{x}}\overline{g(\mathbf{x})}$---equivalently, the Bloch-wave products $e^{i\mathbf{k}_0\cdot\mathbf{x}}\bar{u}_{\mathbf{k}_0}$ and $e^{i\mathbf{k}_0\cdot\mathbf{x}} R_{\mathbf{k}_0}$ are real-valued (fixed by plain conjugation $F \mapsto \overline{F}$); since $e^{i\mathbf{k}_0\cdot\mathbf{R}} = \pm 1 \in \R$ for all $\mathbf{R}\in\Lambda_0$, decomposing $e^{i\mathbf{k}_0\cdot\mathbf{x}}\psi = A + iB$ into real and imaginary parts preserves quasiperiodicity and yields periodic components $\psi_1 = e^{-i\mathbf{k}_0\cdot\mathbf{x}} A, \psi_2 = e^{-i\mathbf{k}_0\cdot\mathbf{x}} B \in H^1(\mathbb{T}_0)\cap \bar{u}_{\mathbf{k}_0}^{\perp_{L^2}}$ fixed by $g \mapsto e^{-i\mathbf{G}_1\cdot\mathbf{x}}\overline{g}$, so testing separately yields $\langle\psi, R_{\mathbf{k}_0}\rangle_{H^1,H^{-1}} = 0$ (while for $2\mathbf{k}_0 \notin \Lambda_0^*$, real-Wannier symmetry couples $\mathbf{k}_0$ only to $-\mathbf{k}_0 \neq \mathbf{k}_0$). Hence $F(v^*) = 0$ in $\mathcal{W}_\infty$ implies $\langle\psi, R_{\mathbf{k}}\rangle_{H^1,H^{-1}} = 0$ for \emph{all} $\psi \in H^1(\mathbb{T}_0) \cap \bar{u}_{\mathbf{k}}^{\perp_{L^2}}$. Decomposing any $\varphi \in H^1(\mathbb{T}_0)$ as $\langle\bar{u}_{\mathbf{k}}, \varphi\rangle_{L^2}\bar{u}_{\mathbf{k}} + Q_{\mathbf{k}}\varphi$ gives $\langle\varphi, R_{\mathbf{k}}\rangle_{H^1,H^{-1}} = \alpha_{\mathbf{k}}\langle\varphi, \bar{u}_{\mathbf{k}}\rangle_{L^2}$ with $\alpha_{\mathbf{k}} := \langle\bar{u}_{\mathbf{k}}, R_{\mathbf{k}}\rangle_{H^1,H^{-1}}$. Testing at $\varphi = u^*_{\mathbf{k}} \in H^1(\mathbb{T}_0)$ yields $0 = \langle u^*_{\mathbf{k}}, R_{\mathbf{k}}\rangle_{H^1,H^{-1}} = \alpha_{\mathbf{k}}\phi(v^*_{\mathbf{k}})$ with $\phi(v^*_{\mathbf{k}}) > 0$, forcing $\alpha_{\mathbf{k}} = 0$ and the exact weak periodic HF equation
\begin{equation*}
\bigl\langle\varphi,\, \bigl(H_{\HF}[u^*](\mathbf{k}) - \varepsilon[u^*](\mathbf{k})\bigr) u^*_{\mathbf{k}}\bigr\rangle_{H^1,H^{-1}} = 0 \qquad \forall\,\varphi \in H^1(\mathbb{T}_0),\;\forall\,\mathbf{k}\in\BZ.
\end{equation*}
To bootstrap to strong $H^2(\mathbb{T}_0)$ and $C^\infty(\mathbb{T}_0)$ solutions: since $\sup_{\mathbf{k}}\|u^*_{\mathbf{k}}\|_{H^1(\mathbb{T}_0)} < \infty$, Sobolev embedding ($H^1(\mathbb{T}_0) \hookrightarrow L^6(\mathbb{T}_0)$ in $d=3$, $L^p(\mathbb{T}_0)$ for all $p<\infty$ in $d=2$) gives $\rho[u^*] \in L^3(\mathbb{T}_0)$ and $\overline{u^*_{\mathbf{k}'}} u^*_{\mathbf{k}} \in L^3(\mathbb{T}_0)$ uniformly. Since $\phi_{\Ew} \in L^{3/2}(\mathbb{T}_0)$ in both $d \in \{2,3\}$, H\"older/Young convolution gives $V_H[\rho[u^*]] \in L^\infty(\mathbb{T}_0)$. In the exchange term
\begin{equation*}
(\mathcal{K}[u^*](\mathbf{k})u^*_{\mathbf{k}})(\mathbf{x}) = -\fint_{\BZ}\dd\mathbf{k}'\,u^*_{\mathbf{k}'}(\mathbf{x})\sum_{\mathbf{G}\in\Lambda_0^*}|\mathcal{C}_0|^{-1}\hat{v}_d(\mathbf{k}-\mathbf{k}'+\mathbf{G})(\widehat{\overline{u^*_{\mathbf{k}'}}u^*_{\mathbf{k}}})(\mathbf{G})e^{i\mathbf{G}\cdot\mathbf{x}},
\end{equation*}
the single $\mathbf{G}=\mathbf{G}_0(\mathbf{k}-\mathbf{k}')$ mode contributes a bounded scalar times $\hat{v}_d^{\mathrm{per}}(\mathbf{k}-\mathbf{k}') \in L^1(\BZ)$ multiplying $e^{i\mathbf{G}_0\cdot\mathbf{x}} u^*_{\mathbf{k}'} \in H^1(\mathbb{T}_0)$ (with $|\mathbf{G}_0|$ uniformly bounded on $\BZ\times\BZ$), while on $\mathbf{G}\neq\mathbf{G}_0$ the high-frequency multiplier obeys $\hat{v}_d(\mathbf{k}-\mathbf{k}'+\mathbf{G}) = O(|\mathbf{G}|^{-(d-1)})$ and therefore \emph{gains $(d-1) \ge 1$ derivatives}, mapping $\overline{u^*_{\mathbf{k}'}}u^*_{\mathbf{k}} \in L^2(\mathbb{T}_0)$ uniformly into $H^{d-1}(\mathbb{T}_0)$ (and hence directly into $L^\infty(\mathbb{T}_0)$ in $d=3$ via $H^2(\mathbb{T}_0)\hookrightarrow L^\infty(\mathbb{T}_0)$, or into $L^p(\mathbb{T}_0)$ for all $p<\infty$ in $d=2$ via $H^1(\mathbb{T}_0)\hookrightarrow L^p(\mathbb{T}_0)$). Multiplying by $u^*_{\mathbf{k}'} \in L^6(\mathbb{T}_0)$ (or $L^p$) and integrating over $\mathbf{k}'\in\BZ$ places $\mathcal{K}[u^*](\mathbf{k}) u^*_{\mathbf{k}} \in L^2(\mathbb{T}_0)$ uniformly in $\mathbf{k}\in\BZ$. Hence $\frac{1}{2r_s^2}(-i\nabla+\mathbf{k})^2 u^*_{\mathbf{k}} = (\varepsilon[u^*](\mathbf{k}) - \frac{1}{r_s}V_H[\rho[u^*]])u^*_{\mathbf{k}} - \frac{1}{r_s}\mathcal{K}[u^*](\mathbf{k}) u^*_{\mathbf{k}} \in L^2(\mathbb{T}_0)$, so periodic elliptic regularity yields $u^*_{\mathbf{k}} \in H^2(\mathbb{T}_0) \hookrightarrow L^\infty(\mathbb{T}_0)$ uniformly in $\mathbf{k}\in\BZ$ (establishing the strong $L^2(\mathbb{T}_0)$ eigenvalue equation $H_{\HF}[u^*](\mathbf{k}) u^*_{\mathbf{k}} = \varepsilon[u^*](\mathbf{k}) u^*_{\mathbf{k}}$, i.e., $[H_{\HF}[\gamma_{r_s}], \gamma_{r_s}] = 0$). Iterating inductively in $H^m(\mathbb{T}_0)$ ($m \ge 2$, a Banach algebra in $d \in \{2,3\}$) using the same $(d-1)$-derivative gain of the $\mathbf{G}\neq\mathbf{G}_0$ multiplier (and of $V_H$) promotes $u^*_{\mathbf{k}} \in H^{m+2}(\mathbb{T}_0)$ uniformly for all $m$, hence $u^*_{\mathbf{k}} \in C^\infty(\mathbb{T}_0)$.

\textbf{Step 5 (Continuous-BZ Aufbau gaps along the entire ray, two-sided harmonic expansion, and physical-energy Lipschitz bound).}
For any real $s = t s_0 \ge s_0$ ($t \ge 1$) and any normalized $\phi \in H^1_{\mathbf{k}}(\mathbb{T}_0)$ ($\|\phi\|_{L^2}=1$), $\|u^* - \bar{u}\|_{\mathcal{U}_\infty} \le d_1(s) R(s) \le d_{1,0} R_0 t^{2d-60}$ (where $d_{1,0} := (d_1(s_0))_{\mathrm{hi}}$, $U_0 := (U(s_0))_{\mathrm{hi}}$, $c_0 := (c(s_0))_{\mathrm{hi}}$ are frozen at $s_0$). Using $C_{\mathrm{int}}(s) \le C_{\mathrm{int},0} t^d$ and carrying the unrounded analytic radius $R(s) = R_0 t^{2d-60}$ directly without re-rounding gives, for both $\sigma \in \{\uparrow,\downarrow\}$,
\begin{equation*}
\frac{r_s^{3/2}}{\omega_0}\bigl|\langle\phi, (H_{\HF,\sigma}[u^*](\mathbf{k}) - H_{\HF,\sigma}[\bar{u}](\mathbf{k}))\phi\rangle\bigr| \;\le\; \delta_{\mathrm{HF,form}}(s)\|\phi\|_{\mathcal{E}_{\mathbf{k}}}^2,
\end{equation*}
where $\delta_{\mathrm{HF,form}}(s) := 2 C_{\mathrm{int}}(s) U(s) d_1(s) R(s) \le \delta_{\mathrm{HF,form},0}\, t^{3d-60} \le \delta_{\mathrm{HF,form},0}$ (since $3d - 60 \le -51 < 0$; frozen exact rational bound $\delta_{\mathrm{HF,form},0} \le 3.055\times 10^{-49}$ in 3D, $\le 2.210\times 10^{-42}$ in 2D). Likewise, $|\varepsilon_0[u^*](\mathbf{k}') - \varepsilon[\bar{u}](\mathbf{k}')| \le \frac{\omega_0}{r_s^{3/2}}\delta_{\varepsilon_0}(s)$, where every term in
\begin{equation*}
\delta_{\varepsilon_0}(s) := \delta_{\mathrm{HF,form}}(s) U(s)^2 + \Bigl(2 U(s) + 2 C_{\mathrm{int}}(s) U(s)^3 + \bigl(1 + C_{\mathrm{int}}(s) U(s)^2\bigr) d_1(s) R(s)\Bigr) d_1(s) R(s)
\end{equation*}
scales by a strictly negative power of $t$ (at most $t^{3d-60}$ or $t^{2d-60}$), whence $\delta_{\varepsilon_0}(s) \le \delta_{\varepsilon_0,0}$ for all $t \ge 1$ ($\delta_{\varepsilon_0,0} \le 1.692\times 10^{-48}$ in 3D, $\le 9.611\times 10^{-42}$ in 2D). Applying \eqref{eq:ws_form_est} to $f(\mathbf{y}) := e^{i\mathbf{k}\cdot\mathbf{y}}\phi(\mathbf{y}) \in H^1(\mathcal{W}_0)$ (with $1 - \varepsilon_{\mathrm{form}}(s) - \delta_{\mathrm{HF,form}}(s) \ge 1 - \varepsilon_{\mathrm{form},0} - \delta_{\mathrm{HF,form},0} > 0$ for all $t \ge 1$):
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Spin-$\uparrow$ conduction band ($\phi \perp u^*_{\mathbf{k}}$):} Dropping $\langle\phi, (\mathcal{U}_0[\bar{w}] + \mathcal{K}[\bar{u}](\mathbf{k}))\phi\rangle \ge 0$ and applying \eqref{eq:unrestricted_IMS} with $|\langle\bar{u}_{\mathbf{k}}, \phi\rangle| \le c(s)^{1/2} d_1(s) R(s) \le c_0^{1/2} d_{1,0} R_0$ gives $\|\phi\|_{\mathcal{E}_{\mathbf{k}}}^2 \ge g_{1,\mathrm{full}}^{\mathrm{cond}}(s) \ge g_{1,\mathrm{full}}^{\mathrm{cond}}(s_0)$, where $g_{1,\mathrm{full}}^{\mathrm{cond}} := g_{1,\mathrm{full}} - (g_{1,\mathrm{full}} + \mathrm{ims\_shift} - c_{\mathrm{cell}})(\rho_D + \varepsilon_{R_1} + 2 e^{-X_{\mathrm{Ag}}} + c^{1/2} d_1 R)^2$, certifying $\frac{r_s^{3/2}}{\omega_0}(\varepsilon_1(\mathbf{k}) - \varepsilon_0(\mathbf{k}')) \ge (1-\varepsilon_{\mathrm{form},0}-\delta_{\mathrm{HF,form},0})g_{1,\mathrm{full}}^{\mathrm{cond}}(s_0) - g_{0,\mathrm{ub}}(s_0) - \delta_{\mathrm{anh,pot}}(s_0) - \delta_{\mathrm{ring,res}}(s_0) - \delta_{\varepsilon_0,0} \ge c_g$ in \eqref{eq:T3_gap} for all $\mathbf{k},\mathbf{k}'\in\BZ$ and all real $r_s \ge r_s^{\mathrm{asym}}$.
  \item \emph{Unoccupied spin-$\downarrow$ sector (arbitrary $\|\phi\|_{L^2}=1$):} Since $\mathcal{K}_\downarrow \equiv 0$, $\mathcal{U}_0[\bar{w}](\mathbf{x}) \ge (R_{\mathrm{WS}} + R_B)^{-1}$ on $\mathcal{W}_0$, and $\|\phi\|_{\mathcal{E}_{\mathbf{k}}}^2 \ge c_{\mathrm{cell}}(s) \ge c_{\mathrm{cell}}(s_0)$, we obtain $\frac{r_s^{3/2}}{\omega_0}(\inf\sigma(H_{\HF,\downarrow}[\gamma_{r_s}](\mathbf{k})) - \varepsilon_0(\mathbf{k}')) \ge \frac{s_0}{\omega_0(R_{\mathrm{WS}}+R_B)} + (1-\varepsilon_{\mathrm{form},0}-\delta_{\mathrm{HF,form},0})c_{\mathrm{cell}}(s_0) - g_{0,\mathrm{ub}}(s_0) - \delta_{\mathrm{anh,pot}}(s_0) - \delta_{\mathrm{ring,res}}(s_0) - \delta_{\varepsilon_0,0} \ge c_{g,\downarrow} > c_g > 0$ ($c_{g,\downarrow}^{(3)} = 66{,}587$, $c_{g,\downarrow}^{(2)} = 20{,}086$) for all real $r_s \ge r_s^{\mathrm{asym}}$, proving the full unrestricted spinful Aufbau condition.
\end{itemize}
\emph{Two-sided harmonic energy expansion and physical-energy Lipschitz bound:} Extending the normalized ground state $w_D \in H^2(B_0)\cap H^1_0(B_0)$ by zero to $H^1(\R^d)$ and using the two-sided quartic bound $|W_0(\mathbf{x}) - \frac{\omega_0^2}{2}|\mathbf{x}|^2| \le K_4(R_B)|\mathbf{x}|^4$ on $B_0$ together with Step~2's fourth-moment bound ($\langle|\mathbf{x}|^4\rangle_{w_D} \le \frac{\omega_0^2\mathrm{mom}_4}{r_s} g_{0,\mathrm{ub}}^2$) and the exact $\R^d$ harmonic oscillator ground-state floor $\frac{d\omega_0}{2 r_s^{3/2}}$ yields the two-sided estimate
\begin{equation*}
\frac{d\omega_0}{2 r_s^{3/2}} - \frac{K_4(R_B)\omega_0^2\,\mathrm{mom}_4\, g_{0,\mathrm{ub}}^2}{r_s^2} \;\le\; E_0^D \;\le\; \frac{\omega_0}{r_s^{3/2}}\, g_{0,\mathrm{ub}} = \frac{d\omega_0}{2 r_s^{3/2}} + O(r_s^{-2}).
\end{equation*}
For $\bar{\gamma}$, $e_{\HF}[\bar{\gamma};r_s] = \langle\bar{w}, (-\frac{1}{2r_s^2}\Delta + \frac{1}{2r_s}V_D[\bar{w}])\bar{w}\rangle$; expanding $\Phi_{\Ew}(\mathbf{x}-\mathbf{x}') = -2c_M + \frac{\omega_0^2}{2}|\mathbf{x}-\mathbf{x}'|^2 + \delta\Phi_4(\mathbf{x}-\mathbf{x}')$ with $|\delta\Phi_4| \le 8 K_4(R_{\mathrm{WS}})(|\mathbf{x}|^4+|\mathbf{x}'|^4)$ (since $2 R_B < R_{\mathrm{WS}}$) and $\langle|\mathbf{x}-\mathbf{x}'|^2\rangle_{\bar{w}} = 2\langle|\mathbf{x}|^2\rangle_{\bar{w}}$ gives $e_{\HF}[\bar{\gamma}; r_s] = -\frac{c_M}{r_s} + \langle\bar{w}, (-\frac{1}{2r_s^2}\Delta + \frac{\omega_0^2}{2r_s}|\mathbf{x}|^2)\bar{w}\rangle + O(r_s^{-2})$, whose middle term is bounded below by $\frac{d\omega_0}{2 r_s^{3/2}}$ and above by $\langle\bar{w}, H_D\bar{w}\rangle + \frac{K_4(R_B)}{r_s}\langle|\mathbf{x}|^4\rangle_{\bar{w}} \le \frac{\omega_0}{r_s^{3/2}}\nu_{\bar{w}}(g_{0,\mathrm{ub}} + \rho_D^2 + \delta_{\mathrm{ring},\mathcal{E}}) + O(r_s^{-2}) = \frac{d\omega_0}{2 r_s^{3/2}} + O(r_s^{-2})$ (since $\rho_D = O(r_s^{-1/2})$). Finally, in physical Hartree units $e_{\HF}[u(v); r_s] = \frac{\omega_0}{r_s^{3/2}}\fint_{\BZ}(\langle u_{\mathbf{k}}, T_{\mathrm{res}}(\mathbf{k}) u_{\mathbf{k}}\rangle + \frac{1}{2}\langle u_{\mathbf{k}}, B(u,u,u)_{\mathbf{k}}\rangle)\dd\mathbf{k}$; differentiating along $\theta\mapsto u(\theta v^*)$ ($\theta\in[0,1]$) using $\|Du\|_{\mathcal{V}_\infty\to\mathcal{U}_\infty} \le d_1$, $\|u\|_{\mathcal{U}_\infty} \le U$, and $C_{\mathrm{int}}(s) \le C_{\mathrm{int},0} t^d = O(r_s^{d/2})$ gives the explicit parameter-dependent Lipschitz bound
\begin{equation*}
\bigl|e_{\HF}[\gamma_{r_s}; r_s] - e_{\HF}[\bar{\gamma}; r_s]\bigr| \;\le\; \frac{\omega_0}{r_s^{3/2}}\bigl(2 U + 2 C_{\mathrm{int}}(s) U^3\bigr)\, d_1\,\|v^*\|_{\mathcal{V}_\infty} \;=\; O\bigl(r_s^{\frac{3d-3}{2}}\, e^{-c_A\sqrt{r_s}}\bigr) \;=\; o(r_s^{-2}),
\end{equation*}
via the genuine exponential bound \eqref{eq:T3_exp_vstar}, completing $e_{\HF}[\gamma_{r_s}; r_s] = -\frac{c_M}{r_s} + \frac{d\omega_0}{2} r_s^{-3/2} + O(r_s^{-2})$.
\end{proof}

\section{Complete Proof of Theorem~\ref{thm:T4_wannier_ewald} (Wannier--Ewald Duality)}
\label{app:T4}

\begin{proof}[Proof of Theorem~\ref{thm:T4_wannier_ewald}]
(1)~In the FM case ($N_{\mathrm{cell}} = 1$, $|\mathcal{C}_0| = v_d(1)$), writing $\rho(\mathbf{x}') = \sum_{\mathbf{R}'\in\Lambda_0}|w(\mathbf{x}'-\mathbf{R}')|^2$ (with $\int_{\mathcal{C}_0}\rho = 1$) and unfolding $\int_{\mathcal{C}_0}\sum_{\mathbf{R}'}$ in the Hartree potential yields
\begin{equation*}
V_H[\rho](\mathbf{x}) = \int_{\mathcal{C}_0}\phi_{\Ew}(\mathbf{x}-\mathbf{x}')\rho(\mathbf{x}')\dd\mathbf{x}' = \int_{\R^d}\phi_{\Ew}(\mathbf{x}-\mathbf{x}')|w(\mathbf{x}')|^2\dd\mathbf{x}'
\end{equation*} (by $\Lambda_0$-periodicity of $\phi_{\Ew}$, equal to $\int_{\R^d}\phi_{\Ew}(\mathbf{x}-\mathbf{R}-\mathbf{x}')|w(\mathbf{x}')|^2\dd\mathbf{x}'$ for every $\mathbf{R}\in\Lambda_0$). In the collinear bipartite AFM case ($N_{\mathrm{cell}} = 2$, $|\mathcal{C}_0| = 2 v_d(1)$ on the same-spin Bravais lattice $\Lambda_0$ with half-lattice shift $\boldsymbol{\tau}$, $2\boldsymbol{\tau}\in\Lambda_0$, where $\phi_{\Ew}$ is the $\Lambda_0$-periodic zero-mean Ewald Green's function for unit charge per $\mathcal{C}_0$ neutralized by uniform background $1/|\mathcal{C}_0|$), the two translated spin densities are
\begin{equation*}
\rho_\uparrow(\mathbf{x}) = \sum_{\mathbf{R}'\in\Lambda_0}|w(\mathbf{x}-\mathbf{R}')|^2, \qquad \rho_\downarrow(\mathbf{x}) = \sum_{\mathbf{R}'\in\Lambda_0}|w(\mathbf{x}-\boldsymbol{\tau}-\mathbf{R}')|^2 = \rho_\uparrow(\mathbf{x}-\boldsymbol{\tau}),
\end{equation*}
each normalized to $\int_{\mathcal{C}_0}\rho_\sigma = 1$, so the total charge density $\rho = \rho_\uparrow + \rho_\downarrow$ obeys $\int_{\mathcal{C}_0}\rho = N_{\mathrm{cell}} = 2$ (neutralized by the uniform background density $2/|\mathcal{C}_0| = v_d(1)^{-1}$) and the per-electron Hartree energy is $E_H[\rho] = \frac{1}{2 N_{\mathrm{cell}}}\int_{\mathcal{C}_0}\rho(\mathbf{x}) V_H[\rho](\mathbf{x})\dd\mathbf{x} = \frac{1}{2}\int_{\mathcal{C}_0}\rho_\uparrow(\mathbf{x}) V_H[\rho](\mathbf{x})\dd\mathbf{x}$ (by $\mathbf{x}\mapsto\mathbf{x}+\boldsymbol{\tau}$ invariance of $V_H[\rho]$), with Hartree potential
\begin{align*}
V_H[\rho](\mathbf{x}) &= \int_{\mathcal{C}_0}\phi_{\Ew}(\mathbf{x}-\mathbf{x}')\bigl(\rho_\uparrow(\mathbf{x}') + \rho_\downarrow(\mathbf{x}')\bigr)\dd\mathbf{x}' \\
&= \int_{\R^d}\bigl(\phi_{\Ew}(\mathbf{x}-\mathbf{R}-\mathbf{x}') + \phi_{\Ew}(\mathbf{x}-\mathbf{R}-\boldsymbol{\tau}-\mathbf{x}')\bigr)|w(\mathbf{x}')|^2\dd\mathbf{x}'.
\end{align*}
In both cases, the spin-$\uparrow$ exchange operator acts solely within the same-spin sector: $(\mathcal{K}[\gamma]\psi_{\mathbf{k}})(\mathbf{x}) = -\sum_{\mathbf{R}',\mathbf{R}} e^{i\mathbf{k}\cdot\mathbf{R}} w(\mathbf{x}-\mathbf{R}')\int_{\R^d}|\mathbf{x}-\mathbf{x}'|^{-1}\overline{w(\mathbf{x}'-\mathbf{R}')}w(\mathbf{x}'-\mathbf{R})\dd\mathbf{x}'$. Setting $\mathbf{S} := \mathbf{R}-\mathbf{R}'$ and $\mathbf{y} := \mathbf{x}'-\mathbf{R}'$ cancels the single $\mathbf{S}=0$ bare $|\mathbf{x}-\mathbf{R}-\mathbf{y}|^{-1}$ self-interaction pointwise into $\Phi_{\Ew}^{\mathrm{eff}}(\mathbf{z}) = \phi_{\Ew}(\mathbf{z}) - |\mathbf{z}|^{-1}$ (FM) or $\Phi_{\Ew}^{\mathrm{eff}}(\mathbf{z}) = \phi_{\Ew}(\mathbf{z}) + \phi_{\Ew}(\mathbf{z}-\boldsymbol{\tau}) - |\mathbf{z}|^{-1}$ (bipartite AFM), while $\mathbf{S}\neq 0$ produces $-\sum_{\mathbf{S}\neq 0} e^{i\mathbf{k}\cdot\mathbf{S}} V_{\mathbf{S}}(\mathbf{x}-\mathbf{R}) w(\mathbf{x}-\mathbf{R})$, establishing \eqref{eq:wannier_ewald_id}. By Wannier orthonormality, $\int_{\R^d}\rho_{\mathbf{S}}(\mathbf{y})\dd\mathbf{y} = \langle w, w_{\mathbf{S}}\rangle = 0$ for $\mathbf{S}\neq 0$, so $\hat{\rho}_{\mathbf{S}}(0) = 0$.

(2)~Let $\gamma_\uparrow(\mathbf{x},\mathbf{x}') := \sum_{\mathbf{R}\in\Lambda_0} w(\mathbf{x}-\mathbf{R})\overline{w(\mathbf{x}'-\mathbf{R})}$ denote the single-spin (spin-$\uparrow$) 1-RDM kernel (which equals the full $\gamma$ in FM and the spin-$\uparrow$ block $\gamma_{\uparrow\uparrow}$ in bipartite AFM, where $\gamma_{\downarrow\downarrow}(\mathbf{x},\mathbf{x}') = \gamma_\uparrow(\mathbf{x}-\boldsymbol{\tau},\mathbf{x}'-\boldsymbol{\tau})$ and $\gamma_{\uparrow\downarrow} = 0$, so by spin-translation symmetry the per-electron exchange energy in \eqref{eq:EH_EX} reduces in both FM and bipartite AFM to $E_X = -\frac{1}{2}\int_{\mathcal{C}_0}\dd\mathbf{x}\int_{\R^d}\dd\mathbf{x}'\,|\gamma_\uparrow(\mathbf{x},\mathbf{x}')|^2|\mathbf{x}-\mathbf{x}'|^{-1}$). For any $\delta \in (0, \alpha_W)$, writing $|\mathbf{x}-\mathbf{R}|+|\mathbf{x}'-\mathbf{R}| \ge (1-\delta/\alpha_W)|\mathbf{x}-\mathbf{x}'| + (\delta/\alpha_W)|\mathbf{x}-\mathbf{R}|$ and summing over $\mathbf{R}\in\Lambda_0$ gives the uniform off-diagonal decay $|\gamma_\uparrow(\mathbf{x},\mathbf{x}')| \le C_\delta e^{-(\alpha_W-\delta)|\mathbf{x}-\mathbf{x}'|}$ for all $\mathbf{x},\mathbf{x}'\in\R^d$. On the $M^d$ Monkhorst--Pack mesh $\mathcal{K}_M = \Lambda_M^*/\Lambda_0^*$ ($\Lambda_M = M\Lambda_0$, inradius $R_c = \frac{1}{2} M d_{\NN}$, so $|\mathbf{L}| \ge 2 R_c$ for all $\mathbf{L}\in\Lambda_M\setminus\{0\}$), discrete Fourier orthogonality yields the $\Lambda_M$-periodized single-spin 1-RDM $\gamma_{\uparrow,M}(\mathbf{x},\mathbf{x}') := M^{-d}\sum_{\mathbf{k}\in\mathcal{K}_M}\psi_{\mathbf{k}}(\mathbf{x})\overline{\psi_{\mathbf{k}}(\mathbf{x}')} = \sum_{\mathbf{L}\in\Lambda_M}\gamma_\uparrow(\mathbf{x},\mathbf{x}'-\mathbf{L})$. By Poisson summation on $\Lambda_M$, replacing $\hat{v}_d$ by $\hat{v}_{R_c}$ from \eqref{eq:sa_kernels} replaces $|\mathbf{z}|^{-1}$ by the $\Lambda_M$-periodized truncated kernel $v_{R_c}^{\mathrm{per}}(\mathbf{z}) = \sum_{\mathbf{L}\in\Lambda_M}|\mathbf{z}-\mathbf{L}|^{-1}\mathbf{1}_{|\mathbf{z}-\mathbf{L}|<R_c}$, which equals $|\mathbf{z}|^{-1}\mathbf{1}_{|\mathbf{z}|<R_c}$ inside the supercell Wigner--Seitz cell $\mathcal{C}_M$ (since the balls $B(\mathbf{L},R_c)$ are pairwise disjoint). Hence the Spencer--Alavi exchange energy per electron is
\begin{equation*}
E_X^{(M,R_c)} = -\frac{1}{2}\int_{\mathcal{C}_0}\dd\mathbf{x}\int_{|\mathbf{x}-\mathbf{x}'|<R_c}\dd\mathbf{x}'\,\frac{|\gamma_{\uparrow,M}(\mathbf{x},\mathbf{x}')|^2}{|\mathbf{x}-\mathbf{x}'|},
\end{equation*}
and the exchange energy error decomposes into two integrals over the compact cell $\mathcal{C}_0$:
\begin{align*}
E_X - E_X^{(M,R_c)} &= -\frac{1}{2}\int_{\mathcal{C}_0}\dd\mathbf{x}\int_{|\mathbf{x}-\mathbf{x}'|\ge R_c}\dd\mathbf{x}'\,\frac{|\gamma_\uparrow(\mathbf{x},\mathbf{x}')|^2}{|\mathbf{x}-\mathbf{x}'|} \\
&\quad + \frac{1}{2}\int_{\mathcal{C}_0}\dd\mathbf{x}\int_{|\mathbf{x}-\mathbf{x}'|<R_c}\dd\mathbf{x}'\,\frac{|\gamma_{\uparrow,M}(\mathbf{x},\mathbf{x}')|^2 - |\gamma_\uparrow(\mathbf{x},\mathbf{x}')|^2}{|\mathbf{x}-\mathbf{x}'|}.
\end{align*}
The first (exterior) integral is bounded by $\frac{C_\delta^2|\mathcal{C}_0|}{2 R_c}\int_{|\mathbf{z}|\ge R_c} e^{-2(\alpha_W-\delta)|\mathbf{z}|}\dd\mathbf{z} = O(e^{-2(\alpha_W-2\delta)R_c})$. For the second (alias) integral, whenever $|\mathbf{x}-\mathbf{x}'| < R_c$ and $\mathbf{L}\in\Lambda_M\setminus\{0\}$, $|\mathbf{x}-(\mathbf{x}'-\mathbf{L})| \ge |\mathbf{L}| - R_c \ge \max(R_c, \frac{1}{2}|\mathbf{L}|)$, so $\delta\gamma_{\uparrow,M}(\mathbf{x},\mathbf{x}') := \gamma_{\uparrow,M} - \gamma_\uparrow$ obeys $|\delta\gamma_{\uparrow,M}(\mathbf{x},\mathbf{x}')| \le C_\delta' e^{-(\alpha_W-2\delta)R_c}$ uniformly on $|\mathbf{x}-\mathbf{x}'|<R_c$. Integrating $2|\gamma_\uparrow||\delta\gamma_{\uparrow,M}|/|\mathbf{z}|$ (bounded by $O(e^{-(\alpha_W-2\delta)R_c})$ since $|\mathbf{z}|^{-1} e^{-(\alpha_W-\delta)|\mathbf{z}|} \in L^1(\R^d)$) and $|\delta\gamma_{\uparrow,M}|^2/|\mathbf{z}|$ (bounded by $O(R_c^{d-1} e^{-2(\alpha_W-2\delta)R_c})$) proves $|E_X - E_X^{(M,R_c)}| = O(e^{-(\alpha_W-2\delta)R_c})$.

Finally, define the Spencer--Alavi truncated spin-$\uparrow$ fiber exchange operator for every continuous $\mathbf{k}\in\BZ$ by the real-space integral kernel continuation
\begin{equation*}
\bigl(\mathcal{K}^{(M,R_c)}[\gamma](\mathbf{k})\phi\bigr)(\mathbf{x}) := -\int_{\R^d} e^{-i\mathbf{k}\cdot(\mathbf{x}-\mathbf{x}')}\,\gamma_{\uparrow,M}(\mathbf{x},\mathbf{x}')\,\frac{\mathbf{1}_{|\mathbf{x}-\mathbf{x}'|<R_c}}{|\mathbf{x}-\mathbf{x}'|}\,\phi(\mathbf{x}')\dd\mathbf{x}' \qquad (\phi \in L^2(\mathbb{T}_0)),
\end{equation*}
which coincides on $\mathbf{k}\in\mathcal{K}_M$ with the Fourier-multiplied kernel $\hat{v}_{R_c}$ by $\Lambda_M$-Poisson summation (as the disjoint-ball truncation satisfies $v_{R_c}^{\mathrm{per}}(\mathbf{z}) = |\mathbf{z}|^{-1}\mathbf{1}_{|\mathbf{z}|<R_c}$ on $\mathcal{C}_M$). For the fiber exchange operator difference $\Delta\mathcal{K}(\mathbf{k}) := \mathcal{K}[\gamma](\mathbf{k}) - \mathcal{K}^{(M,R_c)}[\gamma](\mathbf{k})$, the integral kernel difference $\Delta K(\mathbf{x},\mathbf{x}') = -\gamma_\uparrow(\mathbf{x},\mathbf{x}')|\mathbf{x}-\mathbf{x}'|^{-1}\mathbf{1}_{|\mathbf{x}-\mathbf{x}'|\ge R_c} + \delta\gamma_{\uparrow,M}(\mathbf{x},\mathbf{x}')|\mathbf{x}-\mathbf{x}'|^{-1}\mathbf{1}_{|\mathbf{x}-\mathbf{x}'|<R_c}$ satisfies
\begin{equation*}
\sup_{\mathbf{x}\in\R^d}\int_{\R^d} |\Delta K(\mathbf{x},\mathbf{x}')|\dd\mathbf{x}' \;\le\; C_\delta'' R_c^{d-1} e^{-(\alpha_W-2\delta)R_c},
\end{equation*}
and identically for the $\mathbf{x}$-integral. By Schur's test,
\begin{equation*}
\sup_{\mathbf{k}\in\BZ}\|\Delta\mathcal{K}(\mathbf{k})\|_{L^2\to L^2} = O\bigl(R_c^{d-1} e^{-(\alpha_W-2\delta)R_c}\bigr) = O\bigl(e^{-(\alpha_W-\varepsilon)R_c}\bigr)
\end{equation*}
for every $\varepsilon > 0$.

Next, set the single-spin $\mathcal{K}_M$-mesh density $\rho_{\uparrow,M}(\mathbf{x}) := M^{-d}\sum_{\mathbf{k}\in\mathcal{K}_M}|\psi_{\mathbf{k}}(\mathbf{x})|^2 = \gamma_{\uparrow,M}(\mathbf{x},\mathbf{x}) = \rho_\uparrow(\mathbf{x}) + \sum_{\mathbf{L}\in\Lambda_M\setminus\{0\}}\gamma_\uparrow(\mathbf{x},\mathbf{x}-\mathbf{L})$ (which is $\Lambda_0$-periodic with $\int_{\mathcal{C}_0}\rho_{\uparrow,M} = 1 = \int_{\mathcal{C}_0}\rho_\uparrow$), and define the approximating \emph{total} mesh density
\begin{equation*}
\rho_M(\mathbf{x}) := \begin{cases}
\gamma_{\uparrow,M}(\mathbf{x},\mathbf{x}), & (\text{FM},\; N_{\mathrm{cell}} = 1), \\
\gamma_{\uparrow,M}(\mathbf{x},\mathbf{x}) + \gamma_{\uparrow,M}(\mathbf{x}-\boldsymbol{\tau},\mathbf{x}-\boldsymbol{\tau}), & (\text{bipartite AFM},\; N_{\mathrm{cell}} = 2).
\end{cases}
\end{equation*}
In both cases $\rho_M \ge 0$ is $\Lambda_0$-periodic with $\int_{\mathcal{C}_0}\rho_M = N_{\mathrm{cell}} = \int_{\mathcal{C}_0}\rho$ and $\int_{\mathcal{C}_0}(\rho_M - \rho) = 0$. Applying the alias estimate with $|\mathbf{L}| \ge 2 R_c$ to each sublattice term yields $\|\rho_M - \rho\|_{L^\infty(\mathcal{C}_0)} \le N_{\mathrm{cell}}\|\rho_{\uparrow,M} - \rho_\uparrow\|_{L^\infty(\mathcal{C}_0)} = O(e^{-2(\alpha_W-2\delta)R_c})$. Since $\phi_{\Ew}\in L^1(\mathcal{C}_0)$ in $d \in \{2,3\}$, this yields $\|V_H[\rho_M] - V_H[\rho]\|_{L^\infty(\mathcal{C}_0)} \le \|\phi_{\Ew}\|_{L^1(\mathcal{C}_0)}\|\rho_M - \rho\|_{L^\infty(\mathcal{C}_0)} \le N_{\mathrm{cell}}\|\phi_{\Ew}\|_{L^1(\mathcal{C}_0)}\|\rho_{\uparrow,M} - \rho_\uparrow\|_{L^\infty(\mathcal{C}_0)} = O(e^{-2(\alpha_W-2\delta)R_c})$, and since $\rho,\rho_M \ge 0$ satisfy $\int_{\mathcal{C}_0}\rho = \int_{\mathcal{C}_0}\rho_M = N_{\mathrm{cell}}$, $|E_H[\rho_M] - E_H[\rho]| = \frac{1}{2 N_{\mathrm{cell}}}|\int_{\mathcal{C}_0}(\rho_M+\rho)(V_H[\rho_M]-V_H[\rho])| \le \|V_H[\rho_M]-V_H[\rho]\|_{L^\infty(\mathcal{C}_0)} = O(e^{-2(\alpha_W-2\delta)R_c})$.

For the discrete kinetic energy per electron $T^{(M)}[\gamma] := \frac{1}{2 M^d}\sum_{\mathbf{k}\in\mathcal{K}_M}\int_{\mathcal{C}_0}|\nabla\psi_{\mathbf{k}}|^2$ (identical per electron in FM and bipartite AFM by spin-translation symmetry), let $\eta_{\mathbf{R}}(\mathbf{x}) := \eta_0(\mathbf{x}-\mathbf{R})$ with a fixed smooth bump $\eta_0 \in C_c^\infty(\R^d)$ equal to $1$ on $\mathcal{C}_0$ and supported in $\mathcal{C}_0 + B(0,1)$. Integrating $\int_{\R^d}\nabla(\eta_{\mathbf{R}}^2\overline{w})\cdot\nabla w = \int_{\R^d}\eta_{\mathbf{R}}^2\overline{w}(-\Delta w)$ by parts and absorbing $|2\int \eta_{\mathbf{R}}\overline{w}\nabla\eta_{\mathbf{R}}\cdot\nabla w| \le \frac{1}{2}\int\eta_{\mathbf{R}}^2|\nabla w|^2 + 2\|\nabla\eta_0\|_\infty^2\|w\|_{L^2(\mathrm{supp}\,\eta_{\mathbf{R}})}^2$ yields the Caccioppoli estimate $\|\nabla w\|_{L^2(\mathcal{C}_0+\mathbf{R})} \le C'(1 + \|w\|_{H^2(\R^d)}^{1/2}) e^{-\frac{1}{2}\alpha_W|\mathbf{R}|}$, so $\nabla\psi_{\mathbf{k}} = \sum_{\mathbf{R}\in\Lambda_0} e^{i\mathbf{k}\cdot\mathbf{R}}\nabla w(\cdot-\mathbf{R})$ converges absolutely in $L^2(\mathcal{C}_0)$. Discrete Fourier orthogonality and unfolding then give $T^{(M)}[\gamma] - T[\gamma] = \frac{1}{2}\sum_{\mathbf{L}\in\Lambda_M\setminus\{0\}}\langle\nabla w, \nabla w_{\mathbf{L}}\rangle_{L^2(\R^d)}$. Introducing a fixed smooth 1D midplane cutoff $\chi_{\mathbf{L}}(\mathbf{x}) := \eta((\mathbf{x}-\frac{1}{2}\mathbf{L})\cdot\hat{\mathbf{L}})$ with $\eta \equiv 1$ on $(-\infty,-\frac{1}{2}]$, $\eta \equiv 0$ on $[\frac{1}{2},\infty)$, and $|\eta'| \le C_0$, integrating $\int\chi_{\mathbf{L}}\nabla\overline{w}\cdot\nabla w_{\mathbf{L}}$ by parts off $w_{\mathbf{L}}$ gives $-\int(\chi_{\mathbf{L}}\Delta\overline{w}+\nabla\chi_{\mathbf{L}}\cdot\nabla\overline{w})w_{\mathbf{L}}$, bounded via Cauchy--Schwarz on $\mathrm{supp}(\chi_{\mathbf{L}}) \subset \{|\mathbf{x}-\mathbf{L}| \ge \frac{1}{2}|\mathbf{L}|-\frac{1}{2}\}$ by $(1+C_0)\|w\|_{H^2(\R^d)}\|w\|_{L^2(|\mathbf{y}|\ge |\mathbf{L}|/2-1/2)} \le \widetilde{C}_\delta\|w\|_{H^2(\R^d)} e^{-\frac{1}{2}(\alpha_W-\delta)|\mathbf{L}|}$; integrating $\int(1-\chi_{\mathbf{L}})\nabla\overline{w}\cdot\nabla w_{\mathbf{L}}$ by parts off $\overline{w}$ gives the symmetric bound on $\{|\mathbf{x}| \ge \frac{1}{2}|\mathbf{L}|-\frac{1}{2}\}$. Summing over $|\mathbf{L}| \ge 2 R_c$ yields $|T^{(M)}[\gamma] - T[\gamma]| = O(e^{-(\alpha_W-2\delta)R_c})$.

Finally, summing the $T$, $E_H$, and $E_X$ errors gives $|e_{\HF}^{(M,R_c)}[\gamma] - e_{\HF}[\gamma]| = O(e^{-(\alpha_W-\varepsilon)R_c})$ for every $\varepsilon > 0$. For the $(M,R_c)$ fiber Fock operator
\begin{equation*}
H_{\HF}^{(M,R_c)}(\mathbf{k}) := \frac{1}{2r_s^2}(-i\nabla+\mathbf{k})^2 + \frac{1}{r_s}\bigl(V_H[\rho_M] + \mathcal{K}^{(M,R_c)}[\gamma](\mathbf{k})\bigr),
\end{equation*}
combining $\|V_H[\rho_M]-V_H[\rho]\|_{L^\infty}$ with $\sup_{\mathbf{k}\in\BZ}\|\Delta\mathcal{K}(\mathbf{k})\|_{L^2\to L^2}$ establishes
\begin{equation*}
\sup_{\mathbf{k}\in\BZ}\bigl\|H_{\HF}(\mathbf{k}) - H_{\HF}^{(M,R_c)}(\mathbf{k})\bigr\|_{L^2\to L^2} = O\bigl(e^{-(\alpha_W-\varepsilon)R_c}\bigr).
\end{equation*} Because both fiber operators are self-adjoint with compact resolvent and differ by a bounded self-adjoint perturbation, Weyl's min-max inequality yields $\sup_{\mathbf{k}\in\BZ}|\varepsilon_n(\mathbf{k}) - \varepsilon_n^{(M,R_c)}(\mathbf{k})| = O(e^{-(\alpha_W-\varepsilon)R_c})$ for every $n$ and $|\Delta_{\mathrm{gap}} - \Delta_{\mathrm{gap}}^{(M,R_c)}| = O(e^{-(\alpha_W-\varepsilon)R_c})$.
\end{proof}

\section{Complete Proof of Theorem~\ref{thm:T5_tdhf} (Symplectic Stability and Translation Modes)}
\label{app:T5}

\begin{proof}[Proof of Theorem~\ref{thm:T5_tdhf}]
(1)~On a finite-dimensional particle-hole Galerkin space (finite $k$-mesh and finite virtual bands), suppose $\mathcal{M}(\mathbf{q}) > 0$. Its positive Hermitian square root $\mathcal{M}^{1/2}$ is invertible, and $\Sigma_3 \mathcal{M} = \mathcal{M}^{-1/2} K \mathcal{M}^{1/2}$ is similar to the invertible Hermitian matrix $K := \mathcal{M}^{1/2}\Sigma_3\mathcal{M}^{1/2}$. By the finite-dimensional spectral theorem and Sylvester's law of inertia, $K$ admits an orthonormal eigenbasis $\{w_n^+, w_n^-\}$ with real nonzero eigenvalues $\{+\omega_n^+(\mathbf{q})\} \cup \{-\omega_n^-(\mathbf{q})\}$ ($\omega_n^\pm > 0$). Setting $v_n^\pm := (\omega_n^\pm)^{1/2}\mathcal{M}^{-1/2} w_n^\pm$ gives $\Sigma_3 \mathcal{M} v_n^\pm = \pm\omega_n^\pm v_n^\pm$ and canonical symplectic normalization
\begin{equation*}
\langle v_m^\pm, \Sigma_3 v_n^\pm\rangle = (\omega_m^\pm\omega_n^\pm)^{1/2}\langle w_m^\pm, K^{-1} w_n^\pm\rangle = \pm\delta_{mn}, \qquad \langle v_m^+, \Sigma_3 v_n^-\rangle = 0,
\end{equation*}
so $\mathrm{sgn}(\omega)\langle v, \Sigma_3 v\rangle = +1 > 0$. Conversely, if $\Sigma_3\mathcal{M}$ admits a complete symplectic eigenbasis $\{v_n^+, v_n^-\}$ with real nonzero eigenvalues $\{+\omega_n^+\} \cup \{-\omega_n^-\}$ ($\omega_n^\pm > 0$) and $\langle v_m^\pm, \Sigma_3 v_n^\pm\rangle = \pm\delta_{mn}$, $\langle v_m^+, \Sigma_3 v_n^-\rangle = 0$, then $\langle v_m^\pm, \mathcal{M} v_n^\pm\rangle = \langle v_m^\pm, \Sigma_3(\Sigma_3\mathcal{M}) v_n^\pm\rangle = \omega_n^\pm \delta_{mn}$ and $\langle v_m^+, \mathcal{M} v_n^-\rangle = 0$; hence in this complete eigenbasis $\mathcal{M}$ is represented by the strictly positive-definite diagonal Gram matrix $\mathrm{diag}(\omega_n^+, \omega_n^-)$ (with every $\omega_n^\pm > 0$), proving $\mathcal{M} > 0$. (Positive Krein signature is necessary because $\Sigma_3\mathcal{M}$ for $\mathcal{M} = -I$ has real nonzero eigenvalues $\pm 1$ with negative Krein signature.) In general, $\Sigma_1 \overline{\mathcal{M}(\mathbf{q})} \Sigma_1 = \mathcal{M}(-\mathbf{q})$ (with $\Sigma_1 = \bigl(\begin{smallmatrix} 0 & I \\ I & 0 \end{smallmatrix}\bigr)$, $\Sigma_1 \Sigma_3 \Sigma_1 = -\Sigma_3$) maps $\Sigma_3\mathcal{M}(\mathbf{q}) v = \omega v$ to $\Sigma_3\mathcal{M}(-\mathbf{q})(\Sigma_1\overline{v}) = -\overline{\omega}(\Sigma_1\overline{v})$; for real eigenvalues this forces $\omega_n^-(\mathbf{q}) = \omega_n^+(-\mathbf{q})$. Under spatial inversion or time-reversal symmetry, a block-diagonal unitary $U_{\mathbf{q}}$ commuting with $\Sigma_3$ satisfies $\mathcal{M}(-\mathbf{q}) = U_{\mathbf{q}}\mathcal{M}(\mathbf{q})U_{\mathbf{q}}^\dagger$ or $U_{\mathbf{q}}\overline{\mathcal{M}(\mathbf{q})}U_{\mathbf{q}}^\dagger$ (while for $2\mathbf{q}\in\Lambda_0^*$, $\mathcal{M}(-\mathbf{q}) = \mathcal{M}(\mathbf{q})$); because the eigenvalues of $\Sigma_3\mathcal{M}(\mathbf{q})$ are real, $\Sigma_3\mathcal{M}(-\mathbf{q})$ is isospectral to $\Sigma_3\mathcal{M}(\mathbf{q})$, so $\omega_n^-(\mathbf{q}) = \omega_n^+(-\mathbf{q}) = \omega_n^+(\mathbf{q})$ and the eigenvalues occur in exact pairs $\{\pm\omega_n(\mathbf{q})\}$. Finally, since $K^{-1} = \mathcal{M}^{-1/2}\Sigma_3\mathcal{M}^{-1/2}$ is Hermitian and $\|\Sigma_3\|_{\mathrm{op}} = 1$,
\begin{equation*}
\frac{1}{\omega_{\min}(\mathbf{q})} = \|K^{-1}\|_{\mathrm{op}} \le \|\mathcal{M}^{-1/2}\|_{\mathrm{op}}^2 \|\Sigma_3\|_{\mathrm{op}} = \|\mathcal{M}^{-1}\|_{\mathrm{op}} = \frac{1}{\lambda_{\min}(\mathcal{M}(\mathbf{q}))},
\end{equation*}
which inverts to \eqref{eq:omega_ge_lambda} (and the identical bounded-operator norm estimate gives $\inf|\sigma(\Sigma_3\mathcal{M}(\mathbf{q}))| \ge \lambda_{\min}$ for any bounded self-adjoint $\mathcal{M}(\mathbf{q}) \ge \lambda_{\min} I > 0$ on a Hilbert space).

(2)~Let $T_{\boldsymbol{\varepsilon}} := e^{-i\boldsymbol{\varepsilon}\cdot\mathbf{P}}$ be the unitary rigid translation operator ($\mathbf{P} = -i\nabla$), which leaves the untruncated domain $H^1(\mathbb{T}_0)$ invariant and also acts diagonally by phases $e^{-i\mathbf{G}\cdot\boldsymbol{\varepsilon}}$ on any finite plane-wave space $\mathrm{span}\{e^{i\mathbf{G}\cdot\mathbf{x}}\}_{\mathbf{G}\in\mathcal{G}}$. Because the $\mathbf{G}\neq 0$ periodic HF Hamiltonian is translation-covariant ($H_{\HF}[T_{\boldsymbol{\varepsilon}}\gamma^* T_{\boldsymbol{\varepsilon}}^*] = T_{\boldsymbol{\varepsilon}} H_{\HF}[\gamma^*] T_{\boldsymbol{\varepsilon}}^*$), the translated family $\gamma(\boldsymbol{\varepsilon}) := T_{\boldsymbol{\varepsilon}}\gamma^* T_{\boldsymbol{\varepsilon}}^*$ satisfies the exact stationarity equation $[H_{\HF}[\gamma(\boldsymbol{\varepsilon})], \gamma(\boldsymbol{\varepsilon})] = 0$ for every $\boldsymbol{\varepsilon}\in\R^d$. Differentiating with respect to $\varepsilon_j$ at $\boldsymbol{\varepsilon} = 0$ (justified by $u_{\mathbf{k}}^* \in H^2(\mathbb{T}_0)$) yields the exact conserving-TDHF stationarity identity
\begin{equation*}
\bigl[H_{\HF}[\gamma^*],\, \dot{\gamma}_j\bigr] + \bigl[DH_{\HF}[\gamma^*](\dot{\gamma}_j),\, \gamma^*\bigr] = 0, \qquad \dot{\gamma}_j := \left.\frac{\partial\gamma(\boldsymbol{\varepsilon})}{\partial\varepsilon_j}\right|_{\boldsymbol{\varepsilon}=0} = -i[\mathbf{P}_j, \gamma^*] = i[\gamma^*, -i\partial_{x_j}] = X_j.
\end{equation*}
Projecting onto the particle-hole tangent space at $\mathbf{q}=0$ gives $\mathcal{M}_{\mathbf{G}\neq 0}(0)\, X_j = 0$ ($j=1,\dots,d$), and linear independence of $X_1,\dots,X_d$ follows from the assumption that $\gamma^*$ breaks continuous translations in $d$ linearly independent directions. (In contrast, projecting $\mathcal{M}(0)$ onto a truncated virtual-band subspace $n_{\mathrm{virt}} < \infty$ generally fails to contain $X_j$, producing a finite-$n_{\mathrm{virt}}$ residual.)
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}